\documentclass[11pt]{amsart}

\newcommand{\versiondate}{December 22, 2026}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A sharp Brascamp-Lieb inequality for Hilbert series},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3, \versiondate},
  pdfkeywords={Hilbert series, graded algebras, inverse systems, Brascamp-Lieb inequalities, von Neumann entropy, Frobenius powers, Harder-Narasimhan filtrations, polynomial regression, experimental design}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{exampleD}{Example D}
\newtheorem*{corollaryE}{Corollary E}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{theoremG}{Theorem G}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\supp}{\operatorname{span}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\eps}{\varepsilon}

\newcommand{\Lc}{\mathcal{L}}
\newcommand{\Ac}{\mathcal{A}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Sf}{\mathsf{S}}
\newcommand{\kb}{\bar k}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\pair}[2]{\langle #1,#2\rangle}

\title[A Brascamp--Lieb inequality for Hilbert series]{A sharp Brascamp--Lieb
inequality\\ for Hilbert series}
\author{Dakota Charles Baker}
\date{Version 3, \versiondate}

\begin{document}

\begin{abstract}
We prove a Brascamp--Lieb inequality for linear quotient tests over graded
exponential strict polynomial functors, for instance the symmetric algebra of a
finite-dimensional vector space over any field.  The proof is an induction over
tight subspaces, with tensor-power amplification, a trimming lemma for a power
sum of principal slopes, and a layer-cake decomposition; it uses no entropy
inequality beyond the weighted arithmetic--geometric mean inequality.  For Hilbert series it gives the following.
Let $B=\Sym E/I$ be a nonzero finite-dimensional graded quotient of the
symmetric algebra of a finite-dimensional vector space $E$ over a field $k$,
and for a subspace $U\subseteq E$ let $B[U]$ be the subalgebra of $B$
generated by the image of $U$.  If subspaces $U_1,\dots,U_m$
and real weights $c_1,\dots,c_m\ge0$ satisfy
$\dim(E/K)\le\sum_ic_i\dim\bigl((U_i+K)/K\bigr)$ for every subspace $K$ of
$E\otimes_k\kb$, then
$P_B(z)\le\prod_iP_{B[U_i]}(z)^{c_i}$ for every $z>0$, with constant one, in
every characteristic; in particular $\dim B\le\prod_i(\dim
B[U_i])^{c_i}$.  Over a perfect field the condition may be tested over $k$,
and it is then also necessary.  A filtered form holds for every ideal; for the
vanishing ideal of a finite set of points it bounds the rank of a polynomial
regression design by the ranks of the designs that record only the
measurements in each $U_i$.  Over $\C$, for subspaces in geometric position
with positive weights, equality forces the projections to commute once the
linear relations are removed, and $B$ is then a tensor product over the
common cells.  In characteristic $p$ this fails: $k[x,y]/(x^p,y^p)$ and the
lines spanned by $x$, $y$ and $x+y$ attain equality; over an algebraically
closed field of characteristic $p$ we describe all cases of equality through
cells at every Frobenius level.  For graded modules generated in degree zero we prove the
analogous inequality under a balance condition on the generators, and in
general with a R\'enyi-entropy correction read off from a Harder--Narasimhan
filtration.  In characteristic zero a second proof realizes $B$ by its inverse
system in bosonic Fock space and applies a geometric Brascamp--Lieb
inequality for von Neumann entropy; in characteristic $p$ a third replaces entropy
by a variational entropy of flags and inducts over tight subspaces inside the
truncations $\Sym E/(v^{p^h}:v\in E)$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{Quotient tests}
\label{sec:intro-G}
Let $k$ be a field and $R$ a graded exponential strict polynomial functor: a
functor from finite-dimensional vector spaces to graded commutative algebras,
graded in nonnegative degrees, whose graded pieces are finite-dimensional and are
strict polynomial functors of finite degree, with $R(V)_0=k$ and
$R(V)\otimes R(V')\cong R(V\oplus V')$ by multiplication, a morphism of strict polynomial functors; examples are the symmetric algebra in
every characteristic, its truncations by Frobenius powers, and the divided power
algebras $\Gamma_{<q}$ (\Cref{sec:q-statement}).  Write $R_a(V)=R(V)^{\otimes a}$ for $a\ge1$.  A
\emph{quotient test} is a graded surjection $\pi\colon W\otimes R_a(E)\to Q$ with
$W$ and $Q\ne0$ finite-dimensional and $W$ graded in nonnegative degrees, and it is \emph{balanced} if
$|\pi(S\otimes R_a(E))|\ge(|S|/|W|)|Q|$ for every graded subspace $S\subseteq W$, where
$|X|=\sum_dz^d\dim X_d$ for a fixed $z>0$.  For subspaces $U_i\subseteq E$ let
$\varphi_i$ be a finitely supported weighted flag of $R_a(U_i)$-submodules of $W\otimes R_a(U_i)$
(its first density may be $0$, and its first member contains all elements of large degree); $D_Q(\hat\varphi_i)$ is the geometric mean of the weights
on the image in $Q$ of the flag $\varphi_i$ extended to $W\otimes R_a(E)$, and
$\Gamma_W(\varphi_i)$ is the geometric mean over $W$ of the principal slopes of the
total weight of $\varphi_i$ on $S\otimes R_a(U_i)$ as $S$ varies
(\Cref{sec:q-statement}).

\begin{theoremG}[\Cref{thm:quotient}]
Let $E$ be a finite-dimensional $k$-vector space and $U_1,\dots,U_m\subseteq E$
subspaces, and $c_1,\dots,c_m\ge0$ real weights satisfying~\eqref{eq:BL} over $\kb$
below.  For every quotient test $\pi$ over $W$ that is balanced after extension of
scalars to $\kb$ (over a perfect field $k$, balanced over $k$ suffices) and all such
flags $\varphi_i$,
\[
  \frac{|Q|}{|W|}\prod_{i=1}^mD_Q(\hat\varphi_i)^{c_i}
  \ \le\ \prod_{i=1}^m\Gamma_W(\varphi_i)^{c_i}.
\]
\end{theoremG}

The proof (\Cref{sec:quotient}) is by induction over tight subspaces of $E$, and uses
tensor powers of the test, a trimming lemma for a power sum of principal slopes
(\Cref{thm:trim}), and threshold quotients of a principal flag; no entropy
inequality beyond the weighted arithmetic--geometric mean inequality is used.  Taking $W=k$, $R=\Sym$ and $Q=B$ gives the inequality for
Hilbert series that is the subject of the rest of the paper (\Cref{cor:noentropy}).

\subsection{The inequality}
Let $k$ be a field, $\kb$ an algebraic closure of $k$, and $E$ a
finite-dimensional $k$-vector space.  Let $I\subseteq\Sym E$ be a homogeneous
ideal of the symmetric algebra such that $B=\Sym E/I$ is finite-dimensional
and nonzero, and write
\[
  P_B(z)=\sum_{j\ge0}(\dim B_j)\,z^j
\]
for its Hilbert series, a polynomial.  For a subspace $U\subseteq E$ let
$B[U]$ be the image of $\Sym U$ in $B$, the subalgebra generated by the image
of $U$; it is graded, and $P_{B[U]}$ is its Hilbert series.  The question is how
the size of $B$ is controlled by the sizes of the subalgebras $B[U_i]$
generated by a family of subspaces $U_1,\dots,U_m$.  We consider weights
$c_1,\dots,c_m\ge0$ and the \emph{subspace condition}
\begin{equation}
  \dim(E/K)\;\le\;\sum_{i=1}^m c_i\,\dim\bigl((U_i+K)/K\bigr)
  \qquad\text{for every subspace }K\subseteq E,
  \label{eq:BL}
\end{equation}
that is, $\dim Q\le\sum_ic_i\dim\pi(U_i)$ for every linear surjection
$\pi\colon E\to Q$.  The condition makes sense over any field.  We say that
\eqref{eq:BL} holds \emph{over $\kb$} if it holds for the space
$E\otimes_k\kb$ and its subspaces $U_i\otimes_k\kb$; this implies
\eqref{eq:BL} over $k$, and when $k$ is perfect, in particular when $k$ has
characteristic zero, the two are equivalent (\Cref{lem:field}).  Over an
imperfect field we assume the condition over $\kb$.

\begin{theoremA}[\Cref{thm:main}]
Let $k$ be a field, $E$ a finite-dimensional $k$-vector space,
$U_1,\dots,U_m\subseteq E$ subspaces and $c_1,\dots,c_m\ge0$ real numbers
satisfying~\eqref{eq:BL} over $\kb$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every homogeneous ideal $I$ with $B=\Sym E/I$ finite-dimensional
and nonzero, and every real $z>0$,
\[
  P_B(z)\;\le\;\prod_{i=1}^m P_{B[U_i]}(z)^{c_i};
  \qquad\text{in particular}\qquad
  \dim B\;\le\;\prod_{i=1}^m(\dim B[U_i])^{c_i}.
\]
\item For every ideal $I\subseteq\Sym E$, homogeneous or not, and every
integer $d\ge0$,
\[
  H_B(d)\;\le\;\prod_{i=1}^m H_{B[U_i]}(d)^{c_i},
\]
where $B=\Sym E/I$, $H_B(d)$ is the dimension of the image of the
polynomials of degree at most $d$ in $B$, $H_{B[U]}(d)$ is the dimension of
the image in $B$ of the polynomials of degree at most $d$ in $\Sym U$, and
$0^0=1$.
\end{enumerate}
\end{theoremA}

Part~(a) of Theorem~A is the case $W=k$ of Theorem~G (\Cref{cor:noentropy}); other
proofs are given in \Cref{sec:main,sec:frobenius}.

The constant in Theorem~A is one, and it cannot be lowered, even on algebras
of arbitrarily large dimension: equality holds for every $z$ when
$E=\bigoplus_iU_i$, all $c_i=1$, and $B$ is a tensor product of graded
quotients of the algebras $\Sym U_i$ (\Cref{prop:sharp}).  Theorem~A compares
the values of the two sides at each $z>0$; it makes no claim about their
coefficients.  Over a perfect field the subspace condition is also
necessary.

\begin{theoremB}[\Cref{thm:char}]
Let $k$ be a perfect field, $E$ a finite-dimensional $k$-vector space,
$U_1,\dots,U_m\subseteq E$ subspaces and $c_1,\dots,c_m\ge0$ real numbers.
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The subspace condition~\eqref{eq:BL} holds.
\item $P_B(z)\le\prod_iP_{B[U_i]}(z)^{c_i}$ for every nonzero
finite-dimensional graded quotient $B$ of $\Sym E$ and every $z>0$.
\item $\dim B\le\prod_i(\dim B[U_i])^{c_i}$ for every nonzero
finite-dimensional graded quotient $B$ of $\Sym E$.
\end{enumerate}
\end{theoremB}

Thus the weights admissible for the Hilbert-series inequality, with constant
one, are exactly those allowed by~\eqref{eq:BL}.  The condition~\eqref{eq:BL}
is the dual form of the subspace condition in the Brascamp--Lieb theory of
Bennett, Carbery, Christ and Tao~\cite{BCCT08}, for the restriction maps
$E^\vee\to U_i^\vee$, without their scaling condition
$\sum_ic_i\dim U_i=\dim E$ (\Cref{rem:dual}).  When $I$ is the vanishing
ideal of a finite set of points, Theorem~A(b) gives the Brascamp--Lieb
inequality for finite sets (\Cref{rem:finite}).

\subsection{Equality}
Suppose now that $k=\C$ and that $E$ carries a Hermitian inner product, with
orthogonal projections $\Pi_U$.  The data are in \emph{geometric position} if
\begin{equation}
  \sum_{i=1}^m c_i\,\Pi_{U_i}=\one_E .
  \label{eq:geom}
\end{equation}
Taking traces on $K^\perp$ shows that~\eqref{eq:geom}
implies~\eqref{eq:BL} (\Cref{lem:geom-BL}).  For a family of commuting
orthogonal projections $\Pi_1,\dots,\Pi_m$ on a subspace $E'$ we call the
subspaces $C_\sigma=\bigcap_i\Pi_i^{\sigma_i}(E')$, $\sigma\in\{0,1\}^m$, where
$\Pi^1=\Pi$ and $\Pi^0=\one-\Pi$, the \emph{cells} of the family; $E'$ is their
orthogonal direct sum.

\begin{theoremC}[\Cref{thm:equality}]
Let $E$ be a finite-dimensional complex inner product space, let
$U_1,\dots,U_m\subseteq E$ be subspaces and $c_1,\dots,c_m>0$ with
$\sum_ic_i\Pi_{U_i}=\one_E$, and let $B=\Sym E/I$ be a nonzero
finite-dimensional graded quotient.  Let $L=I_1\subseteq E$ be the space of
linear relations of $B$ and $E'=L^\perp$.  If
$P_B(z)=\prod_iP_{B[U_i]}(z)^{c_i}$ for one $z>0$, then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for each $i$ the ideal $I$ is generated by $I\cap\Sym U_i$ and
$I\cap\Sym U_i^\perp$, so that $B\cong B[U_i]\otimes B[U_i^\perp]$;
\item each $\Pi_{U_i}$ maps $L$ into $L$, and the restrictions of
$\Pi_{U_1},\dots,\Pi_{U_m}$ to $E'$ commute;
\item $I$ is generated by $L$ together with the ideals $I\cap\Sym C_\sigma$,
where $C_\sigma$ runs over the cells of the restrictions of the $\Pi_{U_i}$
to $E'$; thus $B\cong\bigotimes_\sigma B[C_\sigma]$.
\end{enumerate}
Conversely, if \textup{(b)} and \textup{(c)} hold, then
$P_B(z)=\prod_iP_{B[U_i]}(z)^{c_i}$ for every $z>0$.  In particular, if $B$
has no linear relations and two of the projections $\Pi_{U_i}$ do not commute,
then $P_B(z)<\prod_iP_{B[U_i]}(z)^{c_i}$ for every $z>0$.
\end{theoremC}

Thus, for data in geometric position with positive weights, equality holds at
one $z>0$ if and only if it holds at every $z>0$, and if and only if (b) and
(c) hold.  Theorem~C describes the cases of equality only for data in
geometric position; it does not describe them for other data
satisfying~\eqref{eq:BL}.  For example, the three lines of $\C^2$ spanned by
unit vectors of $\R^2$ at mutual angles $2\pi/3$, with weights $\tfrac23$, are
in geometric position and their projections do not commute; for
$B=\C[x,y]/(x,y)^2$ one has $P_B(z)=1+2z<(1+z)^2=\prod_iP_{B[U_i]}(z)^{2/3}$
for every $z>0$, as Theorem~C requires.

The contrast with the classical geometric Brascamp--Lieb inequality on
$\R^n$ is sharp: there the standard centred Gaussian attains equality for every datum in
geometric position~\cite{Ball,Barthe,Lieb90}, \cite[Example~1.6 and Proposition~2.8]{BCCT08},
whereas in Theorem~C equality forces
the projections to commute on $E'$.

In positive characteristic the conclusion of Theorem~C fails.  Over $\C$, the
lines $\C x$, $\C y$, $\C(x+y)$ of $\C x\oplus\C y$ with weights $\tfrac23$
are in geometric position for the Hermitian inner product with
$\|x\|=\|y\|=1$ and $\ip xy=-\tfrac12$, and their projections do not
commute, so by Theorem~C no algebra without linear relations attains equality
for them.  In characteristic $p$ the same three lines do admit such an
algebra.

\begin{exampleD}[\Cref{ex:charp}]
Let $p$ be a prime, $k$ a field of characteristic $p$, $E=kx\oplus ky$ and
$B=k[x,y]/(x^p,y^p)$.  The lines $U_1=kx$, $U_2=ky$, $U_3=k(x+y)$ with
weights $c_i=\tfrac23$ satisfy~\eqref{eq:BL}, $B$ has no linear relations,
and $P_B(z)=\prod_iP_{B[U_i]}(z)^{2/3}$ for every $z>0$; but no direct sum
decomposition of $E$ has each of the three lines as a sum of its summands.
\end{exampleD}

Over an algebraically closed field of characteristic $p$ the cases of
equality are described by \Cref{thm:P4}.  Equality at one $z>0$ again implies
equality at every $z>0$.  After the $U_i$ are replaced by their images in
$B_1$ and the indices with $c_i=0$ are deleted, equality holds exactly when
$\sum_ic_i\dim U_i=\dim B_1$, the condition~\eqref{eq:BL} for $E=B_1$
holds with equality when $K$ is the space of linear forms whose $p^e$-th
powers vanish in $B$, for every $e\ge0$, and $B$ is presented by these vanishing powers together with relations inside
the subalgebras generated by the intersections of the spaces of $p^e$-th
powers of the $U_i$, taken over sets of indices of total weight one and at
every Frobenius level $e\ge0$.  In particular (\Cref{cor:simple}), if $k$ is
algebraically closed of characteristic $p$, $B$ has no linear relations,
$\dim E\ge2$, all $c_i>0$, $\sum_ic_i\dim U_i=\dim E$ and
$\sum_ic_i\dim(U_i\cap K)<\dim K$ for every subspace $0\ne K\ne E$, then
equality holds at some $z>0$ if and only if $B=\Sym E/(v^{p^h}:v\in E)$ for
some $h\ge1$; Example~D is the case $h=1$ for three lines in a plane.

\subsection{Several generators}
Theorem~A concerns cyclic modules.  Let $M$ be a finite-dimensional graded
$\Sym E$-module generated by its degree-zero part $T=M_0$, with $b=\dim T\ge1$,
fix $z>0$, and for a subspace $A\subseteq T$ put
\[
  r(A)=\sum_{j\ge0}z^j\dim\bigl((\Sym E)A\bigr)_j,\qquad
  r_i(A)=\sum_{j\ge0}z^j\dim\bigl((\Sym U_i)A\bigr)_j ,
\]
where $(\Sym U)A$ is the $\Sym U$-submodule of $M$ generated by $A$.  The
function $r$ is submodular on the subspaces of $T$; let $0=T_0\subsetneq
T_1\subsetneq\dots\subsetneq T_\kappa=T$ be its Harder--Narasimhan filtration for
the slope $r(A)/\dim A$ (\Cref{sec:modules}), with $b_l=\dim(T_l/T_{l-1})$,
$q_l=(r(T_l)-r(T_{l-1}))/b_l$ and $q_{il}=(r_i(T_l)-r_i(T_{l-1}))/b_l$.

\begin{theoremF}[\Cref{thm:modules}]
Let $k$ be a field of characteristic zero, $E\ne0$ a finite-dimensional
$k$-vector space, and $U_1,\dots,U_m\subseteq E$ and $c_1,\dots,c_m\ge0$
satisfying~\eqref{eq:BL}; put $s=\sum_ic_i$, so that $s\ge1$.  Let $M$, $T$,
$b$, $z$, $r$ and $r_i$ be as above.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the generators are balanced at $z$, that is,
$r(A)\ge(\dim A/b)\,r(T)$ for every subspace $A\subseteq T$, then
\[
  \frac{r(T)}{b}\;\le\;\prod_{i=1}^m\Bigl(\frac{r_i(T)}{b}\Bigr)^{c_i}.
\]
\item In general $q_l\le\prod_iq_{il}^{c_i}$ for every $l$, and
\[
  \Bigl(\sum_{l=1}^\kappa b_l\,q_l^{1/s}\Bigr)^s\;\le\;\prod_{i=1}^m r_i(T)^{c_i};
  \quad\text{equivalently}\quad
  \log r(T)+(s-1)H_{1/s}(\lambda)\le\sum_{i=1}^mc_i\log r_i(T),
\]
where $\lambda$ is the probability vector on $b$ points taking the value
$q_l/r(T)$ on $b_l$ of them, and $H_\alpha$ is the R\'enyi entropy of order
$\alpha$ (read as Shannon entropy, multiplied by $0$, when $s=1$).
\item In particular $r(T)\le\prod_ir_i(T)^{c_i}$.
\end{enumerate}
\end{theoremF}

The balance condition in (a) is imposed at the given $z$, and it genuinely
depends on $z$ (\Cref{rem:zdep}); Theorem~F is a statement about one $z$ at a
time.  For $b=1$ the balance condition is automatic, $M\cong B$ is a graded
quotient of $\Sym E$, and~(a) is Theorem~A(a) at the given $z$.  The
balance condition in~(a) cannot be dropped, and equality can hold in~(b) for a
module whose generators are not balanced (\Cref{ex:modules}).  Theorem~F makes no assertion about the cases of
equality.

\subsection{A statistical reading}
Theorem~A(b) applies to any ideal, and for the vanishing ideal of a finite set
of points it becomes a statement about polynomial regression.  Let
$V=\R^n$, let $\mathcal X=\{x_1,\dots,x_M\}\subseteq V$ be a nonempty
design, and let $r_d(\mathcal X)$ be the rank of its design matrix for all
monomials of degree at most $d$, that is, the largest $R$ for which the
coefficients of some $R$ polynomials of degree at most $d$ are jointly
identifiable from observations at $\mathcal X$ (\Cref{sec:stat}).  For a
subspace $U$ of the space $V^\vee$ of linear measurements, let
$r_d(\mathcal X;U)$ be the rank of the design that records only the
measurements $u(x_k)$, $u\in U$, with polynomial features of degree at most
$d$ in them.

\begin{corollaryE}[\Cref{cor:design,cor:regression}]
Let $U_1,\dots,U_m\subseteq V^\vee$ and $c_1,\dots,c_m\ge0$
satisfy~\eqref{eq:BL} for $E=V^\vee$.  Then for every nonempty finite design
$\mathcal X\subseteq V$ and every $d\ge0$,
\[
  r_d(\mathcal X)\;\le\;\prod_{i=1}^m r_d(\mathcal X;U_i)^{c_i}.
\]
Consequently, in the Gaussian linear model
$y_k=\sum_{l=1}^R\theta_l\,p_l(x_k)+\eps_k$ with $\theta\in\R^R$,
polynomials $p_l$ of degree at most $d$ and independent errors
$\eps_k\sim\mathcal N(0,\sigma^2)$, $\sigma>0$ known, the Fisher information
matrix of $\theta$ has rank at most $\prod_ir_d(\mathcal X;U_i)^{c_i}$, and
if $\theta$ is identifiable then $R\le\prod_ir_d(\mathcal X;U_i)^{c_i}$; if
moreover $r_d(\mathcal X;U_i)\le r$ for every $i$, then
$R\le r^{\,c_1+\dots+c_m}$.
\end{corollaryE}

The restricted designs do not determine the full one: the full $2^3$
factorial design and its half fraction have the same projection onto every
pair of factors (the full $2^2$ factorial, replicated twice for the full
design), while at degree two their ranks are $7$ and $4$
(\Cref{ex:factorial}).  When the measurement subspaces are not spanned by
subsets of one basis the bound can be smaller than both the number of
design points and the number of monomials (\Cref{ex:antidiag}).  The proof of
Theorem~A in characteristic zero also has a statistical reading:
$\log P_B(z)$ is the log-partition function of a one-parameter exponential
family of Gibbs states, the inequality compares it with the log-partition
functions of the restricted families, and, for data in geometric position,
near equality in $\dim B\le\prod_i(\dim B[U_i])^{c_i}$ forces the partial
traces with $c_i>0$ of the maximally mixed state of the inverse system of $B$
to be close in trace norm to the maximally mixed states of the inverse
systems of the $B[U_i]$ (\Cref{prop:near}).

\subsection{The methods}
The proof of Theorem~G (\Cref{sec:quotient}) is an induction over tight subspaces
$K\subseteq E$.  Over a tight subspace the data split, by a one-parameter
degeneration $t\mapsto g_t$ with $g_t=t$ on $K$ and $1$ on a complement, into data on $K$
and on the quotient, for which the theorem holds by induction; the test is kept
balanced through the degeneration by a lattice replacement over $k[[t]]$ in the manner
of Langton (\Cref{sec:langton}).  The split case is proved by amplifying the test to
tensor powers $\pi^{\otimes N}$, restricting the generator space $W^{\otimes N}$ to a
subspace of exponentially small relative codimension on which the principal flag of
the rank of the test is almost balanced (\Cref{thm:trim}), applying the theorem on the
quotient to each balanced layer of that principal flag, and then to a threshold
quotient of it, chosen by a layer-cake integral, with the theorem on $K$.  In the
split case $\pi$ does not stay balanced when a factor is eliminated, and this is
what the trimming and the threshold quotients repair.  The Hilbert-series inequality is the case
$W=k$ with flags that vanish on the relations of $B$ and of the $B[U_i]$.

The Hilbert-series results of the later sections use other tools as well.
In characteristic zero, over $\C$ and with a Hermitian inner product on $E$,
we realize the dual of $B$ by its inverse system $\Ac=I^\perp\subseteq\Sym E$
for the Fischer inner product, a space of polynomials closed under
differentiation.  The algebra $\Sym E$ with the Fischer inner product is the
bosonic Fock space of $E$, and an orthogonal decomposition $E=U\oplus U^\perp$
factors it as a tensor product.  Closure under differentiation puts $\Ac$
inside $\Ac_U\otimes\Sym U^\perp$, where $\Ac_U$ is the inverse system of
$B[U]$ (\Cref{lem:support}); hence every state supported on $\Ac$ has its
partial trace to the modes of $U$ supported on $\Ac_U$.  We apply this to the
Gibbs state $z^N\Pi_\Ac/P_B(z)$, where $N$ is the degree operator; its entropy
plus $\log z$ times its mean degree is $\log P_B(z)$.  In geometric position
the degree operator splits as $N=\sum_ic_iN_{U_i}$, and the geometric
Brascamp--Lieb inequality for the von Neumann entropy of bosonic modes
(\Cref{lem:entropy}) together with the Gibbs variational principle on each
$\Ac_{U_i}$ gives Theorem~A with constant one.  Data satisfying
only~\eqref{eq:BL} are reduced to geometric position by removing excess
dimension, approximately balancing the subspaces, and passing to a limit in
which the ideal and the subspaces move together.  For modules the generators
enter as a quantum memory, and a second balancing, of the memory, is needed.
The cases of equality in Theorem~C come from the equality case of the Gibbs
principle.

In characteristic $p$ we argue instead inside the finite algebras $R(E)=\Sym E/(v^q:v\in E)$, $q=p^h$, which
factor as tensor products over direct sums and are preserved by $GL(E)$
(\Cref{sec:frobenius}).  Entropy is replaced by a variational entropy of
weighted flags of graded subspaces (\Cref{sec:flags}).  We prove a
conditional form of the inequality with an auxiliary space by induction on
$\dim E$, splitting the subspaces along a tight subspace by a one-parameter
degeneration.  Two difficulties arise: the auxiliary state can lose its balance
when a factor is traced out, which we repair by trimming tensor powers of the
auxiliary space along subspaces of exponentially small relative codimension;
and it can lose its balance in the degeneration, which we repair by a lattice
replacement over $k[[t]]$ in the manner of Langton.  The cases of equality in
characteristic $p$ come from a freeness bound, a semistability property of
tensor products of filtrations, and a derivation at each Frobenius level.

\subsection{Relation to other work}
Inequalities of Brascamp--Lieb type go back to Brascamp and
Lieb~\cite{BrascampLieb} and Lieb~\cite{Lieb90}; the geometric case is due to
Ball~\cite{Ball} for unit vectors and to Barthe~\cite{Barthe} for orthogonal
projections onto subspaces of arbitrary dimension; Lieb~\cite{Lieb90} showed
that Gaussians are extremizers (see~\cite[Theorem~1.9]{BCCT08}), and Bennett, Carbery, Christ and
Tao~\cite[Example~1.6, Definition~2.1 and Proposition~2.8]{BCCT08} treat geometric data of any rank.
The finiteness theory is due to Bennett, Carbery, Christ and
Tao~\cite{BCCT08,BCCT10}, and the extremizers of the geometric
inequality were described by Valdimarsson~\cite{Valdimarsson}.  The coordinate
cases go back to Loomis and Whitney~\cite{LoomisWhitney}, Shearer's
lemma~\cite{CGFS}, Finner~\cite{Finner} and Bollob\'as and
Thomason~\cite{BollobasThomason}, and we claim no priority for the case in
which all the $U_i$ are spanned by subsets of one basis.  For subspaces such
as three lines in a plane no basis has this property.
For a subspace $S$ of a tensor product $V_1\otimes\dots\otimes V_n$ of
$n\ge2$ finite-dimensional vector spaces, Gromov's tensorial reduction
inequality~\cite[\S5.8]{Gromov} gives in particular
$(\dim S)^{n-1}\le\prod_{j=1}^n\dim S_{\hat\jmath}$, where $S_{\hat\jmath}$ is
the smallest subspace of $\bigotimes_{l\ne j}V_l$ whose tensor product with
$V_j$ contains $S$; see also~\cite[Theorem~9.7 and \S10]{KLSS}, where it is
proved in full, together with the case of equality, in which $S$ is a tensor
product of subspaces of the $V_j$.  It is, in the words
of~\cite[\S9.4]{KLSS}, a tensorial analogue of the classical projection
inequalities of Loomis--Whitney and Shearer, with the factors $V_j$ in the
role of the coordinates.
For finite sets of points $\mathcal X$ and linear maps $\pi_i$, Brascamp--Lieb
inequalities with constant one,
$|\mathcal X|\le\prod_i|\pi_i(\mathcal X)|^{c_i}$, are due to Christ,
Demmel, Knight, Scanlon and Yelick~\cite{CDKSY}, for torsion-free discrete
abelian groups and, with weights at most one, over an arbitrary
field~\cite[Theorem~2.5]{CDKSY}; we claim no priority for \Cref{rem:finite}.
The entropy inequality of \Cref{lem:entropy} is related to the quantum
Brascamp--Lieb dualities of Berta, Sutter and Walter~\cite{BSW} and to a
bosonic Gaussian theorem of De Palma and Trevisan~\cite[Theorem~1]{DPT} for
quantum Brascamp--Lieb data with a conditioning system; see also
Carlen and Lieb~\cite{CarlenLieb} for Brascamp--Lieb inequalities in
non-commutative integration.  We include a short proof of the case we use, by a
loss semigroup in place of their heat semigroup, in the spirit of the
heat-flow proofs of Carlen, Lieb and Loss~\cite{CLL} and Carlen and
Cordero-Erausquin~\cite{CCE}; it rests on the strong subadditivity of von
Neumann entropy~\cite{LiebRuskai}.
The balancing step is the statement that data satisfying the Brascamp--Lieb
conditions lie in the closure of geometric position, which is known through
the work of Barthe~\cite{Barthe}, Bennett, Carbery, Christ and
Tao~\cite{BCCT08} and Garg, Gurvits, Oliveira and Wigderson~\cite{GGOW}; the
balancing of the memory in \Cref{sec:modules} is an instance of operator
scaling~\cite{Gurvits,GGOW}.  We include short proofs in the form we need.
The filtration in Theorem~F is the Harder--Narasimhan filtration of a
submodular function on a lattice of subspaces, in the sense of slope
semistability for quiver representations~\cite{King,Reineke} (see
also~\cite{IOS}, where these filtrations are computed by algorithms that use
submodularity) and of
principal partitions~\cite{Fujishige}; the principal flags of
\Cref{sec:flags} are of the same kind.  The induction over tight subspaces in \Cref{sec:quotient,sec:frobenius} has the shape
of the induction over critical subspaces in the finiteness theory of Bennett,
Carbery, Christ and Tao~\cite{BCCT08,BCCT10} (see \Cref{sec:q-statement}), and its lattice replacement follows
Langton's elementary modifications~\cite{Langton}; the semistability of tensor products of
filtrations used in \Cref{sec:charp-equality} is of the type proved for weakly
admissible filtered isocrystals by Faltings and
Totaro~\cite{Faltings,Totaro} in $p$-adic Hodge theory; the positive-characteristic
form used in \Cref{sec:charp-equality} is proved here.  The algebra $\Sym E/(v^q:v\in E)$ is the quotient of $\Sym E$ by the
Frobenius power $\mathfrak m^{[q]}$ of its irrelevant ideal, the basic object
of Hilbert--Kunz theory~\cite{Kunz,Monsky}.
The name ``algebraic Brascamp--Lieb inequality'' is used in the literature for
integral inequalities with polynomial maps~\cite{Duncan,Gressman}; the
inequalities of this paper are of a different kind.  Inverse systems go back
to Macaulay~\cite{Macaulay}; see~\cite{IarrobinoKanev}.  The description of the
polynomial models identifiable from a design by the quotient of the
polynomial ring by the ideal of the design is due to Pistone and
Wynn~\cite{PistoneWynn}, and invariant theory and Brascamp--Lieb inequalities
have entered statistics through maximum likelihood estimation in Gaussian
group models~\cite{AKRS,DMW}.

\subsection{Organization}
\Cref{sec:flags,sec:langton} contain the calculus of weighted flags and the balanced
specialization.  \Cref{sec:quotient} proves Theorem~G and deduces Theorem~A(a)
(\Cref{cor:noentropy}).  \Cref{sec:fock} sets up the Fock space, inverse systems, the
support lemma, the entropy inequality and the Gibbs principle;
\Cref{sec:main} proves Theorems~A and~B in characteristic zero by that route, and the parts of their
proofs that do not depend on the characteristic; \Cref{sec:equality} proves Theorem~C and
discusses Example~D, and \Cref{sec:modules} proves Theorem~F.
\Cref{sec:frobenius} proves Theorem~A in characteristic $p$ by entropy of flags,
and \Cref{sec:charp-equality} describes the cases of equality there.
\Cref{sec:stat} gives the statistical reading.

\subsection{Versions}
Version~2 added Theorem~G, the quotient-test inequality with its proof (\Cref{sec:quotient}),
the trimming theorem (\Cref{thm:trim}) and the proof of Theorem~A(a) from them
(\Cref{cor:noentropy}), and reordered the sections so that these come first; the statements of Theorems~A--F and their
other proofs are as in the first version.  Version~3 writes out several standard
arguments, adds exact references and corrects the description of the work of
Christ, Demmel, Knight, Scanlon and Yelick; no result changes.

\section{Weighted flags and principal flags}
\label{sec:flags}

This section collects the calculus of weighted flags of graded vector spaces
over any field that the induction of \Cref{sec:quotient} uses; entropy of flags
enters only in \Cref{sec:frobenius}.  Fix
$z>0$.  All vector spaces in this section are finite-dimensional and graded,
and all subspaces, maps and flags are graded.  For such a space $X$ put
\[
  |X|=\sum_dz^d\dim X_d ,
\]
so that $|X\otimes Y|=|X|\,|Y|$ and $|\cdot|$ is additive in exact sequences.
Two flags of $X$ have a common adapted basis: a homogeneous basis such that
every member of both flags is spanned by a subset of it.  Indeed, let
$0=A_0\subsetneq\dots\subsetneq A_s=X$ and $0=B_0\subsetneq\dots\subsetneq B_t=X$
be the flags and $C_{ij}=A_i\cap B_j$, so that $C_{i-1,j}\cap C_{i,j-1}=C_{i-1,j-1}$;
dimensions are counted in each degree.  For each $(i,j)$ with $i,j\ge1$ choose
homogeneous vectors of $C_{ij}$ whose classes form a basis of
$C_{ij}/(C_{i-1,j}+C_{i,j-1})$.  By induction on $i+j$, the vectors chosen for
the pairs $(i',j')$ with $i'\le i$ and $j'\le j$ span $C_{ij}$, and, since
$\dim(C_{i-1,j}+C_{i,j-1})=\dim C_{i-1,j}+\dim C_{i,j-1}-\dim C_{i-1,j-1}$,
their number telescopes to $\dim C_{ij}$; so they form a basis of $C_{ij}$.  For
$(i,j)=(s,t)$ this is a basis of $X$ in which every $A_i=C_{it}$ and every
$B_j=C_{sj}$ is spanned by a subset.  Logarithms are
natural, and $0\log0=0$.

\subsection{Weighted flags}
A \emph{weighted flag} $\sigma$ on $X$ is a flag $0=X_0\subsetneq
X_1\subsetneq\dots\subsetneq X_a=X$ with numbers
$0\le\alpha_1\le\dots\le\alpha_a$, the \emph{densities}; its \emph{mass} is the
function on subspaces
\begin{equation}
  m_\sigma(S)=\sum_{j=1}^a\alpha_j\bigl(|S\cap X_j|-|S\cap X_{j-1}|\bigr)
  =\alpha_a|S|-\sum_{j<a}(\alpha_{j+1}-\alpha_j)|S\cap X_j| .
  \label{eq:mass}
\end{equation}
It is a \emph{state} if $m_\sigma(X)=1$, and then its \emph{entropy} is
$\Sf(\sigma)=-\sum_j|X_j/X_{j-1}|\,\alpha_j\log\alpha_j$.  In a basis adapted to
the flag, a basis vector $e$ of degree $d$ in the layer $j$ carries the weight
$p_e=z^d\alpha_j$; then $m_\sigma(S)=\sum_{e}p_e$ over the basis vectors of
$S$ whenever $S$ is spanned by a subset of the basis, and
$\Sf(\sigma)=-\sum_ep_e\log\alpha(e)$.  For example, the \emph{uniform state}
of a quotient $X/J$, with density $0$ on $J$ and $1/|X/J|$ on $X$, has
$m_\sigma(S)=|\mathrm{im}(S\to X/J)|/|X/J|$ and $\Sf(\sigma)=\log|X/J|$.

A \emph{cost flag} $f$ is a flag $F_1\subsetneq\dots\subsetneq F_c=X$ with
real values $f_1\ge\dots\ge f_c$; high cost comes first.  Its partition
function is $Z(f)=\sum_j|F_j/F_{j-1}|e^{-f_j}$, and for a real function $m$ on
the subspaces of $X$ with $m(0)=0$ we put
\begin{equation}
  \pair mf=\sum_{j=1}^cf_j\bigl(m(F_j)-m(F_{j-1})\bigr)
  =\sum_{j<c}(f_j-f_{j+1})\,m(F_j)+f_c\,m(X),
  \label{eq:pairing}
\end{equation}
and $\pair\sigma f=\pair{m_\sigma}f$.  The weighted flag $e^{-f}$, with the
same flag and densities $e^{-f_j}$, has
$m_{e^{-f}}(T)=Z(f|_T)$ for every subspace $T$, where $f|_T$ is the restricted
cost flag $F_j\cap T$.  The restriction of a weighted or cost flag to a
subspace, and its induced flag on a quotient or a subquotient, carry the
inherited values.  If $V'\subseteq\tilde T$ are subspaces, the flag induced by
$\sigma$ on $\tilde T/V'$ has mass $m_\sigma(\tilde T')-m_\sigma(V')$ on
$\tilde T'/V'$, because
$|(X_j\cap\tilde T'+V')/V'|=|X_j\cap\tilde T'|-|X_j\cap V'|$; in particular
$Z$ of an induced cost flag on $\tilde T/V'$ is $Z(f|_{\tilde T})-Z(f|_{V'})$.
On a tensor product, the product of weighted flags has the products of the
densities, and the sum $f\boxplus g$ of cost flags has the sums of the values,
on the tensor product filtrations; in product bases, entropies of states add,
partition functions multiply, and $\pair{\sigma^{\otimes N}}{f^{\boxplus N}}=
N\pair\sigma f$ for a state $\sigma$.

A \emph{pivot set} of a subspace $S\subseteq X$, for a homogeneous basis of
$X$, is a set $P$ of basis vectors such that the coordinate projection of $S$
onto their span is an isomorphism; its weight for $\sigma$ is $\sum_{e\in
P}p_e$, for a basis adapted to the flag of $\sigma$.

\begin{lemma}\label{lem:flags}
Let $\sigma$ be a weighted flag on $X$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $m_\sigma$ is increasing and submodular.
\item For a basis adapted to the flag of $\sigma$, every pivot set of $S$ has
weight at most $m_\sigma(S)$, with equality for the pivot set chosen greedily
in order of decreasing density.
\item If $\sigma$ is a state and $f$ a cost flag with finite values,
$\Sf(\sigma)\le\log Z(f)+\pair\sigma f$, with equality if and only if, in a
common adapted basis, $p_e=z^{\deg e}e^{-f(e)}/Z(f)$ for every basis vector.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By~\eqref{eq:mass}, $m_\sigma$ is a nonnegative multiple of $|S|$ minus a
nonnegative combination of the functions $S\mapsto|S\cap X_j|$, which are
supermodular; increments are nonnegative because $\alpha_j\ge0$.  (b) Degree
by degree, the pivot sets of $S$ are the bases of the column matroid of a
matrix of $S$, and the greedy basis has maximal weight.  Processing the layers
in decreasing order, the greedy basis takes, among the coordinates outside
$X_{j-1}$, as many as the rank of the projection of $S$ to those coordinates,
which is $|S|-|S\cap X_{j-1}|$; so it takes $|S\cap X_j|-|S\cap X_{j-1}|$ in
layer $j$, and its weight is $m_\sigma(S)$.  (c) In a common adapted basis put
$q_e=z^{\deg e}e^{-f(e)}/Z(f)$.  Then
$\sum_ep_e\log(p_e/q_e)=-\Sf(\sigma)+\pair\sigma f+\log Z(f)$ is a relative
entropy of probability vectors, hence nonnegative, and zero exactly when
$p=q$.
\end{proof}

\subsection{Principal flags}
Let $r$ be an increasing submodular function on the subspaces of $X$ with
$r(0)=0$, taking finitely many values; every function of this kind below has
values determined by finitely many dimensions.  Let $J_1$ be the largest
subspace minimizing $r(S)/|S|$ over nonzero $S$: minimizers are closed under
sums, since for minimizers $A,A'$ of ratio $\gamma$,
$r(A+A')\le r(A)+r(A')-r(A\cap A')\le\gamma|A+A'|$.  Repeating with the
contracted function $S/J_1\mapsto r(S)-r(J_1)$ on $X/J_1$ gives a flag
$J_1\subsetneq J_2\subsetneq\dots$ with densities
$\gamma_j=(r(J_j)-r(J_{j-1}))/|J_j/J_{j-1}|$, strictly increasing by the
maximality of each $J_j$.  The weighted flag $\pr(r)=(J_\bullet,\gamma_\bullet)$
is the \emph{principal flag} of $r$.

\begin{lemma}\label{lem:principal}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $r(S)\ge m_{\pr(r)}(S)$ for every $S$, with equality for $S=J_j$.
\item If $r(X)=1$, then $\Sf(\pr(r))=\inf_f\{\log Z(f)+\pair rf\}$ over cost
flags $f$ with finite values.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Equality on the $J_j$ holds by construction.  By submodularity,
$r(S)\ge r(S\cap J_1)+r(S+J_1)-r(J_1)$; here $r(S\cap J_1)\ge\gamma_1|S\cap
J_1|$, and by induction on the number of layers $r(S+J_1)-r(J_1)$ is at least
the mass of $(S+J_1)/J_1$ for the principal flag of the contracted function,
which is $\sum_{j\ge2}\gamma_j|(S\cap J_j)/(S\cap J_{j-1})|$ because
$((S+J_1)\cap J_j)/((S+J_1)\cap J_{j-1})\cong(S\cap J_j)/(S\cap J_{j-1})$ for
$j\ge2$.  (b) By the second form of~\eqref{eq:pairing} and~(a),
$\pair rf\ge\pair{\pr(r)}f$, since $f_j-f_{j+1}\ge0$ and $r(X)=m_{\pr(r)}(X)$;
so \Cref{lem:flags}(c) gives $\Sf(\pr(r))\le\log Z(f)+\pair rf$.  If
$\gamma_1>0$, the cost $-\log\gamma_j$ on $J_j$ has $Z=r(X)=1$ and
$\pair r{-\log\gamma}=\Sf(\pr(r))$.  If $\gamma_1=0$, take the value $K$ on
$J_1$ instead and let $K\to\infty$.
\end{proof}

\subsection{Marginals and balance}
For a state $\sigma$ on $W\otimes Y$, the function $S\mapsto m_\sigma(S\otimes
Y)$ on subspaces of $W$ is increasing and submodular with value $1$ on $W$; its
principal flag $\sigma_W$ is the \emph{marginal} of $\sigma$ on $W$.  Put
$\Delta_W(\sigma)=\log|W|-\Sf(\sigma_W)$, and call $\sigma$ \emph{balanced over
$W$} if $m_\sigma(S\otimes Y)\ge|S|/|W|$ for every subspace $S\subseteq W$.

\begin{lemma}\label{lem:balanced}
$\Delta_W(\sigma)\ge0$, with equality if and only if $\sigma$ is balanced over
$W$.
\end{lemma}

\begin{proof}
\Cref{lem:flags}(c) with $f=0$ gives $\Sf(\tau)\le\log|W|$ for every state
$\tau$ on $W$, with equality only if all densities of $\tau$ are equal.  If
$\sigma$ is balanced, the minimal ratio is $1/|W|$, attained at $W$, so
$\sigma_W$ has the single layer $W$ and $\Delta_W(\sigma)=0$.  Conversely, if
$\Delta_W(\sigma)=0$, then $\sigma_W$ has a single density $1/|W|$, and
\Cref{lem:principal}(a) gives $m_\sigma(S\otimes Y)\ge|S|/|W|$.
\end{proof}

\subsection{Eliminating a factor}
For a cost flag $f$ with finite values on $W\otimes Y$ put
$r_f(S)=Z(f|_{S\otimes Y})=m_{e^{-f}}(S\otimes Y)$ for $S\subseteq W$, an
increasing submodular function.  Let $J_j$, $\gamma_j$ be its principal flag
and densities, $d_j=|J_j/J_{j-1}|$; then $\gamma_1>0$, since
$r_f(S)\ge e^{-\max f}|S|\,|Y|$.  Let $G_W(f)$ be the cost flag on $W$ with
value $-\log\gamma_j$ on $J_j$, and for $0<\theta<1$ put
\[
  T_\theta(f)=\sum_jd_j\gamma_j^\theta,\qquad
  \Phi_{W,\theta}(f)=\frac1\theta\log\frac{T_\theta(f)}{|W|},\qquad
  \Phi_W(f)=\frac1{|W|}\sum_jd_j\log\gamma_j=\lim_{\theta\downarrow0}\Phi_{W,\theta}(f).
\]
When $W=k$ in degree zero, $\Phi_W(f)=\log Z(f)$.  Shifting $f$ by a constant
$s$ shifts $\Phi_W(f)$ and $\Phi_{W,\theta}(f)$ by $-s$.  For a flag $b$ on $W$
with positive decreasing values (a cost flag with positive values) write
$\Tr h(b)=\sum_j|B_j/B_{j-1}|\,h(b_j)$.

\begin{lemma}\label{lem:variational}
\[
  |W|\Phi_W(f)=\inf_{b>0}\bigl\{\pair{r_f}b-|W|-\Tr\log b\bigr\},\qquad
  T_\theta(f)=\inf_{b>0}\bigl\{\theta\pair{r_f}b+(1-\theta)\Tr
  b^{-\theta/(1-\theta)}\bigr\},
\]
the infima over flags $b$ on $W$ with positive decreasing values, attained at
$b=1/\gamma$ and at $b=\gamma^{\theta-1}$ on the principal flag.
\end{lemma}

\begin{proof}
By~\eqref{eq:pairing} and \Cref{lem:principal}(a),
$\pair{r_f}b\ge\pair{\pr(r_f)}b$, with equality if $b$ lives on the principal
flag.  In a common adapted basis of $b$ and the principal flag, with weights
$w_e=z^{\deg e}$, $\pair{\pr(r_f)}b=\sum_ew_e\gamma(e)b(e)$.  The scalar
inequalities $\log x\le bx-1-\log b$ and $x^\theta\le\theta
bx+(1-\theta)b^{-\theta/(1-\theta)}$ for $x,b>0$, the second being the weighted
arithmetic--geometric mean inequality, applied with $x=\gamma(e)$ and summed
with the weights $w_e$, give the lower bounds; they are equalities at
$b=1/x$ and $b=x^{\theta-1}$, which are decreasing along the principal flag.
\end{proof}

\begin{lemma}\label{lem:threeconseq}
Let $f$ have finite values.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $0\ne S\subseteq W$, then
$\Phi_{S,\theta}(f|_{S\otimes Y})\le\Phi_{W,\theta}(f)+\theta^{-1}\log(|W|/|S|)$.
\item $\Phi_{W^{\otimes N},\theta}(f^{\boxplus N})\le N\,\Phi_{W,\theta}(f)$,
where $f^{\boxplus N}$ is regarded on $W^{\otimes N}\otimes Y^{\otimes N}$.
\item If $f$ is on $W\otimes X\otimes Y$ and $g=G_{W\otimes X}(f)$ is obtained
by eliminating $Y$, then $\Phi_{W,\theta}(g)\le\Phi_{W,\theta}(f)$ and
$\Phi_W(g)\le\Phi_W(f)$, where on the left $X$ is eliminated and on the right
$X\otimes Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The claim is $T_\theta(f|_{S\otimes Y})\le T_\theta(f)$.  Restrict the
optimal $b$ for $W$ to $S$.  By~\eqref{eq:pairing}, with $b_j-b_{j+1}\ge0$,
$b_c>0$ and $r_f$ increasing, $\pair{r_f|_S}{b|_S}\le\pair{r_f}b$; and every
layer of the restricted flag has size at most that of the corresponding layer,
so the trace term does not increase.  (b) The claim is
$T_\theta(f^{\boxplus N})\le T_\theta(f)^N$.  In a basis of $W\otimes Y$
adapted to the flag $\{B_j\otimes Y\}$ of the optimal $b$ and to the flag of
$f$, $\pair{r_f}b=\sum_ez^{\deg e}e^{-f(e)}b(e)$; in the product bases the
trial flag $b^{\otimes N}$ (the exponential of the $N$-fold
$\boxplus$ of $\log b$, whose members are the sums of tensor products of
members of $b$) gives $\pair{r_{f^{\boxplus N}}}{b^{\otimes
N}}=\pair{r_f}b^N$ and $\Tr(b^{\otimes N})^{-\theta/(1-\theta)}=(\Tr
b^{-\theta/(1-\theta)})^N$, and both $\pair{r_f}b$ and $\Tr
b^{-\theta/(1-\theta)}$ equal $T_\theta(f)$ at $b=\gamma^{\theta-1}$.  (c) For
$S\subseteq W$, $r_g(S)=m_{e^{-g}}(S\otimes X)$ is the mass of $S\otimes X$ for
the principal flag of $T\mapsto Z(f|_{T\otimes Y})$ on $W\otimes X$, so
$r_g(S)\le r_f(S)$ by \Cref{lem:principal}(a).  The right sides
in \Cref{lem:variational} are increasing in the function $r$, by the second
form of~\eqref{eq:pairing}.
\end{proof}

\begin{lemma}[conditional cost chain]\label{lem:costchain}
Let $f$ be a cost flag with finite values on $A\otimes D$ and $g=G_A(f)$.  Let
$0=J_0\subsetneq\dots\subsetneq J_s=A$ be a flag with layers $A_j=J_j/J_{j-1}$
of sizes $d_j$, let $\tau$ be a state on $A$ with this flag and densities
$\lambda_1\le\dots\le\lambda_s$, and put $p_j=\lambda_jd_j$.  Let $f_j$ be the
cost flag induced by $f$ on $A_j\otimes D=(J_j\otimes D)/(J_{j-1}\otimes D)$.
Then
\[
  \sum_jp_j\,\Phi_{A_j}(f_j)\;\le\;-\pair\tau g.
\]
\end{lemma}

\begin{proof}
Let $r=r_f$, with principal flag $L_l$ and densities $\gamma_l$.  In a common
adapted basis of the flags $J$ and $L$ let $d_{jl}$ be the sizes of the double
layers.  On $A_j$ use the flag induced by the $L_l$.  The increments of
$r_{f_j}$ along it are
$v_{jl}=r\bigl(J_{j-1}+(J_j\cap L_l)\bigr)-r\bigl(J_{j-1}+(J_j\cap L_{l-1})\bigr)$,
by additivity of $Z$ over subquotients.  For every $a$ and $b'$,
\[
  \sum_{j\ge a,\,l\le b'}v_{jl}\le r(J_{a-1}+L_{b'})-r(J_{a-1})
  \le r(L_{b'})-r(J_{a-1}\cap L_{b'})\le\sum_{j\ge a,\,l\le b'}\gamma_ld_{jl}.
\]
For the first inequality, $\sum_{l\le b'}v_{jl}=r(J_{j-1}+J_j\cap
L_{b'})-r(J_{j-1})$, and submodularity in the form
$r(P'+Q)-r(P')\le r(P+Q)-r(P)$ for $P\subseteq P'$, with $P=J_{a-1}+J_{j-1}\cap
L_{b'}$, $P'=J_{j-1}$ and $Q=J_j\cap L_{b'}$, bounds it by
$r(J_{a-1}+J_j\cap L_{b'})-r(J_{a-1}+J_{j-1}\cap L_{b'})$; these telescope over
$j\ge a$.  The second is submodularity, and the third is
\Cref{lem:principal}(a), with equality on $L_{b'}$.  Write
$\lambda_j=\sum_{a\le j}\mu_a$ and $1/\gamma_l=\sum_{b'\ge l}\nu_{b'}$ with
$\mu_a,\nu_{b'}\ge0$; multiplying the inequality by $\mu_a\nu_{b'}$ and adding
gives $\sum_{jl}\lambda_jv_{jl}/\gamma_l\le\sum_{jl}\lambda_jd_{jl}$.  The
first formula of \Cref{lem:variational} on $A_j$ with the trial flag
$1/\gamma_l$ on the induced flag, whose layers have sizes $d_{jl}$, gives
$d_j\Phi_{A_j}(f_j)\le\sum_l\bigl(v_{jl}/\gamma_l+d_{jl}\log\gamma_l-d_{jl}\bigr)$.
Multiplying by $\lambda_j$ and adding,
$\sum_jp_j\Phi_{A_j}(f_j)\le\sum_{jl}\lambda_jd_{jl}\log\gamma_l=-\pair\tau g$.
\end{proof}

\subsection{Splitting a state}
Let $\sigma$ be a state on $A\otimes Y$ and $J_0\subsetneq\dots\subsetneq J_s$ a
flag of $A$.  Put $p_j=m_\sigma(J_j\otimes Y)-m_\sigma(J_{j-1}\otimes Y)$, and
for $p_j>0$ let $\sigma_j$ be the flag induced by $\sigma$ on $A_j\otimes Y$,
with densities divided by $p_j$; it is a state.

\begin{lemma}\label{lem:split}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Sf(\sigma)=-\sum_jp_j\log p_j+\sum_jp_j\Sf(\sigma_j)$.
\item $\pair\sigma f\ge\sum_jp_j\pair{\sigma_j}{f_j}$ for every cost flag $f$
on $A\otimes Y$, where $f_j$ is induced on $A_j\otimes Y$.
\item If the flag is that of the marginal $\tau=\sigma_A$, with densities
$\lambda_j$, then $p_j=\lambda_j|A_j|$, each $\sigma_j$ is balanced over $A_j$,
and $\Sf(\sigma)-\Sf(\tau)=\sum_jp_j\bigl(\Sf(\sigma_j)-\log|A_j|\bigr)$.
\item For every state $\rho$ on $W$, every cost flag $f$ with finite values on
$W\otimes Y$ and $0<\theta<1$,
$-\pair\rho{G_W(f)}\le\Phi_{W,\theta}(f)+\theta^{-1}\bigl(\log|W|-\Sf(\rho)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In a common adapted basis of the flag of $\sigma$ and of
$\{J_j\otimes Y\}$, $\sigma_j$ has the probabilities $p_e/p_j$ and densities
$\alpha(e)/p_j$ on the basis vectors of the layer $j$; this is the chain rule
for $-\sum_ep_e\log\alpha(e)$.  (b) By the second form
of~\eqref{eq:pairing}, it suffices that for each member $F$ of the flag of $f$,
$m_\sigma(F)\ge\sum_j\bigl(m_\sigma(J_{j-1}\otimes Y+F\cap(J_j\otimes Y))
-m_\sigma(J_{j-1}\otimes Y)\bigr)$; and
$m_\sigma(F)=\sum_j\bigl(m_\sigma(F\cap(J_j\otimes Y))-m_\sigma(F\cap(J_{j-1}\otimes
Y))\bigr)$, each term of which dominates the corresponding term on the right
by submodularity, in the form used in the proof of \Cref{lem:costchain}.  (c)
The masses $p_j$ are the increments of the principal flag, by
\Cref{lem:principal}(a).  For $J_{j-1}\subseteq S\subseteq J_j$ the
choice of $J_j$ gives
$m_\sigma(S\otimes Y)-m_\sigma(J_{j-1}\otimes Y)\ge\lambda_j|S/J_{j-1}|$, which
is balance of $\sigma_j$ since $p_j=\lambda_j|A_j|$.  The last formula
follows from~(a) and $\Sf(\tau)=-\sum_jp_j\log(p_j/|A_j|)$.  (d) Apply
\Cref{lem:flags}(c) to $\rho$ with the cost $\theta G_W(f)$, whose partition
function is $T_\theta(f)$.
\end{proof}

\begin{lemma}[balance tensorizes]\label{lem:tensorbalance}
If $\sigma$ on $W\otimes Y$ and $\sigma'$ on $W'\otimes Y'$ are states balanced
over $W$ and $W'$, then $\sigma\otimes\sigma'$ is balanced over $W\otimes W'$.
\end{lemma}

\begin{proof}
Let $S\subseteq W\otimes W'$, $V=W\otimes Y$ and $T=S\otimes Y\subseteq
V\otimes W'$.  Let $v_1,\dots,v_r$ be a homogeneous basis of $V$ adapted to the
flag of $\sigma$, in order of increasing density, and $V_{\le a}$ the span of
$v_1,\dots,v_a$.  Let $T_a\subseteq W'$ be the space of coefficients at $v_a$
of the elements of $T\cap(V_{\le a}\otimes W')$, so that each slice records the
coordinate of highest density, and $|T|=\sum_az^{\deg v_a}|T_a|$.  A pivot set
of $T\otimes Y'$ is obtained by taking, for each $a$, the vectors $v_a$ times a
pivot set of $T_a\otimes Y'$ (the matrix is block triangular).  Taking greedy
pivot sets for $\sigma'$ in each slice, \Cref{lem:flags}(b) and the balance of
$\sigma'$ give
\[
  m_{\sigma\otimes\sigma'}(S\otimes Y\otimes Y')\ge\sum_az^{\deg
  v_a}\alpha(v_a)\,m_{\sigma'}(T_a\otimes Y')\ge\frac1{|W'|}\sum_az^{\deg
  v_a}\alpha(v_a)|T_a|=\frac{m_{\sigma\otimes1}(T)}{|W'|},
\]
where $\sigma\otimes1$ has the densities $\alpha(v_a)$ on $v_a\otimes W'$; the
last equality holds because these slices are the greedy pivot order for
$\sigma\otimes1$ (\Cref{lem:flags}(b)).  Slicing $T=S\otimes Y$ instead along a
homogeneous basis of $W'$, with slices $S_b\otimes Y$, the same argument and the
balance of $\sigma$ give $m_{\sigma\otimes1}(T)\ge\sum_bz^{\deg
w_b}|S_b|/|W|=|S|/|W|$.
\end{proof}

\section{Balanced specialization}
\label{sec:langton}

Let $\mathcal O=k[[t]]$ and $\mathcal K=k((t))$.  A quiver is
\emph{bipartite} if each arrow goes from a source vertex to a sink vertex.  For
a finite bipartite quiver, a representation $M$ over $\mathcal K$ and a linear
function $\theta$ on dimension vectors with real coefficients, $M$ is
\emph{semistable} if $\theta(\dim M)=0$ and $\theta(\dim P)\le0$ for every
subrepresentation $P$; the same definitions apply over $k$.  A system of
\emph{lattices} is a choice of free $\mathcal O$-submodules of full rank
$\Lambda_v\subseteq M_v$ mapped into each other by the arrows; its special
fiber is the representation $\Lambda_v/t\Lambda_v$ over $k$.

\begin{lemma}\label{lem:langton}
If $M$ is semistable, it has a system of lattices with semistable special
fiber.
\end{lemma}

\begin{proof}
Lattices exist: choose lattices at the sinks, and at each source a lattice
multiplied by a power of $t$ large enough that the finitely many arrows map it
into the sink lattices.  For a nonzero representation $P$ over $k$ put
$\mu(P)=\theta(\dim P)/\dim P$, with $\dim P$ the total dimension.  Suppose the
special fiber $M_0$ of a system $\Lambda$ is not semistable, so that its
maximal slope $\mu_{\max}$ is positive.  The subrepresentations of slope
$\mu_{\max}$ are closed under sums, since $\theta(P\cap P')\le\mu_{\max}\dim(P\cap
P')$; let $P$ be the largest, so that every nonzero subrepresentation of
$M_0/P$ has slope less than $\mu_{\max}$.  Replace $\Lambda$ by the preimage
$\Lambda'$ of $P$; its special fiber $M_0'$ is an extension
$0\to M_0/P\to M_0'\to P\to0$, since $t\Lambda/t\Lambda'\cong\Lambda/\Lambda'$.
For a nonzero subrepresentation $Q$ of $M_0'$, $\theta(Q)$ is the sum of
$\theta$ of $Q\cap(M_0/P)$, of slope less than $\mu_{\max}$ when nonzero, and of
$\theta$ of the image of $Q$ in $P$, of slope at most $\mu_{\max}$; so the
maximal slope does not increase, and if it does not decrease, the new largest
destabilizing subrepresentation meets $M_0/P$ trivially and maps injectively
to $P$.  The pair (maximal slope, dimension of the largest destabilizing
subrepresentation) takes finitely many values and does not increase
lexicographically, so if we never reach a semistable special fiber, from some
step $s$ on the destabilizing subrepresentations $P_j$ map isomorphically onto
their predecessors.  Then at each vertex choose an $\mathcal O$-basis $e\cup f$
of $\Lambda^{(s)}$ with $e$ lifting a basis of $P_s$.  By induction on $j$,
$\Lambda^{(s+j)}=\langle e^{(j-1)}\rangle+t^j\langle f\rangle$ with
$e^{(0)}=e$ and $e^{(j)}\equiv e^{(j-1)}$ modulo $t^j\langle f\rangle$: the kernel
of $\Lambda^{(s+j)}/t\Lambda^{(s+j)}\to\Lambda^{(s+j)}/t\Lambda^{(s+j-1)}\cong
P_{s+j-1}$ is spanned by the classes of $t^jf$, and $P_{s+j}$ is a complement to
it, hence spanned by classes of vectors $e^{(j-1)}+t^j(\text{combinations of
}f)$, which we take as $e^{(j)}$.  The $e^{(j)}$ converge $t$-adically to
$e^{(\infty)}$, and $\bigcap_j\Lambda^{(j)}=\langle e^{(\infty)}\rangle$, a
saturated sublattice preserved by the arrows.  Its generic fiber is a
subrepresentation of $M$ with the dimension vector of $P_s$, so $\theta>0$ on
it, contradicting the semistability of $M$.
\end{proof}

The argument uses only that $\mathcal O$ is a complete discrete valuation ring
with residue field $k$.  We apply it to weighted flags.  Let $W$ and $R$ be
graded spaces over $k$, and let $\sigma$ be a state on $(W\otimes R)\otimes\mathcal
K$ with flag $V_1\subsetneq\dots\subsetneq V_s$ and strictly increasing
densities $\alpha_1<\dots<\alpha_s$, balanced over $W\otimes\mathcal K$.  For a
$\mathcal K$-subspace $V$ of $(W\otimes R)\otimes\mathcal K$, its \emph{limit} is
the image in $W\otimes R$ of the saturated lattice $V\cap(W\otimes R\otimes\mathcal
O)$; it has the same graded dimensions.

\begin{lemma}\label{lem:balancedspec}
There is a graded $h\in GL(W)(\mathcal K)$ such that the limits $V_{j,0}$ of the
spaces $(h^{-1}\otimes1)V_j$ form a flag of $W\otimes R$ which, with the
densities $\alpha_j$, is a state balanced over $W$.
\end{lemma}

\begin{proof}
By~\eqref{eq:mass}, balance over $W$ is the condition
\begin{equation}
  \sum_{j<s}(\alpha_{j+1}-\alpha_j)\,|V_j\cap(S\otimes R)|
  \le\bigl(\alpha_s|R|-1/|W|\bigr)|S|\qquad(S\subseteq W).
  \label{eq:balancequiver}
\end{equation}
Consider the bipartite quiver with a sink for each degree $d$ of $W$, a source
for each $j<s$ and each degree $e$, and an arrow from the source $(j,e)$ to the
sink $d$ for each element of a homogeneous basis of $R$ of degree $e-d$; the
representation has the spaces $W_d\otimes\mathcal K$ and $(V_j)_e$, and the
arrows take the corresponding coefficients.  Give the source $(j,e)$ the
weight $(\alpha_{j+1}-\alpha_j)z^e>0$ and the sink $d$ the weight
$-(\alpha_s|R|-1/|W|)z^d$.  Since
$\sum_{j<s}(\alpha_{j+1}-\alpha_j)|V_j|=\alpha_s|W||R|-1$, the total weight is
zero.  For given sink subspaces $S_d$, the largest compatible source subspaces
are $(V_j\cap(S\otimes R))_e$, so the representation is semistable if and only
if~\eqref{eq:balancequiver} holds.  \Cref{lem:langton} gives a system of
lattices with semistable special fiber.  Write the sink lattices as
$h_d(W_d\otimes\mathcal O)$ with $h_d\in GL(W_d)(\mathcal K)$, put
$h=\bigoplus_dh_d$, and apply $h^{-1}\otimes1$; the source lattices
$\Lambda_j$ then lie in $N_j=(h^{-1}\otimes1)V_j\cap(W\otimes R\otimes\mathcal O)$.
Each source map $\Lambda_j/t\Lambda_j\to W\otimes R$ is injective, because a
kernel vector at a source spans a subrepresentation of positive weight.  Hence
$\Lambda_j=N_j$: if $n\in N_j\setminus\Lambda_j$ and $m\ge1$ is least with
$t^mn\in\Lambda_j$, then $t^mn\notin t\Lambda_j$ but its image in $W\otimes R$ is
zero.  So the special fiber has the sources $V_{j,0}$, the limits of the
$(h^{-1}\otimes1)V_j$; they are nested because the $N_j$ are, and
semistability of the special fiber is~\eqref{eq:balancequiver} for them.
\end{proof}

\section{Induction over tight subspaces with quotient tests}
\label{sec:quotient}

This section proves the main result, \Cref{thm:quotient}: a Brascamp--Lieb
inequality for linear quotient tests over a graded exponential strict
polynomial functor, for instance the symmetric algebra in any characteristic.
The proof is an induction over tight subspaces, in which states are replaced by
linear quotients and no entropy inequality beyond the weighted
arithmetic--geometric mean inequality is used.  The calculus of weighted
flags is in \Cref{sec:flags}, and the balanced specialization in
\Cref{sec:langton}.

\subsection{Ambient functors, tests and the statement}
\label{sec:q-statement}

Let $k$ be a field.  A \emph{graded exponential strict polynomial functor} is a
functor $R$ from finite-dimensional $k$-vector spaces to graded commutative
$k$-algebras such that each graded piece $R(-)_d$ is a strict polynomial
functor of finite degree in the sense of Friedlander and
Suslin~\cite{FriedlanderSuslin}, $R(V)$ is graded in nonnegative degrees with
$R(V)_0=k$, each $R(V)_d$ is finite-dimensional,
and multiplication, which is a morphism of strict polynomial functors, gives natural isomorphisms $R(V)\otimes R(V')\to
R(V\oplus V')$.

Strict polynomial functors are defined on free modules over every
commutative $k$-algebra and commute with base change: a strict polynomial
functor $F$ assigns to $V,V'$ a polynomial map
$F_{V,V'}\colon\operatorname{Hom}_k(V,V')\to\operatorname{Hom}_k(F(V),F(V'))$,
that is, a morphism of affine $k$-schemes, and the functor axioms are
identities between such morphisms~\cite[\S2, Definition~2.1 and the
identification of polynomial maps with morphisms of schemes before
it]{FriedlanderSuslin}; for $F$ homogeneous of degree $d$, to give $F_{V,V'}$ is
to give a $k$-linear map
$\Gamma^d\operatorname{Hom}_k(V,V')\to\operatorname{Hom}_k(F(V),F(V'))$~\cite[\S2,
the paragraph before Lemma~2.7]{FriedlanderSuslin} (see
also~\cite[Remark~2.2]{Krause}).
Taking points with values in a commutative
$k$-algebra $A$ gives a functor $F_A$ on the free $A$-modules $V\otimes_kA$,
with $F_A(V\otimes_kA)=F(V)\otimes_kA$ and $F_A(f)=F_{V,V'}(f)$ for
$f\in\operatorname{Hom}_k(V,V')\otimes_kA=\operatorname{Hom}_A(V\otimes_kA,V'\otimes_kA)$,
compatibly with every homomorphism of $k$-algebras $A\to A'$.  A morphism of
strict polynomial functors is a family of $k$-linear maps compatible with
these polynomial maps~\cite[\S2]{FriedlanderSuslin}, so its $A$-linear
extension is natural for $F_A$; in particular, degree by degree, the
multiplication of $R$ and the isomorphisms $R(V)\otimes R(V')\to R(V\oplus V')$
extend to $A$ and remain isomorphisms; since every finitely generated free
$A$-module is isomorphic to some $V\otimes_kA$, this applies, through an
$A$-linear automorphism, to every splitting of $V\otimes_kA$ into free
submodules.  In the same way, a family of subspaces
$G(V)\subseteq F(V)$ is a strict polynomial subfunctor as soon as $F_A(f)$ maps
$G(V)\otimes_kA$ into $G(V')\otimes_kA$ for every $A$ and every $A$-linear $f$:
take for $A$ the coordinate ring of $\operatorname{Hom}_k(V,V')$ and for $f$ the
universal point.

Examples are $\Sym$ in every characteristic, the truncation $\Sym V/(v^q:v\in
V)$ in characteristic $p$ with $q$ a power of $p$, the algebra $\Gamma_{<q}(V)$
spanned by the divided power monomials with all exponents less than $q$, and
tensor products and Frobenius twists of these.  We check the last three.
(i) Let $q$ be a power of $p=\operatorname{char}k$.  In the divided power
algebra $\Gamma(V)$, whose pieces $\Gamma^d$ are strict polynomial
functors~\cite[\S2]{FriedlanderSuslin}, $x^{[i]}x^{[j]}=\binom{i+j}{i}x^{[i+j]}$;
if $i,j<q\le i+j$, adding $i$ and $j$ in base $p$ carries into the digit of
$q$, so $p$ divides $\binom{i+j}{i}$ by Kummer's theorem.  Hence the span
$\Gamma_{<q}(V)$ of the divided power monomials with all exponents less than
$q$, in a basis $x_1,\dots,x_n$ of $V$, is a subalgebra, also after extension
of scalars to any $A$.  For an $A$-linear $f\colon V\otimes_kA\to V'\otimes_kA$,
$\Gamma(f)$ is the algebra homomorphism with $\Gamma(f)(v^{[i]})=(fv)^{[i]}$,
and for $i<q$ the element $(\sum_la_lx'_l)^{[i]}=\sum_{|\beta|=i}a^\beta
x'^{[\beta]}$ lies in $\Gamma_{<q}(V')\otimes_kA$; so $\Gamma(f)$ maps
$\Gamma_{<q}(V)\otimes_kA$ into $\Gamma_{<q}(V')\otimes_kA$.  With $A=k$ and $f$
invertible this shows that $\Gamma_{<q}(V)$ does not depend on the basis, and by
the preceding paragraph its pieces are strict polynomial functors.  It is
exponential because $\Gamma$ is: in a basis of $V\oplus V'$ adapted to the sum,
the monomials with exponents less than $q$ are the products of such monomials
for $V$ and for $V'$.  (ii) With $q$ as in (i), for every $A$ the ideal of
$\Sym(V)\otimes_kA$ generated by the $q$-th powers of the elements of
$V\otimes_kA$ is spanned by the monomials with some exponent at least $q$, in
any basis of $V$, because $(\sum_ja_jx_j)^q=\sum_ja_j^qx_j^q$; it is
$(v^q:v\in V)\otimes_kA$, and $\Sym(f)$ maps it into the corresponding ideal for
$V'$, since $\Sym(f)(x^q)=f(x)^q$.  So the pieces of $(v^q:v\in V)$ are strict
polynomial subfunctors of those of $\Sym$, the pieces of the quotient are
strict polynomial functors (the universal point of the preceding paragraph
preserves the subfunctor, hence induces polynomial maps on the quotients), and the quotient is exponential by
\Cref{lem:frob}(b).  (iii) If $R$ and $R'$ are graded exponential strict
polynomial functors, so is $V\mapsto R(V)\otimes R'(V)$, graded by total degree:
its pieces are finite direct sums of the functors $R(V)_d\otimes R'(V)_e$, whose
polynomial maps $f\mapsto R(f)\otimes R'(f)$ are composites of morphisms of
schemes, its multiplication is the tensor product of those of $R$ and $R'$, and
$R(V\oplus V')\otimes R'(V\oplus V')\cong R(V)\otimes R'(V)\otimes
R(V')\otimes R'(V')$ after the factors are reordered.  For $h\ge1$, so is the
Frobenius twist $V\mapsto R(V^{(h)})$, where $V\mapsto V^{(h)}=V\otimes_{k,\phi^h}k$,
with $\phi$ the Frobenius of $k$, is a strict polynomial functor of degree
$p^h$~\cite[\S2]{FriedlanderSuslin}: its
polynomial maps are the composites $\operatorname{Hom}(V,V')\to
\operatorname{Hom}(V^{(h)},V'^{(h)})\to\operatorname{Hom}(R(V^{(h)}),R(V'^{(h)}))$,
and $(V\oplus V')^{(h)}=V^{(h)}\oplus V'^{(h)}$.

Fix $R$ and put $R_a(V)=R(V^{\oplus a})=R(V)^{\otimes a}$ for $a\ge1$.  For a
subspace $U\subseteq E$, $R_a(U)\subseteq R_a(E)$ is a subalgebra (the
inclusion $R(U)\to R(E)$ is split by a complement), and $R_a(E)=R_a(U)\otimes
R_a(U')$ for a complement $U'$.  Fix $z>0$.  For a graded space $X$ with
finite-dimensional pieces and nonnegative degrees put $|X|=\sum_dz^d\dim X_d$
when this is finite.

A \emph{weighted flag} $\varphi$ on a graded space $X$ is a flag
$X_1\subsetneq\dots\subsetneq X_s=X$ with densities $0\le\alpha_1<\dots<\alpha_s$
and mass $m_\varphi(S)=\sum_j\alpha_j(|S\cap X_j|-|S\cap X_{j-1}|)$, as in
\Cref{sec:flags}, except that the first density may be $0$.  We call $\varphi$
\emph{finitely supported} if either $X$ is finite-dimensional, or
$\alpha_1=0$ and $X_1\supseteq X_{>D}$ for some $D$ (the elements of degree
greater than $D$); then every $m_\varphi(S)$ is finite and depends only on the
image of $S$ in $X/X_{>D}$.  We use $\log0=-\infty$, $0^\theta=0$ for $\theta>0$, and $0^0=1$.  For a
finitely supported weighted flag $\varphi$ on $W\otimes R_a(U)$, with $W$ a
finite-dimensional graded space in nonnegative degrees, let $J_j,d_j,\gamma_j$
be the principal flag of $r_\varphi(S)=m_\varphi(S\otimes R_a(U))$ on $W$, and
\[
  \Gamma_W(\varphi)=\Bigl(\prod_j\gamma_j^{d_j}\Bigr)^{1/|W|},\qquad
  \Gamma_{W,\theta}(\varphi)=\Bigl(\frac1{|W|}\sum_jd_j\gamma_j^\theta\Bigr)^{1/\theta}
  \quad(0<\theta<1),
\]
so that $\Gamma_W=e^{\Phi_W}$, $\Gamma_{W,\theta}=e^{\Phi_{W,\theta}}$ in the
notation of \Cref{sec:flags}, and $\Gamma_{W,\theta}\downarrow\Gamma_W$ as
$\theta\downarrow0$.  The flag $\varphi$ is \emph{admissible} if all its members
are $R_a(U)$-submodules, and its \emph{extension} $\hat\varphi$ to
$W\otimes R_a(E)$ has the members $R_a(E)F_j$ and the same densities.

A \emph{quotient test} is a surjection $\pi\colon W\otimes R_a(E)\to Q$ of graded
spaces, with $Q\ne0$ finite-dimensional (so $\pi$ vanishes in all large
degrees).  Write $Q(S)=\pi(S\otimes R_a(E))$ for $S\subseteq W$.  The test is
\emph{balanced} if
\begin{equation}
  |Q(S)|\ \ge\ \frac{|S|}{|W|}\,|Q|\qquad\text{for every graded subspace }S\subseteq W;
  \label{eq:qbalance}
\end{equation}
it is \emph{geometrically balanced} if \eqref{eq:qbalance} holds after
extension of scalars to $\kb$.  For a weighted flag $\psi$ with members $F_l$ and
densities $\alpha_l$ on $W\otimes R_a(E)$ put $h(F)=|\pi(F)|$ and
\[
  \log D_Q(\psi)=\frac1{|Q|}\sum_l\bigl(h(F_l)-h(F_{l-1})\bigr)\log\alpha_l,
\]
the logarithm of the geometric mean of the densities on the image flag of $Q$
(with $0\cdot\log0=0$; $D_Q(\psi)=0$ if a zero density has a nonzero image).

\begin{theorem}\label{thm:quotient}
Let $k$ be a field, $R$ a graded exponential strict polynomial functor, $E$ a
finite-dimensional $k$-vector space, $U_1,\dots,U_m\subseteq E$ subspaces and
$c_1,\dots,c_m\ge0$ real numbers satisfying~\eqref{eq:BL} over $\kb$.  Let
$a\ge1$, let $W\ne0$ be a finite-dimensional graded $k$-space in nonnegative
degrees, let $\pi\colon W\otimes R_a(E)\to Q$ be a geometrically balanced
quotient test, and for each $i$ let $\varphi_i$ be a finitely supported
admissible weighted flag on $W\otimes R_a(U_i)$.  Then
\begin{equation}
  \frac{|Q|}{|W|}\prod_{i=1}^mD_Q(\hat\varphi_i)^{c_i}
  \ \le\ \prod_{i=1}^m\Gamma_W(\varphi_i)^{c_i}.
  \label{eq:quotient}
\end{equation}
\end{theorem}

If $k$ is perfect, balance over $k$ implies balance over $\kb$ (\Cref{lem:qfield}),
so that over a perfect field the test need only be balanced over $k$.

A configuration $(E;U_1,\dots,U_m;c_1,\dots,c_m)$ is \emph{exact}, and a
subspace $K\subseteq E$ is \emph{tight}, in the sense of~\eqref{eq:exact}
(\Cref{sec:frobenius}): the configuration is exact if~\eqref{eq:BL} holds and
$\sum_ic_i\dim U_i=\dim E$, and then $K$ is tight if
$\sum_ic_i\dim(U_i\cap K)=\dim K$.

For $k$ algebraically closed of characteristic $p$, an exact configuration, $R(V)=\Sym V/(v^q:v\in V)$ and flags $\varphi_i$ with no zero density, with $\sigma_Q$ the uniform state of $Q$ and costs
$f_i=-\log\varphi_i$, \eqref{eq:quotient} is \Cref{thm:P2} for uniform quotient
states, since $\Sf(\sigma_Q)=\log|Q|$,
$\pair{\sigma_Q}{\hat f_i}=-\log D_Q(\hat\varphi_i)$ and
$\Phi_W(f_i)=\log\Gamma_W(\varphi_i)$.  The difference lies in the proof, which
uses no entropy inequality beyond the weighted arithmetic--geometric mean
inequality, and in the ambient, which may be $\Sym$ in every
characteristic.

\begin{corollary}\label{cor:noentropy}
\Cref{thm:main}\textup{(a)} holds for every field $k$, in every characteristic,
and for all real weights satisfying~\eqref{eq:BL} over $\kb$.
\end{corollary}

The induction in the proof of \Cref{thm:quotient} runs over tight subspaces of
$E$, as in the induction over critical subspaces of Bennett, Carbery, Christ
and Tao~\cite[Lemmas~4.6--4.8 and Theorem~1.15]{BCCT08} and \cite[\S4]{BCCT10},
who split the data over a critical subspace and its quotient and induct on the
dimension, for integral Brascamp--Lieb inequalities.  Here that skeleton is run
on the graded dimensions of quotients of exponential algebras, where
$U\mapsto\log\dim B[U]$ is not submodular, and it is closed by tensor-power
amplification with the small-codimension restriction of \Cref{thm:trim} and a
layer-cake decomposition of a principal flag into threshold quotients.
Entropy-free proofs of the geometric inequality
are classical~\cite{Ball,Barthe}; for finite sets in vector spaces over any
field, with weights at most one, and for torsion-free discrete abelian groups,
the corresponding inequality with constant one is due to Christ, Demmel,
Knight, Scanlon and Yelick~\cite{CDKSY}.

\subsection{Zero densities and finite support}

The lemmas of \Cref{sec:flags} concern increasing submodular functions $r$ on
the subspaces of a finite-dimensional graded space $W$, with $r(0)=0$, through
their principal flags, slopes $\gamma_j$ (strictly increasing, and positive
except possibly $\gamma_1$) and sizes $d_j$.  We use them when $\gamma_1=0$,
with $T_\theta(r)=\sum_jd_j\gamma_j^\theta$ and $|W|\Phi_W=\sum_jd_j\log\gamma_j$.

\begin{lemma}[zero densities]\label{lem:zero}
Let $W$ be a finite-dimensional graded space, $Y$ a graded space with
finite-dimensional pieces in nonnegative degrees, $\varphi$ a finitely supported
weighted flag on $W\otimes Y$, and $r=r_\varphi$, $r(S)=m_\varphi(S\otimes Y)$ for
$S\subseteq W$, with principal flag $J_j$, sizes $d_j$ and slopes $\gamma_j\ge0$; put
$|W|\log\Gamma_W(\varphi)=\sum_jd_j\log\gamma_j$ and $T_\theta(r)=\sum_jd_j\gamma_j^\theta$
for $0<\theta<1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every flag $b$ on $W$ with positive decreasing values,
\[
  |W|\log\Gamma_W(\varphi)\le\pair rb-|W|-\Tr\log b,\qquad
  T_\theta(r)\le\theta\pair rb+(1-\theta)\Tr b^{-\theta/(1-\theta)},
\]
and both are infima over such $b$.  If $\gamma_1>0$ they are attained at $b=1/\gamma$
and $b=\gamma^{\theta-1}$ on the principal flag; if $\gamma_1=0$ the first is $-\infty$.
\item For $0\ne S\subseteq W$, $T_\theta(r|_S)\le T_\theta(r)$, where
$r|_S=r_{\varphi|_{S\otimes Y}}$.  For $N\ge1$, $T_\theta(r_{\varphi^N})\le T_\theta(r)^N$,
where $\varphi^N$ is the product flag on $W^{\otimes N}\otimes Y^{\otimes N}$.  If
$Y=X\otimes Y'$ and $g$ is the principal flag on $W\otimes X$ of $T\mapsto
m_\varphi(T\otimes Y')$ \textup{(}\Cref{lem:support-finite}\textup{)}, then $r_g\le r$, so
$T_\theta(r_g)\le T_\theta(r)$ and $\Gamma_W(g)\le\Gamma_W(\varphi)$.
\item Let $W=A$ and $Y=D$, let $0=J'_0\subsetneq\dots\subsetneq J'_s=A$ be a flag with
layers $A_j$ of sizes $d'_j$, $\tau$ a state on $A$ with this flag and densities
$\lambda_1\le\dots\le\lambda_s$, $p_j=\lambda_jd'_j$, and $\varphi_j$ the flag induced by
$\varphi$ on $A_j\otimes D$.  Let $d_{jl}$ be the sizes of the double layers of the
flags $J'_\bullet$ and $J_\bullet$, in a common adapted basis.  Then
\[
  \sum_jp_j\log\Gamma_{A_j}(\varphi_j)\le\sum_{j,l}\lambda_jd_{jl}\log\gamma_l,
\]
the terms with $p_j=0$ omitted on the left and those with $\lambda_jd_{jl}=0$ on the
right.  If $\gamma_1=0$ and $d_{j1}>0$, then $\Gamma_{A_j}(\varphi_j)=0$.
\item Let $C,D\subseteq E$ with $C\cap D=0$, so that $R_a(C\oplus D)=R_a(C)\otimes
R_a(D)$; let $X$ be a graded $R_a(C)$-module with finite-dimensional pieces in
nonnegative degrees and $\psi$ a finitely supported weighted flag on $X\otimes R_a(D)$
whose members are $R_a(C\oplus D)$-submodules.  Then every member of the principal flag
of $T\mapsto m_\psi(T\otimes R_a(D))$ on $X$ is an $R_a(C)$-submodule.  Moreover, if $X$ is finite-dimensional, $D'$ is a graded space with
finite-dimensional pieces in nonnegative degrees, $\psi$ is a finitely supported weighted flag on $X\otimes D'$ and $Y''$ is a
finite-dimensional graded space, the principal flag of $S\mapsto m_{\psi\otimes
Y''}(S\otimes D')$ on $X\otimes Y''$ consists of the spaces $J_j\otimes Y''$, with the same
slopes, where $J_j$ is the principal flag of $T\mapsto m_\psi(T\otimes D')$.
\item If $\pi\colon W\otimes R_a(E)\to Q$ is a balanced quotient test, then
$\pi^{\otimes N}\colon W^{\otimes N}\otimes R_{aN}(E)\to Q^{\otimes N}$ is balanced over
$W^{\otimes N}$.
\end{enumerate}
\end{lemma}

For a weighted flag $\psi$ with members $F_1\subsetneq\dots\subsetneq F_s$ and
densities $\alpha_l$, summation by parts in~\eqref{eq:mass} gives
\begin{equation}
  m_\psi(T)=\alpha_1|T|+\sum_{l=2}^s(\alpha_l-\alpha_{l-1})\,\bigl|(T+F_{l-1})/F_{l-1}\bigr| ,
  \label{eq:massq}
\end{equation}
the first term read as $0$ when $\alpha_1=0$; for a finitely supported flag every term is
finite.  So a flag with the same densities and smaller members has a
larger mass; the flag induced on $T/V'$ ($V'\subseteq T$) has mass
$m_\psi(T)-m_\psi(V')$, since $|T/((T\cap F)+V')|=|T/(T\cap F)|-|V'/(V'\cap F)|$; and
$m_\psi$ is increasing and submodular, as a nonnegative combination of the functions
$T\mapsto|(T+F)/F|$ (the image of $T\cap T'$ in the finite-dimensional space $X/F$
lies in the intersection of the images of $T$ and $T'$).  In the lemma, $r$ has finite values, and it is increasing and
submodular because $S\mapsto S\otimes Y$ preserves sums and intersections.

\begin{proof}
(a) By the second form of~\eqref{eq:pairing}, since $b_j-b_{j+1}\ge0$, and by
\Cref{lem:principal}(a), $\pair rb\ge\pair{\pr(r)}b$.  In a basis of $W$ adapted to $b$
and to the principal flag, with weights $w_e=z^{\deg e}$, we have
$\pair{\pr(r)}b=\sum_ew_e\gamma(e)b(e)$, $|W|\log\Gamma_W(\varphi)=\sum_ew_e\log\gamma(e)$
and $T_\theta(r)=\sum_ew_e\gamma(e)^\theta$.  The inequalities $\log x\le bx-1-\log b$ and
$x^\theta\le\theta bx+(1-\theta)b^{-\theta/(1-\theta)}$ hold for $b>0$ and $x\ge0$ (at
$x=0$ the left sides are $-\infty$ and $0$); with $x=\gamma(e)$, $b=b(e)$, summed with the
weights $w_e$, they give the two bounds.  For the infima let $b_K$ live on the principal
flag, with the value $1/\gamma_j$ (respectively $\gamma_j^{\theta-1}$) on each layer with
$\gamma_j>0$ and the value $K$ on the first layer if $\gamma_1=0$; for $K$ larger than the
other values it is decreasing.  As $r(J_j)-r(J_{j-1})=d_j\gamma_j$, the first form
of~\eqref{eq:pairing} gives $\pair r{b_K}=\sum_{\gamma_j>0}d_j$ (respectively
$\sum_{\gamma_j>0}d_j\gamma_j^\theta=T_\theta(r)$), whatever $K$ is.  If $\gamma_1>0$ the right
sides at $b_K$ are $|W|\log\Gamma_W(\varphi)$ and $T_\theta(r)$.  If $\gamma_1=0$ they are
$-d_1+\sum_{\gamma_j>0}d_j\log\gamma_j-d_1\log K\to-\infty$ and
$T_\theta(r)+(1-\theta)d_1K^{-\theta/(1-\theta)}\to T_\theta(r)$ as $K\to\infty$.

(b) Restriction: for $b$ on $W$, let $b|_S$ have the members $B_j\cap S$ and the same
values.  By the second form of~\eqref{eq:pairing}, with $b_j-b_{j+1}\ge0$, $b_c>0$ and $r$
increasing, $\pair{r|_S}{b|_S}\le\pair rb$; the layers of $b|_S$ are no larger than those
of $b$, so $\Tr(b|_S)^{-\theta/(1-\theta)}\le\Tr b^{-\theta/(1-\theta)}$.  By (a) for $r|_S$,
$T_\theta(r|_S)\le\theta\pair rb+(1-\theta)\Tr b^{-\theta/(1-\theta)}$ for every $b$, and by (a)
for $r$ the infimum of the right side is $T_\theta(r)$.  Tensor powers: fix $b$, a
homogeneous basis of $W$ adapted to it, and a homogeneous basis of $W\otimes Y$ adapted
to the flag $B_j\otimes Y$ and to $\varphi$ (degree by degree); each basis vector $e$ has a
density $\alpha(e)$ and a value $b(e)$.  Basis vectors of degree above the support degree
lie in the first member, so $\alpha(e)=0$ for them, and
$r(B_j)=\sum_{e\in B_j\otimes Y}z^{\deg e}\alpha(e)$ is a finite sum; hence
$\pair rb=\sum_ez^{\deg e}\alpha(e)b(e)$.  The product basis of $(W\otimes Y)^{\otimes N}$ is
adapted to $\varphi^N$ and to $b^{\otimes N}\otimes Y^{\otimes N}$, where $b^{\otimes N}$ has
the members spanned by the products of basis vectors of $W$ with product value at least a
given number; so $\pair{r_{\varphi^N}}{b^{\otimes N}}=\pair rb^N$ and $\Tr(b^{\otimes
N})^{-\theta/(1-\theta)}=(\Tr b^{-\theta/(1-\theta)})^N$.  By (a) on $W^{\otimes N}$ with
$b=b_K$ of (a), $T_\theta(r_{\varphi^N})\le\theta T_\theta(r)^N+(1-\theta)\bigl(T_\theta(r)
+d_1K^{-\theta/(1-\theta)}\bigr)^N$, the term with $K$ present only if $\gamma_1=0$; let
$K\to\infty$.  Elimination (with $X$ and $Y'$, like $Y$, graded with
finite-dimensional pieces in nonnegative degrees, as in every use of this
part): \Cref{lem:support-finite} applies on $W\otimes X$ with $H$ its part of
degree above the support degree, and by its part (c) $r_g(S)=m_g(S\otimes X)\le
m_\varphi(S\otimes X\otimes Y')=r(S)$; and
the right sides in (a) increase with $r$, by the second form of~\eqref{eq:pairing}.

(c) The increments of $r_{\varphi_j}$ along the flag induced on $A_j$ by $J_\bullet$ are
$v_{jl}=r(J'_{j-1}+J'_j\cap J_l)-r(J'_{j-1}+J'_j\cap J_{l-1})$, by the formula for induced
flags after~\eqref{eq:massq}, on layers of sizes $d_{jl}$.  The proof of
\Cref{lem:costchain} gives, for all $a$ and $b'$, using only submodularity and
\Cref{lem:principal}(a),
\[
  \textstyle\sum_{j\ge a,\,l\le b'}v_{jl}\le\sum_{j\ge a,\,l\le b'}\gamma_ld_{jl}.
\]
If $\gamma_1=0$ and $d_{j1}>0$, take $a=j$ and $b'=1$: the right side is $0$ and the
$v$'s are nonnegative, so $v_{j1}=0$; the nonzero subspace $(J'_{j-1}+J'_j\cap J_1)/J'_{j-1}$
of $A_j$ has $r_{\varphi_j}=0$, so the first slope of $r_{\varphi_j}$ is $0$ and
$\Gamma_{A_j}(\varphi_j)=0$.  If moreover $p_j>0$, the left side of the claim is $-\infty$
and there is nothing to prove.  Otherwise $\lambda_jd_{j1}=0$ for every $j$ (if $\gamma_1=0$),
and the layers $l=1$ do not occur on the $A_j$ with $\lambda_j>0$.  Write
$\lambda_j=\sum_{a\le j}\mu_a$ and, for $l\ge l_0$ ($l_0=2$ if $\gamma_1=0$, else $l_0=1$),
$1/\gamma_l=\sum_{b'\ge l}\nu_{b'}$ with $\mu_a,\nu_{b'}\ge0$.  Multiplying the displayed
inequality by $\mu_a\nu_{b'}$ for $b'\ge l_0$ and adding gives
$\sum_{j,\,l\ge l_0}\lambda_jv_{jl}/\gamma_l+c\le\sum_{j,\,l\ge l_0}\lambda_jd_{jl}$, where
$c=\sum_j\lambda_jv_{j1}/\gamma_2\ge0$ if $l_0=2$ (the term $\gamma_1d_{j1}$ on the right
vanishing) and $c=0$ otherwise.  For $\lambda_j>0$, the first bound of (a) on $A_j$, with
the trial values $1/\gamma_l$ on the induced flag, gives
$d'_j\log\Gamma_{A_j}(\varphi_j)\le\sum_{l\ge l_0}(v_{jl}/\gamma_l+d_{jl}\log\gamma_l-d_{jl})$.
Multiplying by $\lambda_j$ and adding gives the claim.

(d) Let $x\in R_a(C)$ be homogeneous of degree $e>0$.  Under $R_a(C\oplus
D)=R_a(C)\otimes R_a(D)$, $x$ acts on $X\otimes R_a(D)$ as $x\otimes1$, so for graded
$S\subseteq X$ it maps $S\otimes R_a(D)$ onto $xS\otimes R_a(D)$ with kernel $(S\cap\ker
x)\otimes R_a(D)$, raising degrees by $e$; the induced bijection $\mu$ from
$P=(S\otimes R_a(D))/((S\cap\ker x)\otimes R_a(D))$ onto $xS\otimes R_a(D)$ satisfies
$|\mu(M)|=z^e|M|$.  Let $\psi'$ be the flag induced by $\psi$ on $P$, of mass
$r(S)-r(S\cap\ker x)$, where $r(T)=m_\psi(T\otimes R_a(D))$.  Transported by $\mu$, it is a flag on $xS\otimes R_a(D)$ with the same densities and
mass $z^e(r(S)-r(S\cap\ker x))$; since the members of $\psi$ are submodules, its members
lie in those of the restriction of $\psi$ to $xS\otimes R_a(D)$, so by~\eqref{eq:massq}
(smaller members, larger mass)
\[
  r(xS)\le z^e\bigl(r(S)-r(S\cap\ker x)\bigr).
\]
The principal flag is that of \Cref{lem:support-finite}, with $H=X_{>D_0}$ for the
support degree $D_0$ (then $H\otimes R_a(D)$ lies in the first member of $\psi$).  If $X$
is infinite-dimensional, then $H\ne0$ and $r(H)=0$, so the least slope is $0$;
the two cases below are therefore exhaustive.  If the
least slope is $0$, the first member $J_1$ is the largest subspace with $r=0$, and $r(xJ_1)\le0$, so $xJ_1\subseteq J_1$.  If $X$ is
finite-dimensional and the least ratio $\gamma_1$ is positive, then $r(xJ_1)\le
z^e\gamma_1(|J_1|-|J_1\cap\ker x|)=\gamma_1|xJ_1|$, so $xJ_1$ is $0$ or a minimizer, and
$xJ_1\subseteq J_1$.  As $R_a(C)$ is spanned by $1$ and its homogeneous elements of
positive degree, $J_1$ is a submodule.  The function induced on the finite-dimensional
$X/J_1$ is $m$ of the flag induced by $\psi$ on $(X/J_1)\otimes R_a(D)$, the quotient by
the submodule $J_1\otimes R_a(D)$, whose members are again submodules; so the argument
repeats.  For the last assertion we may assume $D'$ finite-dimensional.  Otherwise the first member of $\psi$ has density $0$ and contains $(X\otimes D')_{>c}$ for some $c$; put $D''=D'_{\le c}$.  As $X$ lies in nonnegative degrees, $T\otimes D'_{>c}$ lies in that member for $T\subseteq X$, and $S\otimes D'_{>c}$ lies in the first member of $\psi\otimes Y''$ for $S\subseteq X\otimes Y''$; so by~\eqref{eq:massq} both rank functions are unchanged when $D'$ is replaced by $D''$ and $\psi$ by its restriction to $X\otimes D''$.
 Now let $r'(S)=m_{\psi\otimes Y''}(S\otimes D')$ and $r$ as in
the statement, slice $S\subseteq X\otimes Y''$ along a homogeneous basis $(y_b)$ of $Y''$
(let $S_b\subseteq X$ be the coefficients at $y_b$ of the elements of $S$ without
coordinates at $y_{b'}$, $b'<b$), so that $|S|=\sum_bz^{\deg y_b}|S_b|$.  Pivot sets of
$S\otimes D'$ are obtained slice by slice (the matrix is block triangular), so
\Cref{lem:flags}(b) gives $r'(S)\ge\sum_bz^{\deg y_b}r(S_b)\ge\gamma_1|S|$, with equality for
$S=J_1\otimes Y''$.  If $S$ attains the least ratio $\gamma_1$, so does $S+J_1\otimes Y''$;
its slices contain $J_1$, and since $\sum_bz^{\deg y_b}(r(S_b)-\gamma_1|S_b|)\le0$ with
nonnegative terms, each slice attains the ratio $\gamma_1$ (that is, has $r=0$ if
$\gamma_1=0$) and so lies in $J_1$, the largest such subspace.  Hence $S\subseteq J_1\otimes
Y''$, and $J_1\otimes Y''$ is the first member.  The contracted problem on $(X/J_1)\otimes
Y''$ has the same form, for the flag induced on $(X/J_1)\otimes D'$, and the argument
repeats.

(e) Let $Y_0=R_a(E)_{\le D_Q}$, where $Q$ lies in degrees at most $D_Q$.  As $W$ lies in
nonnegative degrees, $\pi$ vanishes on $W\otimes R_a(E)_{>D_Q}$, so
$\pi(S\otimes R_a(E))=\pi(S\otimes Y_0)$; and $\pi^{\otimes N}$ vanishes on every pure
tensor with a block in $W\otimes R_a(E)_{>D_Q}$, so
$\pi^{\otimes N}(S\otimes R_{aN}(E))=\pi^{\otimes N}(S\otimes Y_0^{\otimes N})$ for
$S\subseteq W^{\otimes N}$.  The uniform state $\sigma$ of $Q$ on the finite-dimensional
$W\otimes Y_0$ (densities $0$ on $\ker\pi$ and $1/|Q|$) is balanced over $W$; by
\Cref{lem:tensorbalance}, which allows zero densities, $\sigma^{\otimes N}$ is balanced over
$W^{\otimes N}$.  Its first member is $\sum_n(W\otimes Y_0)^{\otimes(n-1)}\otimes\ker\pi
\otimes(W\otimes Y_0)^{\otimes(N-n)}=\ker\pi^{\otimes N}$, with density $0$, and its other
density is $1/|Q|^N$; so it is the uniform state of $Q^{\otimes N}$, and its balance is
the balance of $\pi^{\otimes N}$.
\end{proof}

Part~(a) and its proof use only that $r$ is an increasing submodular function
on the graded subspaces of $W$ with $r(0)=0$, of the kind considered in
\Cref{sec:flags}, with principal flag $J_j$, sizes $d_j$ and slopes $\gamma_j$.
So~(a) holds for every such $r$, with $\sum_jd_j\log\gamma_j$ in place of
$|W|\log\Gamma_W(\varphi)$; \Cref{lem:loss} uses it in this form.

\begin{lemma}[finite support]\label{lem:support-finite}
Let $V$ be a graded space with finite-dimensional pieces, $r$ an increasing
submodular function on the graded subspaces of $V$ with $r(0)=0$ and finite values,
and $H\subseteq V$ a graded subspace with $r(H)=0$ and $V/H$ finite-dimensional.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $r(T+H)=r(T)$ for every $T$, and $\bar r(T/H)=r(T)$, for $T\supseteq H$, is an
increasing submodular function on $V/H$ with $\bar r(0)=0$.
\item There is a largest graded subspace $Z$ of $V$ with $r(Z)=0$; it contains $H$,
$V/Z$ is finite-dimensional, and $r(T+Z)=r(T)$ for every $T$.
\end{enumerate}
The \emph{principal flag} of $r$ is the flag whose first member is $Z$, with density
$0$ (omitted if $Z=0$), followed by the pull backs to $V$ of the members of the principal
flag of the function induced by $r$ on $V/Z$, with their slopes; for finite-dimensional
$V$ this is the principal flag of \Cref{sec:flags}, and it does not depend on $H$.  Its
mass is $m(T)=\sum_{j\ge2}\gamma_j|(T\cap J_j)/(T\cap J_{j-1})|$, where $J_1=Z$ and
$\gamma_1=0$ (if $Z=0$, the sum starts at $j=1$).
\begin{enumerate}[label=\textup{(\alph*)},resume]
\item $m(T)$ is the mass of $(T+Z)/Z$ for the principal flag on $V/Z$, and $r(T)\ge m(T)$
for every $T$, with equality for the members of the principal flag.
\item For a graded subspace $V'\subseteq V$, the space $V'\cap H$ satisfies the
hypotheses for $r|_{V'}$, and the largest subspace of $V'$ on which $r$ vanishes is
$V'\cap Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By monotonicity $r(T+H)\ge r(T)$, and by submodularity $r(T+H)\le
r(T)+r(H)-r(T\cap H)\le r(T)$.  The map $T\mapsto T/H$ is a bijection between the
subspaces containing $H$ and the subspaces of $V/H$ preserving sums and intersections,
so $\bar r$ is increasing and submodular.  (b) The subspaces of $V/H$ on which $\bar r$
vanishes are closed under sums, by submodularity, so there is a largest one, $\bar Z$,
$V/H$ being finite-dimensional; let $Z$ be its pull back, so $r(Z)=0$.  If $r(T)=0$ then
$r(T+H)=0$ by (a), so $(T+H)/H\subseteq\bar Z$ and $T\subseteq Z$.  Since $V/Z$ is a
quotient of $V/H$ it is finite-dimensional, and (a) with $Z$ in place of $H$ gives
$r(T+Z)=r(T)$.  For finite-dimensional $V$ the first member of the principal flag of
\Cref{sec:flags} is $Z$ when $Z\ne0$, since the least ratio is then $0$; and $Z$ does not
depend on $H$.  (c) For $j\ge2$ we have $Z\subseteq J_{j-1}\subseteq J_j$, so by the
modular law $(T+Z)\cap J_j=(T\cap J_j)+Z$, and
\[
  \frac{(T\cap J_j)+Z}{(T\cap J_{j-1})+Z}\cong\frac{T\cap J_j}{(T\cap J_{j-1})+(T\cap J_j\cap Z)}
  =\frac{T\cap J_j}{T\cap J_{j-1}},
\]
because $T\cap Z\subseteq T\cap J_{j-1}$.  This gives the first assertion, and
\Cref{lem:principal}(a) on $V/Z$ gives $r(T)=r(T+Z)\ge m(T)$, with equality for the
members.  (d) $r(V'\cap H)=0$, and $V'/(V'\cap H)$ embeds in $V/H$; a subspace of $V'$
on which $r$ vanishes lies in $Z$ by (b).
\end{proof}

In what follows the lemmas of \Cref{sec:flags} are applied to finite-dimensional
spaces, and, for data on infinite spaces with a subspace $H$ as in
\Cref{lem:support-finite}, to the finite quotient $V/Z$; by (c) and (d) the principal
flags, masses and restrictions so obtained are those on $V$.  In particular, in
\Cref{lem:loss} and \Cref{thm:trim} a graded $V'\subseteq V$ is replaced by
$(V'+Z)/Z$, which has the same layer sizes $d_j'$ for $j\ge2$, by (c).

\subsection{Layers, and the cases of one view}

\begin{lemma}[layers]\label{lem:layers}
Let $\pi\colon A\otimes Y\to M$ be a graded surjection with $M$
finite-dimensional, $J_0=0\subsetneq J_1\subsetneq\dots\subsetneq J_s=A$ a flag of $A$
and $M_j=\pi(J_j\otimes Y)/\pi(J_{j-1}\otimes Y)$, a quotient of
$(J_j/J_{j-1})\otimes Y$.  Let $\psi$ be a weighted flag on $A\otimes Y$ with
$D_M(\psi)>0$, and $\psi_j$ the weighted flag induced on
$(J_j/J_{j-1})\otimes Y$.  Then
\[
  \log D_M(\psi)\ \le\ \sum_j\frac{|M_j|}{|M|}\log D_{M_j}(\psi_j).
\]
\end{lemma}

\begin{proof}
Let $F_l$ be the members of $\psi$, $J_j'=J_j\otimes Y$, $g(X)=|\pi(X)|$ and
$h_j(F)=g((F\cap J_j')+J_{j-1}')-g(J_{j-1}')$, the size of the image in $M_j$ of the
member of $\psi_j$ induced by $F$.  The function $g$ is submodular:
$X\mapsto\pi(X)$ preserves sums and maps $X\cap X'$ into $\pi(X)\cap\pi(X')$, and
$|\cdot|$ is modular on the subspaces of the finite-dimensional $M$.  Applying this to $X=F\cap J_j'$ and $X'=J_{j-1}'$, whose
intersection is $F\cap J_{j-1}'$, gives $h_j(F)\le g(F\cap J_j')-g(F\cap J_{j-1}')$.
Summing over $j$ and telescoping, $\sum_jh_j(F)\le g(F)$ for every member $F$,
with equality for $F=A\otimes Y$.  By summation by parts,
\[
  |M|\log D_M(\psi)=g(F_s)\log\alpha_s-\sum_{l<s}g(F_l)\,(\log\alpha_{l+1}-\log\alpha_l),
\]
where the coefficients are nonnegative (if $\alpha_1=0$, then $g(F_1)=0$ because
$D_M(\psi)>0$, and the term with $l=1$ is omitted).  Replacing $g(F_l)$ by the
smaller $\sum_jh_j(F_l)$, and $g(F_s)$ by $\sum_jh_j(F_s)=|M|$, gives
$\sum_j|M_j|\log D_{M_j}(\psi_j)$.
\end{proof}

\begin{lemma}[zero and full views]\label{lem:views}
Let $\pi\colon W\otimes R_a(E)\to Q$ be a balanced quotient test.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\varphi$ is a weighted flag on $W$ (the case $U=0$), then
$D_Q(\hat\varphi)\le\Gamma_W(\varphi)$.
\item If $\varphi$ is a finitely supported weighted flag on $W\otimes R_a(E)$
(the case $U=E$), then
\[(|Q|/|W|)\,D_Q(\varphi)\le\Gamma_W(\varphi).\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The principal flag of $m_\varphi$ is $\varphi$ itself, so
$|W|\log\Gamma_W(\varphi)=\sum_l|F_l/F_{l-1}|\log\alpha_l$.  The extension has the
members $F_l\otimes R_a(E)$, with $h_l=|Q(F_l)|\ge|Q||F_l|/|W|$ by balance.  If
$D_Q(\hat\varphi)>0$, summation by parts as in the proof of \Cref{lem:layers} gives
\[
\log D_Q(\hat\varphi)=\log\alpha_s-\sum_{l<s}\tfrac{h_l}{|Q|}(\log\alpha_{l+1}-\log\alpha_l)
\le\log\alpha_s-\sum_{l<s}\tfrac{|F_l|}{|W|}(\log\alpha_{l+1}-\log\alpha_l)=\log\Gamma_W(\varphi).
\]

(b) Let $J_j,d_j,\gamma_j$ be the principal flag of $r_\varphi(S)=m_\varphi(S\otimes R_a(E))$
on $W$, $u_j=d_j/|W|$, and $Q_j=\pi(J_j\otimes R_a(E))/\pi(J_{j-1}\otimes R_a(E))$
with $q_j=|Q_j|$ and $p_j=q_j/|Q|$.  By balance, $\sum_{j\le l}p_j\ge\sum_{j\le l}u_j$
for every $l$.  We may assume $D_Q(\varphi)>0$.  On the layer $j$ let $K_j$ be the
kernel of $(J_j/J_{j-1})\otimes R_a(E)\to Q_j$, $\psi_j$ the induced flag with
members $F^{(j)}_l$, and $m_{\psi_j}$ its total mass.  The mass of the image flag
in $Q_j$ is
$m_{\psi_j}-\sum_l\alpha_l(|K_j\cap F_l^{(j)}|-|K_j\cap F_{l-1}^{(j)}|)\le m_{\psi_j}$,
since $|F_l^{(j)}|-h_j(F_l)=|K_j\cap F_l^{(j)}|$ and $\alpha_l\ge0$; and
$m_{\psi_j}=r_\varphi(J_j)-r_\varphi(J_{j-1})=d_j\gamma_j$.  The weighted
arithmetic--geometric mean inequality on a basis of $Q_j$ adapted to the image flag
gives $D_{Q_j}(\psi_j)\le d_j\gamma_j/q_j$.  By \Cref{lem:layers},
\[
  \log D_Q(\varphi)\le\sum_jp_j\log\frac{d_j\gamma_j}{q_j}
  =\sum_jp_j\log\gamma_j-\sum_jp_j\log\frac{p_j}{u_j}+\log\frac{|W|}{|Q|}.
\]
The middle sum is a relative entropy of probability vectors, hence nonnegative.
Since $\log\gamma_j$ increases with $j$ and $p$ dominates $u$ on initial
segments, $\sum_jp_j\log\gamma_j\le\sum_ju_j\log\gamma_j=\log\Gamma_W(\varphi)$.
\end{proof}

Besides \Cref{lem:layers,lem:views}, the only entropy inequality the
computations of this section use is the nonnegativity of relative entropy of
probability vectors, that is, the weighted arithmetic--geometric mean
inequality.

\subsection{Power-sum trimming}
\label{sec:q-trim}

For an increasing submodular function $r$ with principal flag $J_j$, sizes
$d_j$ and slopes $\gamma_j$, and $0<\theta<1$, put $T_\theta(r)=\sum_jd_j\gamma_j^\theta$.

\begin{lemma}[restriction loss]\label{lem:loss}
Let $r$ be an increasing submodular function on the graded subspaces of a finite
space $V$, with principal flag as above, let $V'\subseteq V$ be a graded subspace, and
$d_j'=|(V'\cap J_j)/(V'\cap J_{j-1})|$.  Then
\[
  T_\theta(r|_{V'})\ \le\ T_\theta(r)-(1-\theta)\sum_j(d_j-d_j')\gamma_j^\theta .
\]
\end{lemma}

\begin{proof}
By \Cref{lem:variational} and \Cref{lem:zero}, $T_\theta(r)$ is the limit of the values
of $\theta\pair rb+(1-\theta)\Tr b^{-\theta/(1-\theta)}$ at the flags $b$ equal to
$\gamma_j^{\theta-1}$ on the layers with $\gamma_j>0$ and to a large $K$ on a zero
layer; at these flags $\pair rb\to T_\theta(r)$ and the trace term tends to
$\sum_jd_j\gamma_j^\theta$.  Restrict $b$ to $V'$, with the flag $V'\cap J_j$.  By
\eqref{eq:pairing}, because $b_j-b_{j+1}\ge0$ and $r$ is increasing,
$\pair{r|_{V'}}{b|_{V'}}\le\pair rb$, and the trace term of the restriction is
$\sum_jd_j'b_j^{-\theta/(1-\theta)}$.  Hence $T_\theta(r|_{V'})\le\theta
T_\theta(r)+(1-\theta)\sum_jd_j'\gamma_j^\theta$.
\end{proof}

\begin{theorem}[trimming]\label{thm:trim}
Let $C\ge1$, $N\ge2$, $n\ge1$, let $W$ be a finite-dimensional graded space and
$X_1,\dots,X_n$ graded spaces, and for each $h\le n$ let $r_h$ be an increasing
submodular function on the graded subspaces of $W\otimes X_h$ with $r_h(0)=0$ and
$r_h(W\otimes X_h)\le1$.  Suppose that $r_h$ vanishes on a largest graded subspace $Z_h$ of $W\otimes X_h$ (as in the application, \Cref{lem:visible}(a)), let $V_h=(W\otimes X_h)/Z_h$ (the visible space), and suppose that
$|V_h|\le e^{CN}$ and that every nonzero homogeneous element of $V_h$ spans a
line of size at least $e^{-CN}$.  For $S\subseteq W$ let $m_{h,S}$ be the mass
of the principal flag of the restriction $r_h|_{S\otimes X_h}$.  Then for all
$0<\epsilon,\xi<1$ there is a graded subspace $S\subseteq W$ with
\[
  1-\frac{|S|}{|W|}\le e^{2C}\,N\,n\,\epsilon^{-1}\xi
\]
such that for every $h$ and every graded $T\subseteq S$,
\[
  m_{h,S}(S\otimes X_h)-m_{h,S}(T\otimes X_h)\ \le\ \epsilon+\xi^{-1}\Bigl(1-\frac{|T|}{|S|}\Bigr).
\]
\end{theorem}

\begin{proof}
Let $\theta=1-1/N$ and $\mathcal P(S)=\sum_hT_\theta(r_h|_{S\otimes X_h})$.  The zero
layer of $r_h|_{S\otimes X_h}$ is $S\otimes X_h$ intersected with that of $r_h$, so
its positive-slope layers are subquotients of $V_h$ (\Cref{lem:support-finite}).
By H\"older's inequality $T_\theta(r_h|_{S\otimes X_h})\le(\sum_{\gamma_j>0}
d_j)^{1-\theta}(\sum_jd_j\gamma_j)^\theta\le(e^{CN})^{1/N}\cdot1$, so $0\le\mathcal P(W)\le ne^C$.  Every positive slope $\gamma$ of such a restriction has $\gamma\le
e^{CN}$, since $d_j\gamma_j\le r_h(W\otimes X_h)\le1$ and a layer of positive slope has size
at least $e^{-CN}$; hence $\gamma^\theta\ge e^{-C}\gamma$.  Start with $S=W$.  If
some graded $T\subseteq S$ with $1-|T|/|S|<\xi$ and some $h$ have
$m_{h,S}(S\otimes X_h)-m_{h,S}(T\otimes X_h)>\epsilon$, replace $S$ by $T$.  By
\Cref{lem:loss} applied to each $r_h|_{S\otimes X_h}$ and $T\otimes X_h$, no summand of
$\mathcal P$ increases, and the $h$-th decreases by at least
$N^{-1}e^{-C}\sum_j(d_j-d_j')\gamma_j=N^{-1}e^{-C}\bigl(m_{h,S}(S\otimes X_h)
-m_{h,S}(T\otimes X_h)\bigr)>e^{-C}\epsilon/N$, because
$m_{h,S}(T\otimes X_h)=\sum_jd_j'\gamma_j$ is the mass of the principal flag on
$T\otimes X_h$.  So there are at most $Nne^{2C}/\epsilon$ replacements, each
shrinking $|S|$ by a factor greater than $1-\xi$, which gives the first bound.  At the
end, a subspace $T$ with $1-|T|/|S|<\xi$ loses at most $\epsilon$; for the others the
loss is at most $m_{h,S}(S\otimes X_h)\le1\le\xi^{-1}(1-|T|/|S|)$.
\end{proof}

\subsection{Weakly balanced tests}

Let $S$ be a finite-dimensional graded space and $T$ a graded quotient of
$S\otimes R_{a'}(K)$ ($T$ finite-dimensional).  Write $T(S')$ for the image of
$S'\otimes R_{a'}(K)$.  We say $T$ is \emph{$(L,\epsilon)$-balanced} over $S$ if
\[
  1-\frac{|T(S')|}{|T|}\le L\Bigl(1-\frac{|S'|}{|S|}\Bigr)+\epsilon
  \qquad\text{for all graded }S'\subseteq S,
\]
where $L\ge1$ and $0\le\epsilon<1/2$.

\begin{lemma}[weak balance]\label{lem:weak}
Let $K$ be a space with subspaces $C_1,\dots,C_m$ and weights $c_i\ge0$ such that
\eqref{eq:quotient} holds for $(K;C_i;c_i)$, every $a'$, every $W$, every
balanced test and all finitely supported admissible flags.  Let $T$ be an
$(L,\epsilon)$-balanced quotient test over $S$, let $g_i$ be finitely supported
admissible weighted flags on $S\otimes R_{a'}(C_i)$, and let $\ell$ be the smallest
size of a nonzero homogeneous line of $S$.  Then for every $0<\theta<1$,
\[
  \frac{|T|}{|S|}\prod_iD_T(\hat g_i)^{c_i}\le\prod_i\Bigl\{\Gamma_{S,\theta}(g_i)
  \Bigl(\frac{2L}{1-2\epsilon}\Bigr)^{1/\theta}\Bigl(\frac{|S|}{\ell}\Bigr)^{2\epsilon/\theta}\Bigr\}^{c_i}.
\]
\end{lemma}

\begin{proof}
We may assume $c_i>0$ for all $i$ and $D_T(\hat g_i)>0$.  Let $G_j$, $d_j$,
$\lambda_j$ be the principal flag of $S'\mapsto|T(S')|$ on $S$, $A_j=G_j/G_{j-1}$,
$p_j=d_j\lambda_j/|T|$ and $u_j=d_j/|S|$.  The quotient $T_j=T(G_j)/T(G_{j-1})$ of
$A_j\otimes R_{a'}(K)$ is balanced over $A_j$ with $|T_j|=d_j\lambda_j$: for
$G_{j-1}\subseteq S'\subseteq G_j$, \Cref{lem:principal}(a) gives
$|T(S')|-|T(G_{j-1})|\ge\lambda_j|S'/G_{j-1}|$, which is balance since
$|T_j|=\lambda_jd_j$.  Let $g_{ij}$ be the flag induced by $g_i$ on
$A_j\otimes R_{a'}(C_i)$; it is admissible, and its extension is the flag induced
by $\hat g_i$ (tensoring with a free factor commutes with intersections and
quotients).  By \Cref{lem:layers}, $\log D_T(\hat g_i)\le\sum_jp_j\log D_{T_j}
(\hat g_{ij})$, so each $D_{T_j}(\hat g_{ij})>0$ when $p_j>0$.  The hypothesis on each
layer with $\lambda_j>0$ reads $\log\lambda_j+\sum_ic_i\log D_{T_j}(\hat g_{ij})\le
\sum_ic_i\log\Gamma_{A_j}(g_{ij})$; the left side is finite, so
$\Gamma_{A_j}(g_{ij})>0$.  Multiply by $p_j$ and add.  Since $\lambda_j=(p_j/u_j)
(|T|/|S|)$, the left side is at least
$\log(|T|/|S|)+\sum_ic_i\log D_T(\hat g_i)$, because $\sum_jp_j\log(p_j/u_j)\ge0$.
For the right side, apply \Cref{lem:costchain} (with \Cref{lem:zero}) to $A=S$,
$D=R_{a'}(C_i)$, the flag $G_\bullet$ and the state of densities $\lambda_j/|T|$:
\[
  \sum_jp_j\Phi_{A_j}(g_{ij})\le\sum_{j,l}\frac{\lambda_jd_{jl}}{|T|}\log\gamma_{il},
\]
where $\gamma_{il}$ are the principal slopes of $r_{g_i}$ on $S$ along its flag
$L_{il}$, and $d_{jl}$ are the double layer sizes (terms with $d_{jl}=0$ are omitted;
if $d_{jl}>0$ then $\gamma_{il}>0$, because $\Gamma_{A_j}(g_{ij})>0$, by
\Cref{lem:zero}(c)).  Let $B$ be the set of $j$ with
$\lambda_j>2L|T|/|S|$, a final segment, and $P=\sum_{j\in B}p_j$.  With $S'=G_{j_0-1}$,
$j_0=\min B$, we have $1-|T(S')|/|T|=P$ and $1-|S'|/|S|=\sum_{j\in B}u_j<P/(2L)$ (as
$\lambda_j>2L|T|/|S|$ gives $p_j>2Lu_j$), so the hypothesis gives $P\le P/2+\epsilon$, that is
$P\le2\epsilon$.  For $j\notin B$ the weights $\lambda_jd_{jl}/|T|$ are at most
$2L\,d_{jl}/|S|$, and their sum is $1-P$, so by Jensen's inequality for the
concave function $\log$, with $d_l'=|L_{il}/L_{i,l-1}|$, the part of the sum over
$j\notin B$ is at most
\[
  \frac{1-P}\theta\log\frac{2L\,|S|^{-1}\sum_ld'_l\gamma_{il}^\theta}{1-P}
  \le(1-P)\log\Gamma_{S,\theta}(g_i)+\theta^{-1}\log\frac{2L}{1-2\epsilon}.
\]
For $j\in B$, $\log\gamma_{il}\le\log\gamma_{\max}\le\log\Gamma_{S,\theta}(g_i)
+\theta^{-1}\log(|S|/\ell)$, because $\ell\gamma_{\max}^\theta\le\sum_ld_l'
\gamma_{il}^\theta=|S|\Gamma_{S,\theta}^\theta$; the part over $B$ is at most $P$ times
this bound, and $P\le2\epsilon$.  Adding the two parts and summing over $i$ with
the weights $c_i$ gives the claim.
\end{proof}

\subsection{The split step}
\label{sec:q-split}

\begin{lemma}[visible spaces]\label{lem:visible}
Let $E=K\oplus L$, $a\ge1$, $X=R_a(K)$ and $Y=R_a(L)$, so that $R_a(E)=X\otimes Y$; let
$W$ be a finite-dimensional graded space in nonnegative degrees and
$\pi\colon W\otimes X\otimes Y\to Q$ a graded surjection onto a finite-dimensional
$Q\ne0$ with $Q_d=0$ for $d>D_Q$.  Put $U=W\otimes X$; for $N\ge1$ identify
$U^{\otimes N}\otimes Y^{\otimes N}$ with $(W\otimes R_a(E))^{\otimes N}$ by regrouping the
blocks, and let $\pi_N=\pi^{\otimes N}$.  Let $Z_N\subseteq U^{\otimes N}$ be the space of
the $u$ with $\pi_N(u\otimes Y^{\otimes N})=0$, and $V_N=U^{\otimes N}/Z_N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Z_N$ is graded, and it is the largest subspace $T$ of $U^{\otimes N}$ with
$\pi_N(T\otimes Y^{\otimes N})=0$.
\item $Z_1\supseteq U_{>D_Q}$, so $V_1$ is a graded quotient of the finite-dimensional
space $U_{\le D_Q}$.
\item $Z_N=\sum_{n=1}^NU^{\otimes(n-1)}\otimes Z_1\otimes U^{\otimes(N-n)}$, and the identity
of $U^{\otimes N}$ induces a graded isomorphism $V_N\cong V_1^{\otimes N}$.
\end{enumerate}
In particular $|V_N|=|V_1|^N$, the space $V_N$ lies in degrees at most $ND_Q$, and
$A/(A\cap Z_N)$ embeds in $V_N$ for every graded subspace $A\subseteq U^{\otimes N}$.
\end{lemma}

\begin{proof}
(a) If $y$ is homogeneous and the $u_e$ are the homogeneous components of $u$, the
elements $\pi_N(u_e\otimes y)$ have distinct degrees, because $\pi_N$ is graded; so $u\in
Z_N$ if and only if every $u_e\in Z_N$.  The maximality is the definition.

(b) Let $u\in U_e$ with $e>D_Q$ and $y\in Y_d$.  Since $R$ is graded in nonnegative
degrees, $d\ge0$, and $u\otimes y$ is homogeneous of degree $e+d>D_Q$ in $W\otimes R_a(E)$
(multiplication adds degrees), so $\pi(u\otimes y)=0$.  Each $U_e$ is the finite sum of the
spaces $W_{d_0}\otimes R(K)_{d_1}\otimes\dots\otimes R(K)_{d_a}$ with $d_0+\dots+d_a=e$ and
all $d_i\ge0$, hence finite-dimensional.

(c) Let $\Phi\colon U\to\operatorname{Hom}(Y,Q)$ be given by $\Phi(u)(y)=\pi(u\otimes y)$,
so that $Z_1=\ker\Phi$.  On pure tensors
$\pi_N(u_1\otimes\dots\otimes u_N\otimes y_1\otimes\dots\otimes y_N)
=\pi(u_1\otimes y_1)\otimes\dots\otimes\pi(u_N\otimes y_N)$, so $Z_N$ is the kernel of
$\iota\circ\Phi^{\otimes N}$, where $\iota\colon\operatorname{Hom}(Y,Q)^{\otimes N}\to
\operatorname{Hom}(Y^{\otimes N},Q^{\otimes N})$ is the canonical map.  The map $\iota$ is
injective.  By induction on $N$, since a tensor product of injective linear
maps is injective, it suffices that the canonical map
$\operatorname{Hom}(M_1,M_2)\otimes\operatorname{Hom}(M_3,M_4)\to\operatorname{Hom}(M_1\otimes
M_3,M_2\otimes M_4)$ is injective, for vector spaces $M_1,\dots,M_4$ of any dimension.  If $\sum_if_i\otimes g_i$,
with $g_1,\dots,g_m$ linearly independent, maps to $0$, fix $x\in M_1$ and write
$f_i(x)=\sum_\beta\lambda_{i\beta}b_\beta$ in a basis $(b_\beta)$ of $M_2$; then
$\sum_\beta b_\beta\otimes\sum_i\lambda_{i\beta}g_i(w)=0$ for every $w\in M_3$, so
$\sum_i\lambda_{i\beta}g_i=0$, all $\lambda_{i\beta}$ vanish, and $f_i(x)=0$.  Now choose a
graded complement $U=Z_1\oplus U_c$.  Then $U^{\otimes N}=U_c^{\otimes N}\oplus H$, with $H$
the sum in (c); $\Phi^{\otimes N}$ vanishes on $H$, and it is injective on $U_c^{\otimes N}$
because $\Phi$ is injective on $U_c$.  Hence $Z_N=H$, and
$V_N\cong U_c^{\otimes N}\cong V_1^{\otimes N}$ as graded spaces.

The last assertions follow, because $|M\otimes M'|=|M|\,|M'|$, $V_1$ lies in degrees at most
$D_Q$, and $A/(A\cap Z_N)\cong(A+Z_N)/Z_N$.
\end{proof}

No bound on the growth of $\dim R(V)_d$ in $d$ enters here, and none holds in general:
$R(V)=\Sym(V\otimes G)$, for a graded space $G$ in positive even degrees with
finite-dimensional pieces, is a graded exponential strict polynomial functor with $\dim
R(k)_d\ge\dim G_d$.  What enters is the visible space, which is a tensor power.

\begin{proposition}\label{prop:qsplit}
Let $k$ be algebraically closed, $E=K\oplus L$ and $U_i=C_i\oplus D_i$ with
$C_i\subseteq K$, $D_i\subseteq L$, and suppose that $(K;C_i;c_i)$ and
$(L;D_i;c_i)$ are exact configurations for which the conclusion
\eqref{eq:quotient} holds, for every $a$, $W$, balanced quotient test and
finitely supported admissible flags.  Then it holds for $(E;U_i;c_i)$ and
balanced tests.
\end{proposition}

\begin{proof}
Let $a$, $W$, $\pi\colon W\otimes R_a(E)\to Q$ and $\varphi_i$ be given; let $D_Q$
bound the degrees of $Q$, so that $\pi$ vanishes on every element of degree $>D_Q$.  Delete
the indices with $c_i=0$.  Scaling $\varphi_i$ by a constant multiplies both sides
of \eqref{eq:quotient} by the same power, so we assume that the largest density of
each $\varphi_i$ is $1$, and let $e^{-C'}$ be a lower bound for all positive densities.
If $D_Q(\hat\varphi_i)=0$ for some $i$ there is nothing to prove.  Otherwise
$\pi$ vanishes on the extension $R_a(E)F_{i,1}$ of the zero layer of $\varphi_i$.

Put $X=R_a(K)$ and $Y=R_a(L)$, so $R_a(E)=X\otimes Y$.  For $N\ge1$ let
$W_N=W^{\otimes N}$, $X_N=X^{\otimes N}=R_{aN}(K)$, $Y_N=R_{aN}(L)$,
$\pi_N=\pi^{\otimes N}\colon W_N\otimes X_N\otimes Y_N\to Q_N=Q^{\otimes N}$, and
let $\varphi_i^N$ be the product weighted flag on $W_N\otimes R_{aN}(U_i)$ (products
of densities), which is admissible and finitely supported, with extension
$\hat\varphi_i^N$.  Then $\log D_{Q_N}(\hat\varphi_i^N)=N\log D_Q(\hat\varphi_i)$
(in a product basis the image flag of $Q_N$ is the product of the image flags);
$\pi_N$ is balanced over $W_N$ (\Cref{lem:zero}(e)); and $\Gamma_{W_N,\theta}(\varphi_i^N)\le\Gamma_{W,\theta}(\varphi_i)^N$
(\Cref{lem:zero}(b)).  The product density of a positive layer lies in
$[e^{-C'N},1]$, and $\pi_N$ vanishes on the extension of the zero layer of
$\varphi_i^N$, which is spanned by pure tensors with a factor in the zero layer of
$\varphi_i$.  Also $\pi_N$ vanishes on every pure tensor with a block
$W\otimes R_a(E)$ of degree $>D_Q$.

\emph{Step 1: trimming.}  Let $A_0=W_N\otimes X_N$ and
$r(T')=|\pi_N(T'\otimes Y_N)|/|Q|^N$, an increasing submodular function on the
graded subspaces of $A_0$ with $r(A_0)=1$ (the function $g$ of the proof of
\Cref{lem:layers} is submodular).  Since a graded subspace of the
finite-dimensional $Q_N$ has size $0$ only if it is $0$, the largest subspace on
which $r$ vanishes is the space $Z_N$ of \Cref{lem:visible}, so the visible space is
$V_N\cong V_1^{\otimes N}$.  It has size $|V_1|^N$ and lies in degrees at most $ND_Q$, so
its nonzero homogeneous lines have size at least $\min(1,z)^{ND_Q}$.  With
$C=\max\{1,\log|V_1|,D_Q\log(1/z)\}$, which does not depend on $N$, the visible space has
size at most $e^{CN}$ and its nonzero homogeneous lines have size at least $e^{-CN}$.
Apply \Cref{thm:trim} with $n=1$, $\epsilon=N^{-6}$, $\xi=N^{-12}$: there is
$S\subseteq W_N$ with $|S|/|W|^N\ge1-c_1N^{-5}$ such that the principal mass $m_S$ of
$r|_{S\otimes X_N}$ satisfies $m_S(S\otimes X_N)-m_S(S'\otimes X_N)\le
N^{-6}+N^{12}(1-|S'|/|S|)$ for $S'\subseteq S$.  Let $A=S\otimes X_N$ and
$M=\pi_N(A\otimes Y_N)\subseteq Q_N$, with $a_S=|M|/|Q|^N=m_S(A)$.  By balance of $\pi_N$,
\begin{equation}
  1\ \ge\ a_S\ \ge\ \frac{|S|}{|W|^N}\ \ge\ 1-c_1N^{-5}.
  \label{eq:qMsize}
\end{equation}
Let $J_j$, $d_j=|J_j/J_{j-1}|$, $\lambda_j$ be the principal flag of the normalized
rank $\rho(T')=|\pi_N(T'\otimes Y_N)|/|M|=r|_A(T')/a_S$ on $A$, so
$\sum_jd_j\lambda_j=1$, and let $m=m_S/a_S$ be its mass.  By \eqref{eq:qMsize}, for
$N$ large,
\begin{equation}
  1-m(S'\otimes X_N)\le2N^{-6}+2N^{12}\Bigl(1-\frac{|S'|}{|S|}\Bigr)\qquad(S'\subseteq S).
  \label{eq:qloss}
\end{equation}

\emph{Step 2: the layers.}  Let $A_j=J_j/J_{j-1}$ and $M_j=\pi_N(J_j\otimes
Y_N)/\pi_N(J_{j-1}\otimes Y_N)$, a quotient of $A_j\otimes Y_N$ of size
$d_j\lambda_j|M|$; for $\lambda_j>0$ it is balanced over $A_j$ by
\Cref{lem:principal}(a), as in the proof of \Cref{lem:weak}.  The largest subspace of $A$
on which $\rho$ vanishes is $A\cap Z_N$ (\Cref{lem:visible}(a)), so every layer with
$\lambda_j>0$ is a nonzero graded subquotient of $A/(A\cap Z_N)$, which embeds in $V_N$;
in particular these layers are finite-dimensional.

Fix $i$ and complements $K=C_i\oplus C_i'$, $L=D_i\oplus D_i'$, so that
$X_N=R_{aN}(C_i)\otimes R_{aN}(C_i')$ and $Y_N=R_{aN}(D_i)\otimes R_{aN}(D_i')$.  Choose
$D_a$ such that the zero layer of $\varphi_i$ contains all elements of degree $>D_a$,
and $D_1\ge\max(D_a,D_Q)$, $D_2\ge D_Q$.  Let $P_>\subseteq R_{aN}(C_i)$ be spanned
by pure tensors with some one of the $N$ blocks of $C_i$-degree $>D_1$, let $P'_>\subseteq
R_{aN}(C_i')$ be spanned by pure tensors with some block of $C_i'$-degree $>D_2$, and
\[
  A_{\mathrm{hi}}=S\otimes\bigl(P_>\otimes R_{aN}(C_i')+R_{aN}(C_i)\otimes P'_>\bigr),\qquad
  A_{\mathrm{box}}=A/A_{\mathrm{hi}}.
\]
Then (i) $\pi_N(A_{\mathrm{hi}}\otimes Y_N)=0$, since an element of $A_{\mathrm{hi}}$ is a
sum of pure tensors with a block whose degree exceeds $D_Q$; hence $A_{\mathrm{hi}}
\subseteq J_1$, every layer $A_j$ with $\lambda_j>0$ and every threshold quotient below is a
subquotient of $A_{\mathrm{box}}$, and the images in $M$ of all subspaces of
$A\otimes Y_N$ are determined by their images in $A_{\mathrm{box}}\otimes Y_N$.  (ii) The
restriction of $\varphi_i^N$ to $S\otimes R_{aN}(U_i)=S\otimes R_{aN}(C_i)\otimes R_{aN}(D_i)$ has
density $0$ on $S\otimes P_>\otimes R_{aN}(D_i)$, since a block of $C_i$-degree
$>D_1\ge D_a$ has degree $>D_a$ in $W\otimes R_a(U_i)$.  So it is the pull back of a
flag $\bar\varphi_i$ on $(S\otimes R_{aN}(C_i)/(S\otimes P_>))\otimes R_{aN}(D_i)$,
with the same mass function, and admissible for $R_{aN}(D_i)$.  Let
$\varphi_i^\flat=\bar\varphi_i\otimes\bigl(R_{aN}(C_i')/P'_>\bigr)$ be its extension to
$A_{\mathrm{box}}\otimes R_{aN}(D_i)$ by the finite free factor $R_{aN}(C_i')/P'_>$;
it is a finitely supported weighted flag, and $A_{\mathrm{box}}$ is finite-dimensional.  (iii) By the last assertion of \Cref{lem:zero}(d)
with this free factor, the principal flag on
$A_{\mathrm{box}}$ of the rank $T'\mapsto m_{\varphi_i^\flat}(T'\otimes R_{aN}(D_i))$
is $\bar g_i\otimes(R_{aN}(C_i')/P'_>)$, where $\bar g_i$ is the principal flag of
$\bar\varphi_i$ on $S\otimes R_{aN}(C_i)/(S\otimes P_>)$ eliminating
$R_{aN}(D_i)$; by \Cref{lem:support-finite} $\bar g_i$ is the visible part of
$g_i=G_{S\otimes R_{aN}(C_i)}(\varphi_i^N|_S)$, which is admissible for
$R_{aN}(C_i)$ by \Cref{lem:zero}(d).  (iv) The
image in $A_{\mathrm{box}}\otimes Y_N$ of the extension of $\varphi_i^N|_S$ to
$A\otimes Y_N$ is the extension of $\varphi_i^\flat$ by $R_{aN}(D_i')$: a member $F$ of
$\varphi_i^N|_S$ contains $S\otimes P_>\otimes R_{aN}(D_i)$, so
$(F\otimes R_{aN}(C_i')\otimes R_{aN}(D_i')+A_{\mathrm{hi}}\otimes Y_N)/(A_{\mathrm{hi}}
\otimes Y_N)=\bar F\otimes(R_{aN}(C_i')/P'_>)\otimes R_{aN}(D_i')$.  Also the image of
$\hat g_i$, the extension of $g_i$ to $A$, in $A_{\mathrm{box}}$ is
$\bar g_i\otimes(R_{aN}(C_i')/P_>')$.

Let $\varphi'_{ij}$ be the flag induced by $\varphi_i^\flat$ on $A_j\otimes
R_{aN}(D_i)$; it is admissible for $R_{aN}(D_i)$ (the $J_j$ need not be submodules, but
the members of $\varphi_i^\flat$ are, and so are their intersections with
$J_j\otimes R_{aN}(D_i)$ and their images in the quotient).  By (iv) its extension to
$A_j\otimes Y_N$ is the flag induced by the extension of $\varphi_i^N|_S$.  The
hypothesis for $(L;D_i;c_i)$, applied to $A_j$, $M_j$ and the flags $\varphi'_{ij}$,
gives for every $j$ with $\lambda_j>0$
\begin{equation}
  \lambda_j|M|\prod_iD_{M_j}(\hat\varphi_{ij}')^{c_i}\le\prod_i\Gamma_{A_j}(\varphi_{ij}')^{c_i}.
  \label{eq:qlayer}
\end{equation}

\emph{Step 3: threshold quotients.}  For $t>0$ let $J_{<t}$ be the largest $J_j$ with
$\lambda_j<t$ ($0$ if none), $T_t=A/J_{<t}$ and $b(t)=|T_t|=\sum_{\lambda_j\ge t}d_j$.
Take the logarithm of \eqref{eq:qlayer}, multiply by $d_j/b(t)$ and add over $j$
with $\lambda_j\ge t$.  Since $\lambda_j\ge t$, the left side is at least
$\log t+\log|M|+L(t)$, where
\[
  L(t)=\sum_ic_i\sum_{\lambda_j\ge t}\frac{d_j}{b(t)}\log D_{M_j}(\hat\varphi_{ij}').
\]
By \Cref{lem:costchain} (with \Cref{lem:zero}) applied in $A_{\mathrm{box}}$ to the
flag $J_\bullet/A_{\mathrm{hi}}$, the flag $\varphi_i^\flat$ and the weights
$1_{\lambda_j\ge t}/b(t)$, which are nonnegative and increasing in $j$,
\[
  \sum_{\lambda_j\ge t}\frac{d_j}{b(t)}\,\Phi_{A_j}(\varphi_{ij}')\le\log D_{T_t}(\bar g_i\otimes\mathrm{id})
  =\log D_{T_t}(\hat g_i),
\]
where the last equality is (iii)--(iv).  So
\begin{equation}
  \log t+\log|M|+L(t)\le\sum_ic_i\log D_{T_t}(\hat g_i).
  \label{eq:qthreshold}
\end{equation}
The layer-cake formula $\int_0^\infty b(t)\,dt=\sum_jd_j\lambda_j=1$ holds, and for every
graded $V\subseteq A$ the size of the image of $V$ in $T_t$ satisfies
\[m(V)=\int_0^\infty\bigl|\mathrm{im}(V\to T_t)\bigr|\,dt,\]
because the image has size $\sum_{\lambda_j\ge t}|(V\cap J_j)/(V\cap J_{j-1})|$.
The function $\kappa(t)=b(t)-|\mathrm{im}(V\to T_t)|=|A/(V+J_{<t})|$ is
nonincreasing, so
\[t\kappa(t)\le\int_0^t\kappa\le1-m(V).\]
With $V=S'\otimes X_N$ and \eqref{eq:qloss}: if $tb(t)\ge N^{-3}$ (a \emph{good}
threshold), then for all $S'\subseteq S$,
\[
  1-\frac{|T_t(S')|}{b(t)}\le\frac{1-m(S'\otimes X_N)}{tb(t)}\le2N^{15}\Bigl(1-\frac{|S'|}{|S|}\Bigr)+2N^{-3},
\]
so $T_t$ is $(2N^{15},2N^{-3})$-balanced over $S$ (for $N\ge3$, $2N^{-3}<1/2$).  By
Step~2 and the choice of $C$ in Step~1, every layer with $\lambda_j>0$ has size
$d_j\ge e^{-CN}$, so that $\lambda_j\le e^{CN}$ (as $d_j\lambda_j\le1$), and
$b(t)\le|V_N|\le e^{CN}$ for $t>0$; so the bad thresholds have $b(t)\,dt$-measure at most
$e^{-N}+\int_{e^{-(C+1)N}}^{e^{CN}}N^{-3}\,dt/t=O(N^{-2})$.

\emph{Step 4: a good threshold.}  By \Cref{lem:layers} for the flag $J_\bullet$ and the
restriction of $\hat\varphi_i^N$ to $A\otimes Y_N$, whose layer flags are the
$\hat\varphi'_{ij}$ (Step 2),
\[
  \int_0^\infty L(t)\,b(t)\,dt=\sum_ic_i\sum_j\frac{|M_j|}{|M|}\log D_{M_j}(\hat\varphi'_{ij})
  \ge\sum_ic_i\log D_M(\hat\varphi_i^N|_{A\otimes Y_N}),
\]
since $\int_0^{\lambda_j}dt=\lambda_j$ and $|M_j|/|M|=d_j\lambda_j$.  All the numbers
$\log D_{M_j}$ lie in $[-C'N,0]$, so $|L(t)|=O(N)$, and removing the bad thresholds
changes the average of $L$ by $O(1/N)$: there is a good $t$ with $L(t)\ge\sum_ic_i\log
D_M(\hat\varphi_i^N|_{A\otimes Y_N})-O(1/N)$.  The image in $M$ of a member of the
restricted flag is contained in the image in $Q_N$ of the corresponding member of
$\hat\varphi_i^N$, and the top density is $1$; summation by parts as in the proof of
\Cref{lem:layers} gives $|M|\log D_M\ge|Q|^N\log D_{Q_N}(\hat\varphi_i^N)$.  By
\eqref{eq:qMsize}, and since $-C'\le\log D_Q(\hat\varphi_i)\le0$,
\[
  L(t)\ \ge\ N\sum_ic_i\log D_Q(\hat\varphi_i)-O(1).
\]

\emph{Step 5: the theorem for $K$, and the end.}  The quotient $T=T_t$ of
$S\otimes R_{aN}(K)$ is $(2N^{15},2N^{-3})$-balanced over $S$.  Apply \Cref{lem:weak} to
$T$ and the flags $g_i$ (admissible by Step 2(iii)), for a fixed $\theta$:
\[
  \log\frac{b(t)}{|S|}+\sum_ic_i\log D_T(\hat g_i)\le\sum_ic_i\log\Gamma_{S,\theta}(g_i)+E_\theta,
  \qquad E_\theta=O(\theta^{-1}\log N),
\]
because $2\epsilon\log(|S|/\ell)=O(N^{-2})$ (here $|S|\le|W|^N$ and $\ell\ge e^{-cN}$) and
$\log(2L/(1-2\epsilon))=O(\log N)$.  Adding \eqref{eq:qthreshold} (the terms
$\sum_ic_i\log D_T(\hat g_i)$ are finite, being bounded below by the left side of
\eqref{eq:qthreshold}, and cancel),
\[
  \log(tb(t))+\log\frac{|M|}{|S|}+L(t)\le\sum_ic_i\log\Gamma_{S,\theta}(g_i)+E_\theta .
\]
Here $\log(tb(t))\ge-3\log N$, and $|M|/|S|\ge(|Q|/|W|)^N$ by \eqref{eq:qMsize}.  By
\Cref{lem:zero}(b) (elimination, then restriction, then tensor powers), and $|S|\ge(1-c_1N^{-5})|W|^N$,
$\log\Gamma_{S,\theta}(g_i)\le N\log\Gamma_{W,\theta}(\varphi_i)+O(\theta^{-1}N^{-5})$.
Altogether
\[
  N\log\frac{|Q|}{|W|}+N\sum_ic_i\log D_Q(\hat\varphi_i)\le N\sum_ic_i\log\Gamma_{W,\theta}(\varphi_i)
  +O(\theta^{-1}\log N).
\]
Divide by $N$, let $N\to\infty$ and then $\theta\downarrow0$.
\end{proof}

\subsection{Specialization along a tight subspace}
\label{sec:q-spec}

Let $\mathcal O=k[[t]]$ and $\mathcal K=k((t))$.

\begin{lemma}[specialization]\label{lem:qspec}
Let $k$ be algebraically closed and $(E;U_i;c_i)$ an exact configuration with a
tight subspace $0\ne K\ne E$; let $L$ be a complement, $C_i=U_i\cap K$ and
$D_i=\pi_L(U_i)$.  If the conclusion \eqref{eq:quotient} holds for
$(E;C_i\oplus D_i;c_i)$, then it holds for $(E;U_i;c_i)$.
\end{lemma}

\begin{proof}
Let $g_t\in GL(E)(\mathcal K)$ be $t$ on $K$ and $1$ on $L$.  As in the proof of
\Cref{lem:tightsplit}, $\lim g_tU_i=C_i\oplus D_i=:U_i^0$: it contains $C_i$ and
every $\pi_L(u)$, and has dimension $\dim U_i$.  The \emph{limit} of a graded
$\mathcal K$-subspace $V$ of $Z\otimes\mathcal K$, for a graded $k$-space $Z$ with
finite-dimensional pieces, is the image in $Z$ of the saturated lattice
$V\cap(Z\otimes\mathcal O)$, degree by degree; it has the dimensions of $V$.  We use
two facts.  (L1) The saturated lattices of $V\cap V'$ and of $V+V'$ contain
$\mathrm{lat}(V)\cap\mathrm{lat}(V')$ and $\mathrm{lat}(V)+\mathrm{lat}(V')$ respectively
(the first because $V\cap V'\cap Z_\mathcal O$ lies in both, the second
trivially).  Hence $\dim(\lim V\cap\lim V')\ge\dim(V\cap V')$ and
$\dim(\lim V+\lim V')\le\dim(V+V')$.  (L2) The limit of a tensor product
$V\otimes V'$ of subspaces of $Z\otimes\mathcal K$ and $Z'\otimes\mathcal K$ is
$\lim V\otimes\lim V'$, since the latter lies in the former and the dimensions agree.

\emph{Transport.}  Let $\Lambda=g_tU_i\cap E_{\mathcal O}$, a saturated lattice with
$\Lambda/t\Lambda=U_i^0$, and choose an $\mathcal O$-complement $\Lambda'$ (a
saturated submodule of a free module over a discrete valuation ring is a direct
summand).  Since $R$ is a strict polynomial functor defined over $\mathcal O$,
$R_a(E_\mathcal O)=R_a(\Lambda)\otimes R_a(\Lambda')$, $R_a(\Lambda)\to
R_a(E_\mathcal O)$ is split injective, and its reduction is $R_a(U_i^0)\to R_a(E)$.
So $R_a(\Lambda)$ is a saturated lattice of $R_a(g_tU_i)$ with reduction
$R_a(U_i^0)$, and by (L2)
\[
  \lim R_a(g_tU_i)=R_a(U_i^0).
\]
Transport $\pi$ to $\pi_t=\pi\circ(1\otimes R_a(g_t)^{-1})$ over $\mathcal K$, and the
flag $\varphi_i$ to $\varphi_{i,t}=(1\otimes R_a(g_t))\varphi_i$ on
$W\otimes R_a(g_tU_i)$.  The numbers $|Q|$ and $|\pi_t(F)|=|\pi(R_a(g_t)^{-1}F)|$ are
unchanged, the extension of $\varphi_{i,t}$ is the transport of $\hat\varphi_i$, so
$D_Q(\hat\varphi_{i,t})=D_Q(\hat\varphi_i)$, and $\Gamma_W(\varphi_{i,t})$ over
$\mathcal K$ equals $\Gamma_W$ of the flag $\varphi_i\otimes\mathcal K$, which is at most
$\Gamma_W(\varphi_i)$ (the variational formula of \Cref{lem:variational} for
$\Gamma_W$ is an infimum over flags of $W$, and over $\mathcal K$ there are more flags
while the rank on subspaces defined over $k$ is unchanged).  The test $\pi_t$ is balanced over
$W\otimes\mathcal K$: a violating subspace has a graded dimension profile and a
rank of $\pi$ on $S\otimes R_0$ ($R_0$ a finite box, below) taking finitely many
values; for each choice the subspaces with that profile and rank form a
constructible set defined over $k$ in a product of Grassmannians, and such a set
with a $\mathcal K$-point is nonempty, hence has a $k$-point since $k$ is
algebraically closed, contradicting \eqref{eq:qbalance}.

\emph{The special fibre of the test.}  Let $R_0\subseteq R_a(E)$ be the part of degree
$\le D_Q$, stable under $GL(E)$.  Then $\pi$ is determined by its restriction to
$W\otimes R_0$, which is onto $Q$; the kernel $J_t\subseteq(W\otimes R_0)\otimes\mathcal K$
of $\pi_t$ carries the uniform state of $Q$, which is a state with two layers
$J_t\subsetneq W\otimes R_0\otimes\mathcal K$ and densities $0<1/|Q|$, balanced over
$W\otimes\mathcal K$.  \Cref{lem:balancedspec} gives a graded $h\in GL(W)(\mathcal K)$
such that the limit $J_0$ of $(h^{-1}\otimes1)J_t$ is a subspace of $W\otimes R_0$
for which $\pi_0\colon W\otimes R_a(E)\to Q_0=(W\otimes R_a(E))/(J_0+(W\otimes
R_a(E))_{>D_Q})$ is a balanced quotient test with $|Q_0|=|Q|$.  Here and below all sizes of subspaces of $W\otimes R_a(E)$, and of its extension to $\mathcal K$, are read in total degrees at most $D_Q$: since $W$ lies in nonnegative degrees, $(W\otimes R_a(E))_{\le D_Q}\subseteq W\otimes R_0$, and $J_t$ and $J_0$ contain the parts of degree $>D_Q$ of $W\otimes R_0\otimes\mathcal K$ and of $W\otimes R_0$, because $\pi$ and $h$ are graded.

\emph{The special fibre of the flags.}  Apply $h^{-1}\otimes1$ to all flags (this
preserves admissibility, since $R_a(g_tU_i)$ acts on the second factor, and
changes none of the numbers above except that $\Gamma_W$ is now computed with the
transported flags) and let $\varphi_{i,0}$ be the limit flag, with members $\lim F_{l}(t)$ and
the densities of $\varphi_i$.  The members of $\varphi_{i,t}$ are nested, and have the
same dimensions as those of $\varphi_i$, so the limits are strictly nested.  The limit
$\lim F$ of an $R_a(g_tU_i)$-submodule $F$ is an $R_a(U^0_i)$-submodule: a homogeneous
$x_0\in R_a(U^0_i)$ lifts to $x\in R_a(\Lambda)$, which maps $F\cap\mathrm{lat}$
into itself, and reduction gives $x_0\lim F\subseteq\lim F$.  The limit is finitely
supported: the first member contains all elements of degree $>D_a$, and its limit
contains the limit of that space, which is the space of elements of degree $>D_a$
by the equality of dimensions.  So $\varphi_{i,0}$ is a finitely supported admissible
flag for $R_a(U_i^0)$.

\emph{Direction of the inequalities.}  (1) Let $F_t$ be a member of the transported
flag $\varphi_{i,t}$ and $\hat F_t=R_a(E)F_t$ its extension.  The extension of the limit
is contained in the limit of the extension: for $f\in\lim F_t$ lift to $f_t\in F_t\cap
\mathrm{lat}$, and $x\in R_a(E)$ (a $k$-element) to the constant $x$, so $xf$ is the
reduction of $xf_t\in\hat F_t\cap\mathrm{lat}$.  Hence, by (L1), with $J_0$ the limit of the transported kernel $J_t$ (the flags and the kernel having been transported by $h^{-1}\otimes1$), $|\pi_0(\widehat{\lim F_t})|=|\widehat{\lim F_t}+J_0|-|J_0|\le|\lim(\hat F_t+J_t)|-
|J_t|=|\pi_t(\hat F_t)|$.  Summation by parts as in the proof of \Cref{lem:layers}
(the coefficients $\log\alpha_{l+1}-\log\alpha_l$ are nonnegative and the total
image is $|Q|=|Q_0|$) gives $D_{Q_0}(\hat\varphi_{i,0})\ge D_Q(\hat\varphi_i)$, also when
the first density is $0$, since then $\pi_t$ and hence~$\pi_0$ vanish on the
extension of that member (the sizes $h$ are $0$ for both, using the bound just
proved).  (2) Let $b$ be a flag of positive decreasing values on $W\otimes\mathcal K$
with members $B_v(t)$.  For a member $F_l(t)$ of $\varphi_{i,t}$, $\lim(B_v(t)\otimes
R_a(g_tU_i))=B_v(0)\otimes R_a(U^0_i)$ by (L2), and by (L1) $|F_l(0)\cap(B_v(0)\otimes
R_a(U^0_i))|\ge|F_l(t)\cap(B_v(t)\otimes R_a(g_tU_i))|$.  Since
$r(B)=\alpha_s|B\otimes R|-\sum_{l<s}(\alpha_{l+1}-\alpha_l)|F_l\cap(B\otimes R)|$
(read in total degrees at most $D_a$, every member containing the elements of
larger degree) is decreasing in these intersection sizes, $r_{\varphi_{i,0}}(B_v(0))\le
r_{\varphi_{i,t}}(B_v(t))$, so $\pair{r_{\varphi_{i,0}}}{b_0}\le\pair{r_{\varphi_{i,t}}}b$
for the limit flag $b_0$ of $b$, which has the same values and dimensions, hence the
same trace terms.  Taking the infimum over $b$ (\Cref{lem:variational}, \Cref{lem:zero}),
$\Gamma_W(\varphi_{i,0})\le\Gamma_W$ of the transported flag over $\mathcal K$, which
is at most $\Gamma_W(\varphi_i)$.

\emph{Conclusion.}  The data $(\pi_0,\varphi_{i,0})$ for the configuration
$(E;C_i\oplus D_i;c_i)$ satisfy the hypotheses, so
\[
  \tfrac{|Q|}{|W|}\prod_iD_Q(\hat\varphi_i)^{c_i}\le\tfrac{|Q_0|}{|W|}\prod_iD_{Q_0}(\hat\varphi_{i,0})^{c_i}\le\prod_i\Gamma_W(\varphi_{i,0})^{c_i}\le\prod_i\Gamma_W(\varphi_i)^{c_i}.
\]
\end{proof}

\subsection{Proof of the theorem}
\label{sec:q-end}

\begin{lemma}[base field]\label{lem:qfield}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \Cref{thm:quotient} holds for $k=\kb$ it holds for every field $k$.
\item If $k$ is perfect and \eqref{eq:qbalance} holds over $k$, it holds over $\kb$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Extend scalars: $R(E\otimes\kb)=R(E)\otimes\kb$, the subspaces, $\pi$ and
the flags extend, admissibility, the dimensions of images (hence $|Q|$ and
$D_Q$) and the masses are unchanged, and $\Gamma_W$ computed over $\kb$ is at most
$\Gamma_W$ over $k$, because the variational formula is an infimum over flags of
$W$ and the rank on subspaces defined over $k$ is unchanged.  So \eqref{eq:quotient}
over $\kb$ implies it over $k$.  (b) The function $S\mapsto|\pi(S\otimes R_a(E))|$ on graded
subspaces of $W\otimes\kb$ is submodular, as in the proof of \Cref{lem:layers}, since
$S\mapsto S\otimes R_a(E)$ preserves sums and intersections; so
$g(S)=|S||Q|/|W|-|Q(S)|$ is supermodular.  Its maximizers are
closed under sums, so there is a largest maximizer, which is fixed by $\Gal(\kb/k)$;
as in the proof of \Cref{lem:field}(a) it is defined over $k$, and if $g>0$ there,
\eqref{eq:qbalance} fails over $k$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:quotient}]
By \Cref{lem:qfield}(a) we may assume $k=\kb$.  \emph{Exact configurations.}
Suppose first that $(E;U_i;c_i)$ is exact; we induct on $\dim E$ for all $a$, $W$, tests
and flags at once.  If $E=0$, balance forces $\pi\colon W\to Q$ to be an isomorphism
(its kernel $S$ has $0\ge|S||Q|/|W|$), and both sides of \eqref{eq:quotient} are
equal, since the principal flag of $m_\varphi$ is $\varphi$.  If $D_Q(\hat\varphi_i)=0$ for some $i$ with $c_i>0$, the left side of \eqref{eq:quotient} is $0$; so we assume $D_Q(\hat\varphi_i)>0$ for all such $i$, and then the vertex inequalities below force $\Gamma_W(\varphi_i)>0$ for every $i$ that has a positive weight at some vertex, so all logarithms below are finite.  Let $\dim E\ge1$.  Delete
indices with $c_i=0$, and indices with $U_i=0$: for those, \Cref{lem:views}(a) shows
that the factor $D_Q(\hat\varphi_i)/\Gamma_W(\varphi_i)$ is at most one, and the
configuration stays exact.  Weights $c$ satisfying~\eqref{eq:exact} for the fixed list
of nonzero subspaces form a polytope with finitely many linear constraints (bounded,
since $c_i\dim U_i\le\dim E$), and in logarithms \eqref{eq:quotient} is affine in $c$
(the term $\log(|Q|/|W|)$ carries total weight $1$ in a convex combination), so it
suffices to treat the vertices $c$ of this polytope, which is the convex hull of
its vertices~\cite[Theorems~2.2 and~2.3]{SchrijverCourse}.  At a vertex, after deleting zero
weights, either some $0\ne K\ne E$ is tight, or the only active constraints are the
total equation and the vanishing weights, so that at most one weight is positive; then
$c_1\dim U_1=\dim E$ and the constraint~\eqref{eq:exact} at $K=U_1$ gives $c_1\le1$, so $U_1=E$ and
$c_1=1$, and \eqref{eq:quotient} is \Cref{lem:views}(b).  If $K$ is tight, the
configurations $(K;U_i\cap K;c_i)$ and $(L;\pi_L(U_i);c_i)$ are exact and of smaller
dimension, as in the first paragraph of the proof of \Cref{lem:tightsplit}, so
they satisfy the conclusion by induction; \Cref{prop:qsplit} gives it for
$(E;(U_i\cap K)\oplus\pi_L(U_i);c_i)$, and \Cref{lem:qspec} for $(E;U_i;c_i)$.

\emph{General configurations.}  Suppose $c_i=m_i/M$ is rational and \eqref{eq:BL} holds.
Let $W_1,\dots,W_\nu$ be the list of the $U_i$, repeated $m_i$ times.
\Cref{lem:excess} gives $W_j'\subseteq W_j$ forming an exact configuration with weights
$1/M$.  Restrict the flag of $W_j$ to $W\otimes R_a(W_j')$, an admissible finitely
supported flag.  Its $\Gamma_W$ is at most the original (the rank decreases and the
variational formula is monotone in the rank), and the $D_Q$ of its extension is at least
the original (its extended members are smaller, and summation by parts as in
\Cref{lem:layers}).  The exact case for the restricted flags gives
\eqref{eq:quotient} for the original.  For real weights satisfying \eqref{eq:BL}, $c$ lies
in the bounded rational polyhedron of weights in $[0,N]^m$
satisfying \eqref{eq:BL}, for an integer $N\ge\max(1,\max_ic_i)$, so it is a convex
combination of rational points of it (the paragraph after the proof of \Cref{lem:real}), and
\eqref{eq:quotient} is affine in $c$ in logarithms.
\end{proof}

\begin{proof}[Proof of \Cref{cor:noentropy}]
By \Cref{lem:field}(b) we may assume $k=\kb$.  Let $B=\Sym E/I$ be nonzero and
finite-dimensional.  Take $R=\Sym$, $a=1$, $W=k$ in degree $0$, $Q=B$ and $\pi$ the
quotient map; it is balanced, since $S=0$ or $S=k$, and vanishes in large degrees.
For $U_i$ let $I_i=I\cap\Sym U_i$, the kernel of $\Sym U_i\to B[U_i]$, and let
$\varphi_i$ be the flag with members $I_i\subseteq\Sym U_i$ and densities $0,1$ (the single member $\Sym U_i$ with density $1$ if $I_i=0$); it is
admissible because $I_i$ is an ideal, and finitely supported because $I_i$ contains all
elements of $\Sym U_i$ of degree greater than the top degree of $B$.  Then
$\Gamma_k(\varphi_i)=|\Sym U_i/I_i|=P_{B[U_i]}(z)$.  The extension has the zero member
$\Sym E\cdot I_i\subseteq I$, so $D_B(\hat\varphi_i)=1$.  \Cref{thm:quotient} reads
$P_B(z)\le\prod_iP_{B[U_i]}(z)^{c_i}$, and \Cref{lem:field}(b) gives the statement for
$k$.  Taking $z=1$ gives the inequality for $\dim B$.
\end{proof}

\section{Fock space, inverse systems and entropy}
\label{sec:fock}

Throughout this section $E$ is a finite-dimensional complex inner product
space; inner products are linear in the first variable.  For a subspace
$U\subseteq E$, $\Pi_U$ is the orthogonal projection onto $U$ and $U^\perp$
its orthogonal complement; more generally $\Pi_X$ denotes the orthogonal
projection onto a subspace $X$ of any finite-dimensional Hilbert space.
Logarithms are natural.

\subsection{The Fischer inner product}
Let $e_1,\dots,e_n$ be an orthonormal basis of $E$, so that $\Sym E$ is the
polynomial ring $\C[e_1,\dots,e_n]$.  The \emph{Fischer inner product} on
$\Sym E$ is defined by $\ip{e^\alpha}{e^\beta}=\alpha!\,\delta_{\alpha\beta}$
for multi-indices $\alpha,\beta$; it does not depend on the orthonormal basis,
and the graded pieces $\Sym^jE$ are mutually orthogonal~\cite{Fischer}.  With
it, $\Sym E$ is the bosonic Fock space of $E$, and the normalized monomials
$\lvert\alpha\rangle=e^\alpha/\sqrt{\alpha!}$ are the number states.
We use the following facts, proved after the list.

\begin{enumerate}[label=(F\arabic*),leftmargin=*]
\item For $v\in E$ let $m_v$ be multiplication by $v$ and $a_v=m_v^*$ its
adjoint.  Then $a_v$ is the derivation of $\Sym E$ with $a_v(w)=\ip wv$ for
$w\in E$; in particular $a_{e_k}=\partial/\partial e_k$, and
$a_{e_k}\lvert\alpha\rangle=\sqrt{\alpha_k}\,\lvert\alpha-\eps_k\rangle$,
where $\eps_k$ is the $k$-th unit multi-index.  The operator $a_v$ lowers
degree by one and $m_v$ raises it by one.  The maps $v\mapsto m_v$ and
$v\mapsto a_v$ are linear and conjugate-linear.
\item For a subspace $U$, multiplication
$\mu\colon\Sym U\otimes\Sym U^\perp\to\Sym E$ is an isomorphism of graded
algebras and a unitary map for the Fischer inner products (choose an
orthonormal basis of $E$ adapted to $E=U\oplus U^\perp$).  We identify the
two sides.  For $u\in U$, $m_u=m_u^{U}\otimes\one$ and $a_u=a_u^{U}\otimes\one$,
where $m^U_u$ and $a^U_u$ are the corresponding operators on $\Sym U$.
\item For a linear map $T_0\colon E\to E$ let $d\Gamma(T_0)$ be the derivation
of $\Sym E$ extending $T_0$.  It is linear in $T_0$, and
$d\Gamma(T_0)=\sum_{k,l}\ip{T_0e_l}{e_k}\,m_{e_k}a_{e_l}$.  The degree operator
$N$ (multiplication by $j$ on $\Sym^jE$) is $d\Gamma(\one_E)$.  For a subspace
$U$ with orthonormal basis $u_1,\dots,u_r$ put
$N_U=d\Gamma(\Pi_U)=\sum_jm_{u_j}a_{u_j}$; under~(F2), $N_U=N^U\otimes\one$ is
the degree in the variables of $U$.
\end{enumerate}

For $v_j,w_j\in E$,
\[
  \ip{v_1\cdots v_d}{w_1\cdots w_d}=\sum_{\sigma\in S_d}\prod_{j=1}^d\ip{v_j}{w_{\sigma(j)}},
\]
and products of different degrees are orthogonal.  Indeed, the right side is
multilinear and symmetric in the $v_j$ and conjugate-multilinear and symmetric
in the $w_j$, so it defines a sesquilinear form on $\Sym^dE$ without reference
to a basis; on monomials in an orthonormal basis it gives
$\alpha!\,\delta_{\alpha\beta}$, since a permutation contributes only if it
matches equal basis vectors.  This is the basis independence.  Next,
$\ip{e_ke^\beta}{e^\alpha}=\alpha!\,\delta_{\alpha,\beta+\eps_k}
=\ip{e^\beta}{\partial e^\alpha/\partial e_k}$, so
$m_{e_k}^*=\partial/\partial e_k$, and
$a_{e_k}\lvert\alpha\rangle=\alpha_ke^{\alpha-\eps_k}/\sqrt{\alpha!}
=\sqrt{\alpha_k}\,\lvert\alpha-\eps_k\rangle$.  For $v=\sum_kv_ke_k$,
$m_v=\sum_kv_km_{e_k}$, so $a_v=\sum_k\bar v_k\,\partial/\partial e_k$, the
derivation with $a_v(w)=\sum_k\bar v_kw_k=\ip wv$; this gives~(F1).  In an
orthonormal basis of $E$ adapted to $U\oplus U^\perp$, $\mu$ sends
$e^{\alpha'}\otimes e^{\alpha''}$ to $e^{(\alpha',\alpha'')}$, and
$(\alpha',\alpha'')!=\alpha'!\,\alpha''!$, which gives~(F2).  In~(F3), the right
side is a derivation, as each $m_{e_k}a_{e_l}$ is one, and it sends $w\in E$ to
$\sum_{k,l}\ip{T_0e_l}{e_k}\ip w{e_l}\,e_k=T_0w$; a derivation of $\Sym E$ is
determined by its values on $E$.  In an orthonormal basis of $E$ containing
$u_1,\dots,u_r$ the formula gives $N_U=\sum_jm_{u_j}a_{u_j}$.

For $D\ge0$ write $\Sym_{\le D}E=\bigoplus_{j\le D}\Sym^jE$ and $\Pi_{\le D}$
for the orthogonal projection onto it.  Under~(F2),
$\Sym_{\le D}E\subseteq\Sym_{\le D}U\otimes\Sym_{\le D}U^\perp$.  When a
finite-dimensional Hilbert space $T$ is tensored on, operators of $\Sym E$
act on the first factor; we keep writing $a_v$, $m_v$, $N$ for $a_v\otimes\one$,
$m_v\otimes\one$, $N\otimes\one$.

\subsection{Inverse systems}
Let $T$ be a nonzero finite-dimensional complex inner product space, and let
$\mathcal N\subseteq\Sym E\otimes T$ be a graded $\Sym E$-submodule, $\Sym E$
acting on the first factor, such that $M=(\Sym E\otimes T)/\mathcal N$ is
finite-dimensional.  Let $D$ be the largest $j$ with $M_j\ne0$ (or $D=0$ if
$M=0$).  The case of an algebra is $T=\C$ and $\mathcal N=I$ a homogeneous
ideal, with $M=B=\Sym E/I$.  The \emph{inverse system} of $M$ is
\[
  \Ac=\mathcal N^\perp=\bigoplus_{j\ge0}\Ac_j,\qquad
  \Ac_j=\{f\in\Sym^jE\otimes T:\ip fg=0\text{ for all }g\in\mathcal N_j\}.
\]
For a subspace $U\subseteq E$ let $\rho_U\colon\Sym E\to\Sym U$ be the
homomorphism of algebras that is the identity on $U$ and zero on $U^\perp$,
and put $\Ac_U=(\rho_U\otimes\one)(\Ac)\subseteq\Sym U\otimes T$.  We write
$(\Sym U)T$ for the image of $\Sym U\otimes T$ in $M$, a graded
$\Sym U$-submodule; for $M=B$ it is $B[U]$.

\begin{lemma}\label{lem:inverse}
In this situation:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Ac$ is graded, $\dim\Ac_j=\dim M_j$ for all $j$, and
$\Ac\subseteq\Sym_{\le D}E\otimes T$; if $\mathcal N_0=0$, then $\Ac_0=T$, and
in the case of an algebra $1\in\Ac$ when $B\ne0$;
\item $a_v(\Ac)\subseteq\Ac$ for every $v\in E$;
\item $\rho_U\otimes\one$ is the adjoint of the inclusion
$\Sym U\otimes T\to\Sym E\otimes T$ for the Fischer inner products, $\Ac_U$ is
the orthogonal complement of $\mathcal N\cap(\Sym U\otimes T)$ in
$\Sym U\otimes T$, $\dim(\Ac_U)_j=\dim\bigl((\Sym U)T\bigr)_j$ for all $j$, and
$a_u(\Ac_U)\subseteq\Ac_U$ for every $u\in U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The pieces $\Sym^jE\otimes T$ are orthogonal and finite-dimensional, so
$\dim\Ac_j=\dim(\Sym^jE\otimes T)-\dim\mathcal N_j=\dim M_j$, which vanishes
for $j>D$.  If $\mathcal N_0=0$ then $\Ac_0=\Sym^0E\otimes T=T$; for an algebra,
$B\ne0$ means $I_0=0$.  (b) For $f\in\Ac$ and $g\in\mathcal N$,
$\ip{a_vf}g=\ip f{m_vg}=0$ because $m_vg\in\mathcal N$.  (c) Under~(F2) write
$f=\sum_\beta f_\beta\otimes y^\beta$ with $f_\beta\in\Sym U\otimes T$, where
$y_1,\dots,y_s$ is an orthonormal basis of $U^\perp$.  Then
$(\rho_U\otimes\one)(f)=f_0$, and for $h\in\Sym U\otimes T$,
$\ip{h\otimes1}f=\ip h{f_0}$ because the $y^\beta$ are orthogonal; so
$\rho_U\otimes\one$ is the adjoint $\iota^*$ of the inclusion $\iota$.  In each
degree, $\iota^*(\mathcal N^\perp)=(\iota^{-1}(\mathcal N))^\perp$ and
$\iota^{-1}(\mathcal N)=\mathcal N\cap(\Sym U\otimes T)$.  Since
$(\Sym U)T=(\Sym U\otimes T)/(\mathcal N\cap(\Sym U\otimes T))$, the
dimensions agree.  Finally $a_u$ for $u\in U$ acts on the variables of $U$
only, so it commutes with $\rho_U\otimes\one$, and
$a_u(\Ac_U)=(\rho_U\otimes\one)(a_u\Ac)\subseteq\Ac_U$.
\end{proof}

For an algebra, $\Ac_U$ is the inverse system of $B[U]=\Sym U/(I\cap\Sym U)$
inside $\Sym U$.  The next lemma is the bridge between generated submodules
and partial traces.  We regard $\Sym E\otimes T$ as
$(\Sym U\otimes T)\otimes\Sym U^\perp$ by~(F2), and write $\Tr_{U^\perp}$ for
the partial trace over $\Sym U^\perp$.

\begin{lemma}[support]\label{lem:support}
Let $U\subseteq E$ be a subspace and $y_1,\dots,y_s$ an orthonormal basis of
$U^\perp$.  For $f\in\Ac$ write $f=\sum_\beta f_\beta\otimes y^\beta$ with
$f_\beta\in\Sym U\otimes T$.  Then
$f_\beta=(\rho_U\otimes\one)\bigl(a_{y_1}^{\beta_1}\cdots
a_{y_s}^{\beta_s}f\bigr)/\beta!$, so every $f_\beta$ lies in $\Ac_U$, and
\[
  \Ac\;\subseteq\;\Ac_U\otimes\Sym_{\le D}U^\perp .
\]
Consequently, if $\rho$ is a positive operator on $\Sym_{\le D}E\otimes T$
whose range lies in $\Ac$, then the range of $\Tr_{U^\perp}\rho$ lies in
$\Ac_U$; if the range of $\rho$ is all of $\Ac$, then the range of
$\Tr_{U^\perp}\rho$ is all of $\Ac_U$.
\end{lemma}

\begin{proof}
By~(F2), $a_{y_k}$ acts as $\one\otimes\partial/\partial y_k$, so
$a_y^\beta f=\sum_\gamma f_\gamma\otimes\partial^\beta y^\gamma$, and applying
$\rho_U\otimes\one$ keeps the term of degree zero in $y$, which is
$\beta!\,f_\beta$.  By \Cref{lem:inverse}(b), $a_y^\beta f\in\Ac$, so
$f_\beta\in\Ac_U$; and $f_\beta=0$ unless $|\beta|\le D$.  For the third
assertion, $\rho\le\|\rho\|\,\Pi$, where $\Pi$ is the orthogonal projection
onto $\Ac_U\otimes\Sym_{\le D}U^\perp$; partial traces preserve order,
$\Tr_{U^\perp}\Pi=\dim(\Sym_{\le D}U^\perp)\,\Pi_{\Ac_U}$, and a positive
operator bounded by a multiple of $\Pi_{\Ac_U}$ has range in $\Ac_U$.  For
the last assertion, if the range of $\rho$ is $\Ac$ there is $\lambda>0$ with
$\rho\ge\lambda\lvert f\rangle\langle f\rvert$ for every unit vector
$f\in\Ac$.  Since the $y^\beta$ are orthogonal with $\|y^\beta\|^2=\beta!$,
$\Tr_{U^\perp}\lvert f\rangle\langle f\rvert=\sum_\beta\beta!\,\lvert
f_\beta\rangle\langle f_\beta\rvert\ge\lvert f_0\rangle\langle f_0\rvert$ with
$f_0=(\rho_U\otimes\one)(f)$.  So the range of $\Tr_{U^\perp}\rho$ contains
$(\rho_U\otimes\one)(\Ac)=\Ac_U$.
\end{proof}

\subsection{An entropy inequality for bosonic modes}
For a finite-dimensional Hilbert space $H$, a \emph{state} is a positive
operator of trace one, and $S(\rho)=-\Tr(\rho\log\rho)$ is its von Neumann
entropy.  Fix $D\ge0$ and a finite-dimensional Hilbert space $R$ (a memory).
Let $\mathfrak T_D(E;R)$ be the space of operators $X$ on $\Sym E\otimes R$
with $X=(\Pi_{\le D}\otimes\one)X(\Pi_{\le D}\otimes\one)$; its states are the
states of $\Sym_{\le D}E\otimes R$.  For a subspace $U$, the partial trace
over $\Sym U^\perp$ under~(F2) maps $\mathfrak T_D(E;R)$ to
$\mathfrak T_D(U;R)$; for a state $\rho$ we write $\rho_{UR}$ for the image
and $\rho_R$ for the partial trace over all of $\Sym E$.  The conditional
entropies are $S(E|R)_\rho=S(\rho)-S(\rho_R)$ and
$S(U|R)_\rho=S(\rho_{UR})-S(\rho_R)$; when $R=\C$ we write $\rho_U$ for
$\rho_{UR}$.  The same notation is used for any finite-dimensional complex
inner product space in place of $E$.

\begin{lemma}\label{lem:entropy}
Let $V$ be a finite-dimensional complex inner product space, let
$U_1,\dots,U_m\subseteq V$ be subspaces and $c_1,\dots,c_m\ge0$ with
$\sum_ic_i\Pi_{U_i}=\one_V$, let $D\ge0$, and let $R$ be a finite-dimensional
Hilbert space.  Then every state $\rho$ of $\Sym_{\le D}V\otimes R$ satisfies
\[
  S(V|R)_\rho\;\le\;\sum_{i=1}^mc_i\,S(U_i|R)_\rho ;
  \qquad\text{in particular, for } R=\C,\qquad
  S(\rho)\le\sum_{i=1}^mc_i\,S(\rho_{U_i}).
\]
\end{lemma}

\Cref{lem:entropy} is related to a theorem of De Palma and
Trevisan~\cite[Theorem~1]{DPT} and to the work of Berta, Sutter and
Walter~\cite{BSW}.  We include a proof of the case stated, by a loss
semigroup.

\begin{proof}
\emph{The loss generator.}  For a subspace $U\subseteq V$ with orthonormal
basis $u_1,\dots,u_r$ define, for $X\in\mathfrak T_D(V;R)$,
\[
  \Lc_U(X)=\sum_{j=1}^r\Bigl(a_{u_j}Xa_{u_j}^*-\tfrac12a_{u_j}^*a_{u_j}X
  -\tfrac12Xa_{u_j}^*a_{u_j}\Bigr).
\]
Expanding $u_j$ in a fixed orthonormal basis $e_k$ of $V$ gives
$\sum_ja_{u_j}Xa_{u_j}^*=\sum_{k,l}\ip{\Pi_Ue_k}{e_l}\,a_{e_k}Xa_{e_l}^*$ and
$\sum_ja_{u_j}^*a_{u_j}=N_U$, so $\Lc_U$ does not depend on the basis and is
linear in $\Pi_U$.  Hence
\begin{equation}
  \sum_{i=1}^mc_i\Lc_{U_i}=\Lc_V,\qquad
  \Lc_V=\Lc_U+\Lc_{U^\perp}\quad\text{for every subspace }U.
  \label{eq:gen}
\end{equation}
Since $a_u$ lowers degree and $a_u^*a_u$ preserves it, $\Lc_U$ maps
$\mathfrak T_D(V;R)$ into itself, and there it has the Lindblad form with the
operators $a_{u_j}(\Pi_{\le D}\otimes\one)$.  By the theorem of Gorini,
Kossakowski, Sudarshan and Lindblad~\cite{GKS,Lindblad}
(see also~\cite[Theorems~1 and~2]{ChruscinskiPascazio}), $e^{t\Lc_U}$ is a
quantum channel (completely positive and trace preserving) on
$\mathfrak T_D(V;R)$ for $t\ge0$.  Let $\Lc^{U,0}_U$ be given by the same
formula on $\Sym U$, and $\Lc^U_U=\Lc^{U,0}_U\otimes\id_R$ on $\Sym U\otimes
R$.  By~(F2), $\Lc_U=\Lc^U_U\otimes\id$, the last factor being $\Sym U^\perp$;
therefore $\Tr_{U^\perp}\circ\Lc_U=\Lc^U_U\circ\Tr_{U^\perp}$, and
$\Tr_{U}\circ\Lc_U=0$ because $\Lc^{U,0}_U$ annihilates traces.

\emph{Monotonicity under loss on one subspace.}  Let $U\subseteq V$.  For a
state $\tau$, consider $I(U\!:\!U^\perp|R)_\tau=S(\tau_{UR})+S(\tau_{U^\perp
R})-S(\tau)-S(\tau_R)$.  If $\Phi$ is a channel acting on the factor
$\Sym_{\le D}U$ of $\Sym_{\le D}U\otimes(\Sym_{\le D}U^\perp\otimes R)$, with
Stinespring isometry $W\colon \Sym_{\le D}U\to\Sym_{\le D}U\otimes F$, then
$I(U\!:\!U^\perp|R)$ is unchanged by $W$, and the chain rule gives
$I(UF\!:\!U^\perp|R)=I(U\!:\!U^\perp|R)_{\Phi(\tau)}+I(F\!:\!U^\perp|UR)$; the
last term is nonnegative by strong subadditivity~\cite{LiebRuskai}.  So
$I(U\!:\!U^\perp|R)$ does not increase under $\Phi$.  Apply this to
$\Phi=e^{s\Lc^{U,0}_U}$, $s\ge0$, which acts on that factor and, tensored with
the identity of $\Sym U^\perp\otimes R$, is $e^{s\Lc_U}$.  The states on
$U^\perp R$ and on $R$ do not change, so $s\mapsto
S((e^{s\Lc_U}\tau)_{UR})-S(e^{s\Lc_U}\tau)$ does not increase.  Suppose
$\tau\ge\lambda(\Pi_{\le D}\otimes\one)$ with $\lambda>0$.  Then
$\tau_{UR}\ge\lambda\,\one$ on $\Sym_{\le D}U\otimes R$, because
$\Sym_{\le D}V$ contains $\Sym_{\le D}U\otimes1$.  The entropy is
differentiable at positive definite states, with derivative
$X\mapsto-\Tr(X\log\sigma)$ in traceless directions $X$; writing $DS(\sigma)$ for
this derivative and differentiating at $s=0$ gives
\begin{equation}
  DS(\tau)\bigl[\Lc_U\tau\bigr]\;\ge\;DS(\tau_{UR})\bigl[\Lc^U_U\tau_{UR}\bigr]
  \qquad\text{for every state }\tau\ge\lambda(\Pi_{\le D}\otimes\one),\ \lambda>0.
  \label{eq:derivative}
\end{equation}

\emph{Positivity along the common loss.}  Let $\rho(t)=e^{t\Lc_V}\rho$.  In the
number basis of an orthonormal basis of $V$,~(F1) gives
$\Lc_V(\lvert\alpha\rangle\langle\alpha\rvert)=\sum_k\alpha_k
\lvert\alpha-\eps_k\rangle\langle\alpha-\eps_k\rvert-|\alpha|\,
\lvert\alpha\rangle\langle\alpha\rvert$.  So $\Lc_V$ preserves the diagonal
operators and acts on them as a pure death process: $e^{t\Lc_V}$ maps
$\lvert\alpha\rangle\langle\alpha\rvert$ to a nonnegative combination of the
$\lvert\beta\rangle\langle\beta\rvert$ with $\beta\le\alpha$, in which the
coefficient of $\lvert\alpha\rangle\langle\alpha\rvert$ is
$e^{-t|\alpha|}$.  Hence $e^{t\Lc_V}(\Pi_{\le D}\otimes\one)\ge
e^{-tD}(\Pi_{\le D}\otimes\one)$, and if $\rho\ge\lambda(\Pi_{\le D}\otimes\one)$
then $\rho(t)\ge\lambda e^{-tD}(\Pi_{\le D}\otimes\one)$ for all $t\ge0$.

\emph{The flow.}  Assume first that $\rho\ge\lambda(\Pi_{\le D}\otimes\one)$
with $\lambda>0$, and put
$F(t)=S(V|R)_{\rho(t)}-\sum_ic_iS(U_i|R)_{\rho(t)}$.  The marginal $\rho(t)_R$
equals $\rho_R$, and by~\eqref{eq:gen} and the first paragraph,
$\frac{d}{dt}\rho(t)_{U_iR}=\Tr_{U_i^\perp}\bigl((\Lc_{U_i}+\Lc_{U_i^\perp})
\rho(t)\bigr)=\Lc^{U_i}_{U_i}\rho(t)_{U_iR}$.  Using~\eqref{eq:gen} once more
and the linearity of $DS(\rho(t))$,
\[
  F'(t)=\sum_{i=1}^mc_i\Bigl(DS(\rho(t))\bigl[\Lc_{U_i}\rho(t)\bigr]
  -DS(\rho(t)_{U_iR})\bigl[\Lc^{U_i}_{U_i}\rho(t)_{U_iR}\bigr]\Bigr)\;\ge\;0
\]
by~\eqref{eq:derivative} applied to the positive definite state $\rho(t)$, and
$c_i\ge0$.

\emph{The limit.}  Group the operators
$\lvert\alpha\rangle\langle\beta\rvert\otimes Y$, $Y\in\End R$, by the level
$s=|\alpha|+|\beta|$.  By~(F1),
$\Lc_V(\lvert\alpha\rangle\langle\beta\rvert)=\sum_k\sqrt{\alpha_k\beta_k}\,
\lvert\alpha-\eps_k\rangle\langle\beta-\eps_k\rvert-\tfrac s2\,
\lvert\alpha\rangle\langle\beta\rvert$, so $\Lc_V$ is block triangular, acting
as $-\tfrac s2$ on level $s$ modulo level $s-2$.  Its eigenvalues are the
numbers $-\tfrac s2$; the eigenvalue $0$ occurs only at level $0$, where
$\Lc_V$ vanishes, so its generalized eigenspace is the kernel
$\{\lvert0\rangle\langle0\rvert\otimes Y\}$.  Hence $e^{t\Lc_V}$ converges, as
$t\to\infty$, to a projection onto this kernel, and since
$\Tr_{\Sym V}\circ\Lc_V=0$ the limit is
$X\mapsto\lvert0\rangle\langle0\rvert\otimes\Tr_{\Sym V}X$.  So
$\rho(t)\to\lvert0\rangle\langle0\rvert\otimes\rho_R$ and
$\rho(t)_{U_iR}\to\lvert0\rangle\langle0\rvert\otimes\rho_R$; by continuity of
entropy in finite dimension every conditional entropy in $F$ tends to $0$.
Since $F$ is nondecreasing, $F(0)\le0$.  For a general state $\rho$ apply this
to $(1-\eps)\rho+\eps(\Pi_{\le D}\otimes\one)/\Tr(\Pi_{\le D}\otimes\one)$ and let
$\eps\to0$, using continuity of entropy and of partial traces.
\end{proof}

\subsection{The Gibbs principle}
\begin{lemma}\label{lem:gibbs}
Let $R$ be a finite-dimensional Hilbert space (possibly $R=\C$), let
$\Ac'\subseteq\Sym E\otimes R$ be a nonzero finite-dimensional graded subspace,
and let $z>0$.  For every state $\sigma$ of $\Ac'$,
\[
  S(\sigma)+(\log z)\Tr(\sigma N)\;\le\;\log\Tr_{\Ac'}(z^N),
\]
with equality if and only if $\sigma=z^N\Pi_{\Ac'}/\Tr_{\Ac'}(z^N)$.
\end{lemma}

\begin{proof}
Since $\Ac'$ is graded, $N$ preserves it.  Put $Z=\Tr_{\Ac'}(z^N)$ and
$\omega=z^N\Pi_{\Ac'}/Z$, a positive definite state of $\Ac'$ with $\log\omega=
(\log z)N-\log Z$ on $\Ac'$.  By Klein's inequality~\cite[Theorem~2.1(2)]{JOPP},
applied on $\Ac'$ to $\sigma$ and $\omega$, both of trace one, the relative entropy
$\Tr\sigma(\log\sigma-\log\omega)=-S(\sigma)-(\log z)\Tr(\sigma N)+\log Z$ is
nonnegative, and it vanishes only for $\sigma=\omega$.
\end{proof}

\section{The inequality}
\label{sec:main}

\subsection{Statement}
For a field $k$, a finite-dimensional $k$-vector space $E$, an ideal
$I\subseteq\Sym E$ and a subspace $U\subseteq E$, we write $B=\Sym E/I$,
$B[U]$ for the image of $\Sym U$ in $B$, $H_B(d)$ for the dimension of the
image of $\Sym_{\le d}E$ in $B$, and $H_{B[U]}(d)$ for the dimension of the
image of $\Sym_{\le d}U$ in $B$.  When $I$ is homogeneous and $B$ is
finite-dimensional, $P_B(z)=\sum_j(\dim B_j)z^j$ and
$P_{B[U]}(z)=\sum_j(\dim B[U]_j)z^j$.

\begin{theorem}\label{thm:main}
Let $k$ be a field, $E$ a finite-dimensional $k$-vector space,
$U_1,\dots,U_m\subseteq E$ subspaces and $c_1,\dots,c_m\ge0$ real numbers
satisfying the subspace condition~\eqref{eq:BL} over $\kb$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every homogeneous ideal $I$ with $B=\Sym E/I$ finite-dimensional
and nonzero, and every real $z>0$,
\begin{equation}
  P_B(z)\;\le\;\prod_{i=1}^m P_{B[U_i]}(z)^{c_i};
  \qquad\text{in particular}\qquad
  \dim B\;\le\;\prod_{i=1}^m(\dim B[U_i])^{c_i}.
  \label{eq:main}
\end{equation}
\item For every ideal $I\subseteq\Sym E$ and every integer $d\ge0$,
\begin{equation}
  H_B(d)\;\le\;\prod_{i=1}^m H_{B[U_i]}(d)^{c_i},
  \label{eq:filtered}
\end{equation}
with the convention $0^0=1$.
\end{enumerate}
\end{theorem}

Part~(a) is proved in characteristic zero in \Cref{sec:proof-main} and in
characteristic $p$ in \Cref{sec:proof-charp}; part~(b) follows from part~(a)
in every characteristic (\Cref{sec:proof-main}).

\begin{lemma}\label{lem:geom-BL}
Let $E$ be a finite-dimensional complex inner product space, and let
$U_1,\dots,U_m\subseteq E$ and $c_1,\dots,c_m\ge0$ satisfy
$\sum_ic_i\Pi_{U_i}=\one_E$.  Then the subspace condition~\eqref{eq:BL} holds.
\end{lemma}

\begin{proof}
Let $K\subseteq E$ and $Q=\Pi_{K^\perp}$.  Then
$\dim(E/K)=\Tr Q=\sum_ic_i\Tr(Q\Pi_{U_i}Q)$, and
$\Tr(Q\Pi_{U_i}Q)=\|Q\Pi_{U_i}\|_\HS^2\le\rk(Q\Pi_{U_i})$ because
$\|Q\Pi_{U_i}\|\le1$.  The restriction of $Q$ to $U_i$ has kernel $U_i\cap K$, so
$\rk(Q\Pi_{U_i})=\dim U_i-\dim(U_i\cap K)=\dim\bigl((U_i+K)/K\bigr)$.
\end{proof}

\begin{remark}[dual form]\label{rem:dual}
For a subspace $W$ of the dual space $E^\vee$ let $K=W^\perp\subseteq E$ be its
common kernel, and let $r_i\colon E^\vee\to U_i^\vee$ be restriction.  Then
$\dim W=\dim(E/K)$, and $r_i(W)$ consists of the linear forms on $U_i$ that
vanish on $U_i\cap K$, so $\dim r_i(W)=\dim\bigl((U_i+K)/K\bigr)$.  Since
every subspace $K$ of $E$ is the common kernel of $K^\perp\subseteq E^\vee$,
the subspace condition~\eqref{eq:BL} is equivalent to
$\dim W\le\sum_ic_i\dim r_i(W)$ for every subspace $W\subseteq E^\vee$, the
subspace condition of~\cite{BCCT08} for the maps $r_i$.  Their scaling
condition $\dim E^\vee=\sum_ic_i\dim U_i^\vee$ is not assumed in
Theorem~\ref{thm:main}.
\end{remark}

\begin{remark}[finite sets]\label{rem:finite}
Let $V=k^n$, $E=V^\vee$, and let $\mathcal X\subseteq V$ be a finite set with
vanishing ideal $I$.  For a subspace $U\subseteq E$ let
$\pi_U\colon V\to U^\vee$ be the map $x\mapsto(u\mapsto u(x))$.  Evaluation
identifies $B=\Sym E/I$ with the algebra of functions on $\mathcal X$, and
for $d\ge|\mathcal X|-1$ every function on $\mathcal X$ is the restriction of
a polynomial of degree at most $d$ (a product of $|\mathcal X|-1$ affine
linear forms separates one point from the others), so
$H_B(d)=|\mathcal X|$.  The image of $\Sym_{\le d}U$ in $B$ consists of the
functions $x\mapsto f(\pi_U(x))$ with $f$ a polynomial of degree at most $d$
on $U^\vee$, so likewise $H_{B[U]}(d)=|\pi_U(\mathcal X)|$.  If the subspace
condition holds over $\kb$, \eqref{eq:filtered} therefore gives
\[
  |\mathcal X|\;\le\;\prod_{i=1}^m|\pi_{U_i}(\mathcal X)|^{c_i}.
\]
Inequalities of this form for finite sets, with constant one, are due to
Christ, Demmel, Knight, Scanlon and Yelick, for torsion-free discrete abelian
groups~\cite[Theorem~1.4]{CDKSY} and, for weights in $[0,1]$, for
finite-dimensional vector spaces over an arbitrary field, with the condition
over the field itself~\cite[Theorem~2.5]{CDKSY}; we claim no priority for the
remark.
\end{remark}

\subsection{Geometric position}

\begin{proposition}\label{prop:balanced}
Let $E$ be a finite-dimensional complex inner product space, let
$U_1,\dots,U_m\subseteq E$ and $c_1,\dots,c_m\ge0$ satisfy
$\sum_ic_i\Pi_{U_i}=\one_E$, and let $B=\Sym E/I$ be a nonzero
finite-dimensional graded quotient.  Then for every $z>0$,
$P_B(z)\le\prod_iP_{B[U_i]}(z)^{c_i}$.  More precisely, let $\Ac=I^\perp$ be
the inverse system, $D$ the top degree of $B$, and
\begin{equation}
  \rho_z=\frac{z^N \Pi_\Ac}{P_B(z)},
  \label{eq:gibbs}
\end{equation}
a state of $\Sym_{\le D}E$, with partial traces $\rho_{z,U_i}$.  Then
\begin{align}
  \log P_B(z)&=S(\rho_z)+(\log z)\Tr(\rho_zN) \label{eq:chain1}\\
  &\le\sum_{i=1}^mc_i\Bigl(S(\rho_{z,U_i})+(\log z)\Tr(\rho_{z,U_i}N)\Bigr)
  \label{eq:chain2}\\
  &\le\sum_{i=1}^mc_i\log P_{B[U_i]}(z). \label{eq:chain3}
\end{align}
\end{proposition}

\begin{proof}
By \Cref{lem:inverse}(a) with $T=\C$, $N$ commutes with $\Pi_\Ac$ and
$\Tr(z^N\Pi_\Ac)=\sum_jz^j\dim\Ac_j=P_B(z)$, so $\rho_z$ is a state and
$\log\rho_z=(\log z)N-\log P_B(z)$ on $\Ac$; this gives~\eqref{eq:chain1}.  By
(F3) and the hypothesis, $N=d\Gamma(\one_E)=\sum_ic_id\Gamma(\Pi_{U_i})=
\sum_ic_iN_{U_i}$, and $\Tr(\rho_zN_{U_i})=\Tr(\rho_{z,U_i}N)$ because
$N_{U_i}=N^{U_i}\otimes\one$.  Together with \Cref{lem:entropy} (with $V=E$
and $R=\C$) this gives~\eqref{eq:chain2}.  By \Cref{lem:support},
$\rho_{z,U_i}$ is a state of $\Ac_{U_i}$, which is graded with
$\Tr_{\Ac_{U_i}}(z^N)=P_{B[U_i]}(z)$ by \Cref{lem:inverse}(c); so
\Cref{lem:gibbs} gives~\eqref{eq:chain3}, using $c_i\ge0$.
\end{proof}

At $z=1$ the state $\rho_1$ is the maximally mixed state of $\Ac$; by
\Cref{lem:support} its partial trace to $U_i$ has range exactly $\Ac_{U_i}$, of
dimension $\dim B[U_i]$, and the chain says that $\log\dim\Ac$ is at most the
weighted sum of the logarithms of the dimensions of the ranges of these
partial traces.

\subsection{Reductions}

\begin{lemma}[the field]\label{lem:field}
Let $E$ be a finite-dimensional vector space over a field $k$, and
$U_1,\dots,U_m\subseteq E$ and $c_1,\dots,c_m\ge0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If~\eqref{eq:BL} holds over $\kb$, it holds over $k$.  If $k$ is perfect
and~\eqref{eq:BL} holds over $k$, it holds over $\kb$.
\item The dimensions of the graded pieces of $B$ and of the $B[U_i]$, and the
numbers $H_B(d)$ and $H_{B[U_i]}(d)$, do not change when $k$, $E$, $I$ and the
$U_i$ are replaced by $\kb$, $E\otimes_k\kb$, $I\otimes_k\kb$ and
$U_i\otimes_k\kb$.
\item If \Cref{thm:main}\textup{(a)} holds whenever $k=\C$, then it holds for
every field $k$ of characteristic zero.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Dimensions of subspaces and of their sums do not change under extension
of scalars, so testing~\eqref{eq:BL} over $\kb$ on $K\otimes_k\kb$ gives it
over $k$.  For the converse let $\bar E=E\otimes_k\kb$ and $\bar U_i=U_i\otimes_k\kb$,
and for subspaces $K\subseteq\bar E$ put
$g(K)=\dim(\bar E/K)-\sum_ic_i\dim\bigl((\bar U_i+K)/K\bigr)$.  Since
$\dim\bigl((U+K)/K\bigr)=\dim U-\dim(U\cap K)$, and
$\dim(U\cap K)+\dim(U\cap L)\le\dim(U\cap(K+L))+\dim(U\cap K\cap L)$, the
function $g$ is supermodular: $g(K+L)+g(K\cap L)\ge g(K)+g(L)$.  It takes
finitely many values.  Suppose its maximum is positive.  The maximizers are
closed under sum and intersection, so their sum $K^*$ is the largest
maximizer.  Every $\sigma\in\Gal(\kb/k)$ acts on $\bar E=E\otimes_k\kb$ through
the second factor, fixes each $\bar U_i$ and preserves dimensions, so
$g(\sigma K)=g(K)$ and $\sigma K^*=K^*$.  The reduced row echelon basis of
$K^*$ with respect to a basis of $E$ is unique, so its entries are fixed by
$\Gal(\kb/k)$, whose fixed field is $k$~\cite[Tag~0BML]{Stacks}, since $\kb/k$ is
normal and, $k$ being perfect, separable~\cite[Tags~030Y and~030Z]{Stacks}
(for an algebraic extension, whose transcendence bases are empty, the notion
of~\cite[Tag~030O]{Stacks} is the usual one), hence
Galois~\cite[Tag~09I0]{Stacks}.
Thus $K^*=K_0\otimes_k\kb$ for a subspace $K_0\subseteq E$ with
$\dim(E/K_0)-\sum_ic_i\dim\bigl((U_i+K_0)/K_0\bigr)=g(K^*)>0$, which
contradicts~\eqref{eq:BL} over $k$.

(b) Extension of scalars is exact, $(I\otimes_k\kb)_j=I_j\otimes_k\kb$,
$\bigl((I\otimes_k\kb)\cap\Sym^j\bar U\bigr)=(I_j\cap\Sym^jU)\otimes_k\kb$, and
the same holds for the images of $\Sym_{\le d}E$ and $\Sym_{\le d}U$.

(c) Identify $E$ with $k^n$, and choose finitely many homogeneous generators of
$I$ and a basis of each $U_i$.  Let $k_0\subseteq k$ be the subfield generated
by their coordinates.  It is finitely generated over $\Q$, hence embeds in
$\C$.  Let $E_0=k_0^n$, $I_0\subseteq\Sym E_0$ the ideal generated by the
chosen generators and $U_{i,0}$ the $k_0$-spans of the chosen bases.  The
dimensions of $K_0$, of $U_{i,0}+K_0$, of the graded pieces of $I_0$, and of
$(I_0\cap\Sym U_{i,0})_j=(I_0)_j\cap\Sym^jU_{i,0}$ do not change under
extension of scalars to $k$ or to $\C$.  Hence the subspace condition over $k$
implies it for the data over $k_0$ (test it on $K=K_0\otimes k$), and the
Hilbert series of $B$ and of the $B[U_i]$ are those of the data over $k_0$
and of the data over $\C$.  It remains to show that the subspace condition for
the data over $k_0$ implies it for $E_\C=E_0\otimes\C$.  Let $\bar k_0$ be the
algebraic closure of $k_0$ in $\C$; by~(a), $k_0$ being perfect, the condition
holds over $\bar k_0$.  Whether a subspace $K\subseteq E_\C$ violates it depends
only on $a=\dim K$ and the numbers $b_i=\dim(K\cap U_{i,0}\otimes\C)$, since
$\dim((U_i+K)/K)=\dim U_i-b_i$.  In each standard affine chart of the
Grassmannian of $a$-planes, the $K$ with given $b_i$ form, by rank conditions
on minors, a finite union of sets $\{f_1=\dots=f_r=0,\ g\ne0\}$ with
polynomials $f_l,g$ having coefficients in $k_0$.  Suppose that some $K$ over
$\C$ violates the condition, and take such a set containing it.  The ideal
$(f_1,\dots,f_r,gy-1)$ of $\bar k_0[x,y]$ is proper, since it stays proper over
$\C$; it lies in a maximal ideal, whose residue field is finite over $\bar k_0$
by the Nullstellensatz~\cite[Tag~00FV]{Stacks}, hence equal to $\bar k_0$.  This
gives a subspace over $\bar k_0$ with the same $a$ and $b_i$, which violates the
condition over $\bar k_0$, a contradiction.
\end{proof}

\begin{lemma}[real weights]\label{lem:real}
Fix a field $k$, $E$, $I$ and the $U_i$.  If \Cref{thm:main}\textup{(a)} holds
for all rational weights satisfying~\eqref{eq:BL} over $\kb$, it holds for all
real weights satisfying~\eqref{eq:BL} over $\kb$.
\end{lemma}

\begin{proof}
Let $\mathcal C\subseteq\R^m_{\ge0}$ be the set of weights
satisfying~\eqref{eq:BL} over $\kb$; if $c\in\mathcal C$ and $c'\ge c$ then
$c'\in\mathcal C$, since the right side of~\eqref{eq:BL} increases with each
$c_i$.  Given $c\in\mathcal C$, choose rational $c^{(n)}\ge c$ with
$c^{(n)}\to c$.  Then $c^{(n)}\in\mathcal C$, so
$\log P_B(z)\le\sum_ic^{(n)}_i\log P_{B[U_i]}(z)$ by the rational case, and
$n\to\infty$ gives it for $c$.
\end{proof}

With $\bar E=E\otimes_k\kb$ and $\bar U_i=U_i\otimes_k\kb$: as $K$ ranges over
the subspaces of $\bar E$, the vectors
\[
  \bigl(\dim(\bar E/K),\dim((\bar U_1+K)/K),\dots,\dim((\bar U_m+K)/K)\bigr)
\]
take finitely many values, so for every integer $N\ge1$ the set
$\mathcal C\cap[0,N]^m$ is a bounded polyhedron defined by finitely many linear
inequalities with integer coefficients.  It is therefore the convex hull of its
finitely many vertices, and each vertex is the unique solution of a system of
linear equations with integer coefficients~\cite[Theorems~2.2 and~2.3]{SchrijverCourse},
hence rational by Cramer's rule.  The
same holds for any finite list of subspaces of a finite-dimensional space.

\begin{lemma}[excess dimension]\label{lem:excess}
Let $E$ be a vector space of dimension $n$ over any field, $M\ge1$ an
integer, and $W_1,\dots,W_\nu\subseteq E$ subspaces, repetitions allowed, such
that
\[
  s(K)=\sum_{j=1}^\nu\dim\bigl((W_j+K)/K\bigr)-M\dim(E/K)\;\ge\;0
  \qquad\text{for every subspace }K\subseteq E.
\]
Then there are subspaces $W_j'\subseteq W_j$ with
$\sum_j\dim W_j'=Mn$ for which the same inequalities hold.
\end{lemma}

\begin{proof}
We induct on $s(0)=\sum_j\dim W_j-Mn\ge0$.  If $s(0)=0$ there is nothing to
do.  The function $K\mapsto\dim((W+K)/K)=\dim W-\dim(W\cap K)$ is submodular
and $K\mapsto M\dim(E/K)$ is modular, so $s$ is submodular, and the set
$\mathcal T$ of subspaces with $s(K)=0$ is closed under sum and intersection;
it contains $E$.  Let $K_0$ be the intersection of all members of
$\mathcal T$; then $K_0\in\mathcal T$.  If $s(0)>0$ then $K_0\ne0$, and some
$W_j$ meets $K_0$ nontrivially: otherwise
$s(K_0)=\sum_j\dim W_j-M(n-\dim K_0)\ge s(0)>0$.  Choose $0\ne v\in W_j\cap
K_0$ and a hyperplane $W_j'$ of $W_j$ not containing $v$, and replace $W_j$ by
$W_j'$.  For $K\in\mathcal T$ we have $v\in K$, so $W_j'+K=W_j+K$ and $s(K)$
does not change.  For $K\notin\mathcal T$, $s(K)\ge1$ because $s$ is
integer-valued, and $s(K)$ drops by at most one.  So the inequalities persist,
and $s(0)$ has dropped by one.
\end{proof}

\begin{lemma}[approximate balancing]\label{lem:balance}
Let $E=\C^n$ with its standard inner product, let $W_1,\dots,W_\nu\subseteq E$
be subspaces of dimensions $d_j$, and let $c_1,\dots,c_\nu\ge0$ satisfy
\[
  \sum_jc_jd_j=n\qquad\text{and}\qquad
  \dim(E/K)\le\sum_jc_j\dim\bigl((W_j+K)/K\bigr)\ \text{ for every subspace }K.
\]
Then for every $\eps>0$ there is $g\in\mathrm{GL}_n(\C)$ with
$\bigl\|\sum_jc_j\Pi_{gW_j}-\one\bigr\|_\HS<\eps$.
\end{lemma}

This is the statement that such data lie in the closure of geometric
position~\cite{Barthe,BCCT08,GGOW}; we give a proof.

\begin{proof}
We may assume $n\ge1$ and drop the $W_j$ that are zero.  For each $j$ fix an
$n\times d_j$ matrix $A_j$ whose orthonormal columns span $W_j$, and for
positive definite $G$ put
\[
  \Psi(G)=\sum_jc_j\log\det(A_j^*GA_j)-\log\det G .
\]

\emph{$\Psi$ is bounded below.}  Suppose $\Psi(G_l)\to-\infty$.  Write
$G_l=Q_l\,\mathrm{diag}(e^{x_{l,1}},\dots,e^{x_{l,n}})\,Q_l^*$ with $Q_l$
unitary and $x_{l,1}\ge\dots\ge x_{l,n}$, and pass to a subsequence with
$Q_l\to Q$.  Let $q_1,\dots,q_n$ be the columns of $Q$ and
$L_t=\mathrm{span}(q_1,\dots,q_t)$.  For each $j$ let $S_j\subseteq\{1,\dots,n\}$
be the set of rows of $Q^*A_j$ chosen greedily: row $s$ is chosen if it is not
in the span of the rows chosen before it.  Then the minor $(Q^*A_j)_{S_j}$ is
nonzero, and $|S_j\cap\{1,\dots,t\}|$ is the rank of the first $t$ rows of
$Q^*A_j$, which is $\dim\Pi_{L_t}(W_j)=\dim\bigl((W_j+L_t^\perp)/L_t^\perp\bigr)$.
By the Cauchy--Binet formula,
$\det(A_j^*G_lA_j)=\sum_{|S|=d_j}|\det(Q_l^*A_j)_S|^2e^{\sum_{s\in S}x_{l,s}}$,
so for large $l$ it is at least $\kappa_je^{\sum_{s\in S_j}x_{l,s}}$ with
$\kappa_j=\tfrac12|\det(Q^*A_j)_{S_j}|^2>0$.  Summation by parts gives, with
$x_t=x_{l,t}$,
\[
  \Psi(G_l)\ge\sum_jc_j\log\kappa_j+\sum_{t=1}^{n-1}(x_t-x_{t+1})
  \Bigl(\sum_jc_j\dim \Pi_{L_t}(W_j)-t\Bigr)+x_n\Bigl(\sum_jc_jd_j-n\Bigr).
\]
The last term vanishes, and each bracket is nonnegative by the hypothesis with
$K=L_t^\perp$, for which $\dim(E/K)=t$.  So $\Psi(G_l)$ is bounded below, a
contradiction.

\emph{The gradient.}  For $g\in\mathrm{GL}_n(\C)$ and Hermitian $X$ put
$\varphi(t)=\Psi(g^*e^{tX}g)$.  With $M_j=gA_j$,
$\frac{d}{dt}\log\det(M_j^*e^{tX}M_j)\big|_{t=0}=\Tr\bigl(M_j(M_j^*M_j)^{-1}
M_j^*X\bigr)=\Tr(\Pi_{gW_j}X)$, so $\varphi'(0)=\Tr(D(g)X)$ with
$D(g)=\sum_jc_j\Pi_{gW_j}-\one$.  Diagonalizing $X$ and applying Cauchy--Binet
again, $\det(M_j^*e^{tX}M_j)$ is a positive combination of exponentials
$e^{t\lambda}$ with $|\lambda|\le d_j\|X\|$, so the second derivative of its
logarithm is a variance of such exponents and lies in $[0,d_j^2\|X\|^2]$; the
term $-\log\det(g^*e^{tX}g)=-t\Tr X-\log\det(g^*g)$ is affine.  Hence
$0\le\varphi''\le C\|X\|^2$ with $C=\sum_jc_jd_j^2>0$.

\emph{Descent.}  Suppose $\|D(g)\|_\HS\ge\eps$ for every $g$.  Given $g$,
take $X=-D(g)/\|D(g)\|_\HS$, so $\|X\|\le1$ and $\varphi'(0)=-\|D(g)\|_\HS$.
For $s=\eps/C$,
$\Psi\bigl((e^{sX/2}g)^*(e^{sX/2}g)\bigr)=\varphi(s)\le\varphi(0)-s\eps+
\tfrac12Cs^2=\Psi(g^*g)-\eps^2/(2C)$.  Iterating from $g=\one$ makes $\Psi$
unbounded below, a contradiction.
\end{proof}

\begin{lemma}[simultaneous limit]\label{lem:limit}
Let $E=\C^n$ with its standard inner product, $B=\Sym E/I$ a nonzero
finite-dimensional graded quotient, $W_1,\dots,W_\nu\subseteq E$ subspaces,
$c_1,\dots,c_\nu\ge0$, and $g_l\in\mathrm{GL}_n(\C)$ with
$\sum_jc_j\Pi_{g_lW_j}\to\one$.  Then there are a homogeneous ideal $J$ and
subspaces $W_j^\infty$ with $\dim W_j^\infty=\dim W_j$, such that
$B'=\Sym E/J$ satisfies $\dim B'_d=\dim B_d$ for all $d$,
$\sum_jc_j\Pi_{W_j^\infty}=\one$, and $\dim B'[W_j^\infty]_d\le\dim B[W_j]_d$
for all $j$ and $d$.
\end{lemma}

\begin{proof}
Let $D$ be the top degree of $B$, so $I_d=\Sym^dE$ for $d>D$.  The graded
algebra automorphism $\Sym(g_l)$ carries $I$ to an ideal $I^{(l)}$ and $\Sym
W_j$ onto $\Sym(g_lW_j)$, so $\Sym E/I^{(l)}$ has the same Hilbert series as
$B$ and its subalgebra generated by $g_lW_j$ has the same Hilbert series as
$B[W_j]$.  The pieces $I^{(l)}_d$, $d\le D$, and the subspaces $g_lW_j$ are
points of finitely many compact Grassmannians; pass to a subsequence along
which they converge, to $J_d$ and $W_j^\infty$, and put $J_d=\Sym^dE$ for
$d>D$.  The condition $E\cdot I^{(l)}_d\subseteq I^{(l)}_{d+1}$ is closed, so
$J$ is an ideal, with $\dim J_d=\dim I_d$.  Since orthogonal projections
depend continuously on the subspace, $\sum_jc_j\Pi_{W_j^\infty}=\one$.  Finally
$\dim B'[W]_d=\dim(\Sym^dW+J_d)-\dim J_d$, and $\Sym^d(g_lW_j)\to
\Sym^dW_j^\infty$; for converging subspaces $X_l\to X$, $Y_l\to Y$ of fixed
dimensions, $\dim(X+Y)\le\liminf\dim(X_l+Y_l)$ by lower semicontinuity of
rank.  Hence $\dim B'[W_j^\infty]_d\le\dim B[W_j]_d$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main} in characteristic zero, and of
part (b)}
\label{sec:proof-main}
(a) Let $k$ have characteristic zero.  By \Cref{lem:field}(a),(c) and
\Cref{lem:real} we may assume $k=\C$ and $c_i=m_i/M$ with integers $m_i\ge0$
and $M\ge1$.  Identify $E$ with $\C^n$.  Let $W_1,\dots,W_\nu$ be the list in
which each $U_i$ appears $m_i$ times; then the subspace condition is the
hypothesis of \Cref{lem:excess}, and
$\prod_iP_{B[U_i]}^{c_i}=\prod_jP_{B[W_j]}^{1/M}$.  \Cref{lem:excess} gives
$W_j'\subseteq W_j$ with $\sum_j\frac1M\dim W_j'=n$ satisfying the subspace
condition with all weights $\frac1M$; since $B[W_j']\subseteq B[W_j]$ as graded
subspaces, $P_{B[W_j']}(z)\le P_{B[W_j]}(z)$ for $z>0$.  By
\Cref{lem:balance} there are $g_l$ with $\sum_j\frac1M\Pi_{g_lW_j'}\to\one$,
and \Cref{lem:limit} gives $B'$ and $W_j^\infty$.  By
\Cref{prop:balanced} applied to $B'$,
\[
  P_B(z)=P_{B'}(z)\le\prod_jP_{B'[W_j^\infty]}(z)^{1/M}\le
  \prod_jP_{B[W_j']}(z)^{1/M}\le\prod_jP_{B[W_j]}(z)^{1/M}
  =\prod_iP_{B[U_i]}(z)^{c_i}.
\]
Taking $z=1$ gives the second inequality in~\eqref{eq:main}.

(b) Let $k$ be any field, and assume part~(a) for $k$.  If $1\in I$, both
$H_B(d)$ and every $H_{B[U_i]}(d)$ vanish and \eqref{eq:filtered} reads
$0\le\prod_i0^{c_i}$.  Otherwise, for $0\ne f\in\Sym E$ let $\mathrm{lf}(f)$ be
its homogeneous component of highest degree, and let $\mathrm{in}(I)$ be the
span of the $\mathrm{lf}(f)$, $f\in I$; it is a homogeneous ideal with
$\mathrm{in}(I)_0=0$.  Taking the component of degree $j$ maps
$I\cap\Sym_{\le j}E$ onto $\mathrm{in}(I)_j$ with kernel
$I\cap\Sym_{\le j-1}E$, so $\dim(I\cap\Sym_{\le d}E)=\sum_{j\le
d}\dim\mathrm{in}(I)_j$, and the graded algebra
$G=\Sym E/(\mathrm{in}(I)+\mathfrak m^{d+1})$, where
$\mathfrak m=\bigoplus_{j\ge1}\Sym^jE$, is nonzero with $\dim G=H_B(d)$.  In
the same way $H_{B[U]}(d)=\sum_{j\le d}\bigl(\dim\Sym^jU-
\dim\mathrm{in}(I\cap\Sym U)_j\bigr)$, where $\mathrm{in}(I\cap\Sym U)$ is
formed in $\Sym U$, while
$\dim G[U]=\sum_{j\le d}\bigl(\dim\Sym^jU-\dim(\mathrm{in}(I)_j\cap\Sym^j
U)\bigr)$.  Since $\mathrm{in}(I\cap\Sym U)\subseteq\mathrm{in}(I)\cap\Sym U$,
we get $\dim G[U]\le H_{B[U]}(d)$.  By~(a) at $z=1$, applied to $G$ with the
same $U_i$ and $c_i$,
$H_B(d)=\dim G\le\prod_i(\dim G[U_i])^{c_i}\le\prod_iH_{B[U_i]}(d)^{c_i}$.
\qed

\subsection{Sharpness and the characterization}

\begin{proposition}\label{prop:sharp}
Let $E=U_1\oplus\dots\oplus U_m$ over a field $k$, let
$B_i=\Sym U_i/I_i$ be nonzero finite-dimensional graded quotients, and let
$I=\sum_iI_i\Sym E$, so that $B=\Sym E/I\cong B_1\otimes\dots\otimes B_m$.
Then the subspace condition holds over $\kb$ with $c_1=\dots=c_m=1$,
$B[U_i]\cong B_i$, and $P_B(z)=\prod_iP_{B[U_i]}(z)$ for every $z$.  In
particular the constant one in~\eqref{eq:main} cannot be replaced by a smaller
one, even on algebras of arbitrarily large dimension.
\end{proposition}

\begin{proof}
Since $E=\sum_iU_i$, $E/K=\sum_i(U_i+K)/K$ for every $K$, which gives the
subspace condition, over $k$ and over $\kb$.  Under $\Sym E=\bigotimes_i\Sym
U_i$ we have $B\cong\bigotimes_iB_i$, so $P_B=\prod_iP_{B_i}$, and the kernel
of $\Sym U_i\to B$ is $I_i$, so $B[U_i]\cong B_i$.
\end{proof}

\begin{theorem}\label{thm:char}
Let $k$ be a perfect field, $E$ a finite-dimensional $k$-vector space,
$U_1,\dots,U_m\subseteq E$ subspaces and $c_1,\dots,c_m\ge0$ real numbers.
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The subspace condition~\eqref{eq:BL} holds.
\item $P_B(z)\le\prod_iP_{B[U_i]}(z)^{c_i}$ for every nonzero
finite-dimensional graded quotient $B$ of $\Sym E$ and every $z>0$.
\item $\dim B\le\prod_i(\dim B[U_i])^{c_i}$ for every nonzero
finite-dimensional graded quotient $B$ of $\Sym E$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) implies~\eqref{eq:BL} over $\kb$ by \Cref{lem:field}(a), hence (ii) by
\Cref{thm:main}; and (ii) implies (iii) at $z=1$.  Assume (iii) and let
$K\subseteq E$, $q=\dim(E/K)$ and $w_i=\dim\bigl((U_i+K)/K\bigr)$.  For $D\ge1$
let $B_D=\Sym E/(K\Sym E+\mathfrak m^{D+1})\cong\Sym(E/K)/\mathfrak
m_{E/K}^{D+1}$.  Then $\dim B_D=\binom{D+q}{q}\ge D^q/q!$.  The image of $\Sym
U_i$ in $\Sym(E/K)$ is $\Sym\pi(U_i)$, where $\pi\colon E\to E/K$, so
$\dim B_D[U_i]=\binom{D+w_i}{w_i}\le(D+1)^{w_i}$.  By (iii),
$D^q/q!\le(D+1)^{\sum_ic_iw_i}$ for every $D\ge1$, and letting
$D\to\infty$ gives $q\le\sum_ic_iw_i$, which is~\eqref{eq:BL}.
\end{proof}

\section{Equality in geometric position}
\label{sec:equality}

\subsection{The equality theorem}

\begin{theorem}\label{thm:equality}
Let $E$ be a finite-dimensional complex inner product space, let
$U_1,\dots,U_m\subseteq E$ be subspaces and $c_1,\dots,c_m>0$ with
$\sum_ic_i\Pi_{U_i}=\one_E$, and let $B=\Sym E/I$ be a nonzero
finite-dimensional graded quotient.  Let $L=I_1\subseteq E$ be the space of
linear relations of $B$ and $E'=L^\perp$.  If
$P_B(z)=\prod_iP_{B[U_i]}(z)^{c_i}$ for one $z>0$, then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for each $i$ the ideal $I$ is generated by $I\cap\Sym U_i$ and
$I\cap\Sym U_i^\perp$, so that $B\cong B[U_i]\otimes B[U_i^\perp]$;
\item each $\Pi_{U_i}$ maps $L$ into $L$, and the restrictions of
$\Pi_{U_1},\dots,\Pi_{U_m}$ to $E'$ commute;
\item $I$ is generated by $L$ together with the ideals $I\cap\Sym C_\sigma$,
where $C_\sigma$ runs over the cells of the restrictions of the $\Pi_{U_i}$
to $E'$; thus $B\cong\bigotimes_\sigma B[C_\sigma]$.
\end{enumerate}
Conversely, if \textup{(b)} and \textup{(c)} hold, then
$P_B(z)=\prod_iP_{B[U_i]}(z)^{c_i}$ for every $z>0$.  In particular, if $B$
has no linear relations and two of the projections $\Pi_{U_i}$ do not commute,
then $P_B(z)<\prod_iP_{B[U_i]}(z)^{c_i}$ for every $z>0$.
\end{theorem}

In terms of inverse systems, part~(a) says that
$\Ac=\Ac_{U_i}\otimes\Ac_{U_i^\perp}$ (Steps~3 and~4 of the proof).  Combining
the two directions, equality at one $z>0$ implies equality at every $z>0$.

\begin{proof}
Let $D$ be the top degree of $B$, $\rho=\rho_z$ the state~\eqref{eq:gibbs},
$Z=P_B(z)$, and $\Pi=\Pi_\Ac$.

\emph{Step 1: the partial traces are Gibbs states.}  Equality forces equality
in~\eqref{eq:chain2} and~\eqref{eq:chain3}.  The difference of the two sides
of~\eqref{eq:chain3} is a combination, with positive coefficients $c_i$, of
the nonnegative gaps of \Cref{lem:gibbs}; so each gap vanishes and
$\rho_{U_i}=z^N\Pi_{\Ac_{U_i}}/P_{B[U_i]}(z)$ for every $i$.

\emph{Step 2: compressed creation operators preserve $\Ac$.}  Fix $i$, write
$U=U_i$, and put $\mathcal K=\Ac_U\otimes\Sym_{\le D}U^\perp$, which contains
$\Ac$ by \Cref{lem:support}.  Let $u\in U$ be a unit vector.  By
\Cref{lem:inverse}(c), $a_u$ maps $\Ac_U$ into itself; let $b\in\End(\Ac_U)$ be
its restriction and $b^*$ the adjoint of $b$ in $\Ac_U$, that is, the
compression $\Pi_{\Ac_U}m_u$ of the creation operator to $\Ac_U$.  On
$\mathcal K$ put $\mathfrak b=b\otimes\one$, with adjoint
$\mathfrak b^*=b^*\otimes\one$ in $\mathcal K$.  By~(F2), $\mathfrak b$ is the
restriction of $a_u$ to $\mathcal K$, so $\mathfrak b\Pi=\Pi\mathfrak b\Pi$ by
\Cref{lem:inverse}(b).  Since $\mathfrak b$ lowers degree by one,
$\mathfrak bz^N=z\,z^N\mathfrak b$, and $z^N$ commutes with $\Pi$.  Hence
\begin{equation}
  \Tr(\rho\,\mathfrak b^*\mathfrak b)=Z^{-1}\Tr(\mathfrak bz^N\Pi\mathfrak b^*)
  =zZ^{-1}\Tr(z^N\mathfrak b\Pi\mathfrak b^*)
  =z\Tr(\rho\,\mathfrak b\Pi\mathfrak b^*),
  \label{eq:shift1}
\end{equation}
using $\mathfrak b\Pi\mathfrak b^*=\Pi\mathfrak b\Pi\mathfrak b^*\Pi$ in the last
step.  On the other hand $\mathfrak b^*\mathfrak b=b^*b\otimes\one$ and
$\mathfrak b\mathfrak b^*=bb^*\otimes\one$ are operators of the first factor,
so their expectations in $\rho$ are those in $\rho_U$, which is the Gibbs state
of $\Ac_U$ by Step~1; the same computation in $\Ac_U$ gives
\begin{equation}
  \Tr(\rho\,\mathfrak b^*\mathfrak b)=\Tr(\rho_U\,b^*b)
  =z\Tr(\rho_U\,bb^*)=z\Tr(\rho\,\mathfrak b\mathfrak b^*).
  \label{eq:shift2}
\end{equation}
Here it matters that $b^*$ is the compressed operator: $b^*b$ and $bb^*$ are
operators on $\Ac_U$.  Subtracting~\eqref{eq:shift1} from~\eqref{eq:shift2},
\[
  0=\Tr\bigl(\rho\,\mathfrak b(\one-\Pi)\mathfrak b^*\bigr)
  =Z^{-1}\bigl\|(\one-\Pi)\mathfrak b^*\Pi z^{N/2}\bigr\|_\HS^2 ,
\]
and since $z^{N/2}$ is invertible and commutes with $\Pi$,
$(\one-\Pi)\mathfrak b^*\Pi=0$.  Thus $\Ac$ is invariant under $b\otimes\one$ and
$b^*\otimes\one$, for the restriction $b$ of every $a_u$, $u\in U$.

\emph{Step 3: $\Ac=\Ac_U\otimes\Ac_{U^\perp}$.}  Put
$\Ac_{U^\perp}=\rho_{U^\perp}(\Ac)$.  For $a\in\Ac_U$ and $h\in\Sym U^\perp$,
$\rho_{U^\perp}(a\otimes h)=a(0)h$, where $a(0)$ is the constant term.  If
$\dim\Ac_U=1$, then $\Ac_U=\C1$ and $\Ac\subseteq1\otimes\Sym_{\le D}U^\perp$,
so $\Ac=1\otimes\Ac_{U^\perp}$.  Suppose $\dim\Ac_U\ge2$, and let $\mathcal R$
be the unital $*$-algebra of operators on $\Ac_U$ generated by the
restrictions $b$ of the $a_u$, $u\in U$.  If $W\subseteq\Ac_U$ is a nonzero
$\mathcal R$-invariant subspace and $0\ne w\in W$ has a nonzero component of
top degree $j$, then a product of $j$ operators $b$ (a partial derivative of
order $j$ in an orthonormal basis of $U$) maps $w$ to a nonzero constant, so
$1\in W$.  The orthogonal complement of $W$ in $\Ac_U$ is also invariant; if it
were nonzero it would contain $1$ as well.  So $\mathcal R$ acts irreducibly,
and by Burnside's theorem, in the form of~\cite[Theorem~2.1]{Yahaghi} (an irreducible
algebra of triangularizable matrices is the full matrix algebra, and over
$\C$ every matrix is triangularizable), $\mathcal R=\End(\Ac_U)$.  By Step~2, $\Pi$
commutes with $X\otimes\one$ for every $X\in\mathcal R$, so $\Pi=\one\otimes\Pi'$
for an orthogonal projection $\Pi'$ of $\Sym_{\le D}U^\perp$, and
$\Ac=\Ac_U\otimes A'$ with $A'$ the range of $\Pi'$.  Since $1\in\Ac_U$, the
formula for $\rho_{U^\perp}$ gives $A'=\Ac_{U^\perp}$.

\emph{Step 4: part (a).}  In each degree, under the orthogonal decomposition
$\Sym E=\Sym U\otimes\Sym U^\perp$, the orthogonal complement of
$\Ac_U\otimes\Ac_{U^\perp}$ is $\Ac_U^\perp\otimes\Sym U^\perp+\Sym
U\otimes\Ac_{U^\perp}^\perp$, and by \Cref{lem:inverse}(c),
$\Ac_U^\perp=I\cap\Sym U$ and $\Ac_{U^\perp}^\perp=I\cap\Sym U^\perp$.  So
$I=(I\cap\Sym U)\Sym E+(I\cap\Sym U^\perp)\Sym E$, and
$B\cong\Sym U/(I\cap\Sym U)\otimes\Sym U^\perp/(I\cap\Sym U^\perp)
=B[U]\otimes B[U^\perp]$.

\emph{Step 5: removing the linear relations.}  The degree-one part of~(a) gives
$L=(L\cap U_i)\oplus(L\cap U_i^\perp)$, so $\Pi_{U_i}$ maps $L$ into $L$ and
commutes with $\Pi_L$.  Hence $E'$ is invariant under every $\Pi_{U_i}$; let $Q_i$
be the restriction of $\Pi_{U_i}$ to $E'$, the orthogonal projection of $E'$
onto $U_i'=U_i\cap E'$, with complement $U_i''=U_i^\perp\cap E'$ in $E'$.  Let
$\varphi\colon\Sym E\to\Sym E'$ be the homomorphism that is the identity on
$E'$ and zero on $L$.  Since $L\subseteq I$, $f-\varphi(f)\in I$ for every
$f$, so $I'=\varphi(I)=I\cap\Sym E'$, $B\cong\Sym E'/I'$, and $I'_1=0$.
Since $U_i=(U_i\cap L)\oplus U_i'$ and $U_i^\perp=(U_i^\perp\cap L)\oplus
U_i''$, applying $\varphi$ to~(a) gives
\begin{equation}
  I'=(I'\cap\Sym U_i')\Sym E'+(I'\cap\Sym U_i'')\Sym E'\qquad\text{for every }i.
  \label{eq:split}
\end{equation}

\emph{Step 6: minimal generators split.}  For $d\ge1$ let $R_d$ be the
orthogonal complement of $E'\cdot I'_{d-1}$ in $I'_d$, and $R=\bigoplus_dR_d$.
Then $I'_d=R_d\oplus E'I'_{d-1}$, so $R$ generates $I'$, and $R_1=I'_1=0$.
Fix $i$.  Under the orthogonal decomposition $\Sym^dE'=\bigoplus_{a+b=d}
\Sym^aU_i'\otimes\Sym^bU_i''$, \eqref{eq:split} shows that $I'_d$ is the sum
of its pieces of bidegree $(a,b)$, and that for $a,b\ge1$ the piece of bidegree
$(a,b)$ lies in $E'I'_{d-1}$: for instance
$(I'\cap\Sym U_i')_a\otimes\Sym^bU_i''=U_i''\cdot\bigl((I'\cap\Sym U_i')_a
\otimes\Sym^{b-1}U_i''\bigr)$.  Since $E'I'_{d-1}$ is also a sum of
bihomogeneous pieces and pieces of different bidegree are orthogonal, $R_d$
is the sum of its pieces of bidegree $(d,0)$ and $(0,d)$:
\begin{equation}
  R_d=\bigl(R_d\cap\Sym^dU_i'\bigr)\oplus\bigl(R_d\cap\Sym^dU_i''\bigr).
  \label{eq:Rsplit}
\end{equation}

\emph{Step 7: part (b).}  For $d\ge1$ and $0\ne f\in\Sym^dE'$ let
$\supp(f)$ be the smallest subspace $S\subseteq E'$ with $f\in\Sym^dS$, and put
$\supp(0)=0$.  It is spanned by the derivatives $a_{v_1}\cdots a_{v_{d-1}}f$,
$v_k\in E'$: these lie in $\supp(f)$; and if $y\in E'$ is orthogonal to all of
them, then every derivative of order $d-1$ of $a_yf$ vanishes, so $a_yf=0$, and
$f$ does not involve the variable $y$.  Let $d\ge2$ and $f=f'+f''$ with
$f'\in\Sym^dU_i'$ and $f''\in\Sym^dU_i''$.  Then $\supp(f)=\supp(f')\oplus
\supp(f'')$: for $v_k\in U_i'$, $a_{v_1}\cdots a_{v_{d-1}}f''=0$ because
$d-1\ge1$, so these derivatives of $f$ are the derivatives of $f'$, which span
$\supp(f')$; similarly for $f''$.  By~\eqref{eq:Rsplit}, applied at every
$j$, $\supp(f)$ is therefore invariant under every $Q_j$ for every nonzero
$f\in R_d$, $d\ge2$ (recall $R_1=0$).

The spaces $\supp(f)$, $0\ne f\in R_d$, $d\ge2$, span $E'$: otherwise they lie
in a proper subspace $S$, so $I'\subseteq S\cdot\Sym E'$ and $B\cong\Sym E'/I'$
maps onto $\Sym(E'/S)$, which is infinite-dimensional.  Fix $i$ and let $S_i^+$
and $S_i^-$ be the sums of the $\supp(f)$ over the nonzero homogeneous
$f\in R\cap\Sym U_i'$ and $f\in R\cap\Sym U_i''$.  By~\eqref{eq:Rsplit}, every
nonzero $f\in R_d$ is $f'+f''$ with such $f'$ and $f''$ (or zero), and
$\supp(f)\subseteq\supp(f')+\supp(f'')$, so $E'=S_i^++S_i^-$ with
$S_i^+\subseteq U_i'$ and $S_i^-\subseteq U_i''$.  As $E'=U_i'\oplus U_i''$,
$S_i^+=U_i'$.  So $U_i'$ is a sum of subspaces invariant under every $Q_j$;
hence $Q_j(U_i')\subseteq U_i'$, and since $Q_j$ is self-adjoint, $Q_j$
commutes with $Q_i$.

\emph{Step 8: part (c).}  Let $C_\sigma$ be the cells of $Q_1,\dots,Q_m$, so
that $E'=\bigoplus_\sigma C_\sigma$ orthogonally and
$U_i'=\bigoplus_{\sigma_i=1}C_\sigma$.  Then $\Sym^dE'$ is the orthogonal sum of
the pieces $\bigotimes_\sigma\Sym^{\gamma_\sigma}C_\sigma$, $|\gamma|=d$, and
$\Sym^dU_i'$, $\Sym^dU_i''$ are the sums of the pieces with $\gamma$ supported
on $\{\sigma_i=1\}$, respectively $\{\sigma_i=0\}$.  By~\eqref{eq:Rsplit} for
all $i$, $R_d$ lies in the sum of the pieces whose support has a constant
value of $\sigma_i$ for every $i$, that is, in $\bigoplus_\sigma\Sym^dC_\sigma$,
and $R_d$ is invariant under the orthogonal projections onto
$\Sym^dU_i'$ and $\Sym^dU_i''$, whose products give the projections onto the
$\Sym^dC_\sigma$.  So $R_d=\bigoplus_\sigma(R_d\cap\Sym^dC_\sigma)$, hence
$I'=\sum_\sigma(I'\cap\Sym C_\sigma)\Sym E'$, and since $f-\varphi(f)\in L\Sym
E$ and $I'\cap\Sym C_\sigma=I\cap\Sym C_\sigma$,
$I=L\Sym E+\sum_\sigma(I\cap\Sym C_\sigma)\Sym E$.  It follows that
$B\cong\Sym E'/I'\cong\bigotimes_\sigma B[C_\sigma]$.

\emph{Step 9: the converse.}  Assume (b) and (c), and put
$B_\sigma=B[C_\sigma]=\Sym C_\sigma/(I\cap\Sym C_\sigma)$.  By (c),
$B\cong\bigotimes_\sigma B_\sigma$, so each $B_\sigma$ is nonzero and
$P_B=\prod_\sigma P_{B_\sigma}$.  By (b), $U_i=(U_i\cap L)\oplus U_i'$ with
$U_i'=\bigoplus_{\sigma_i=1}C_\sigma$, and $U_i\cap L$ maps to zero in $B$, so
$B[U_i]\cong\bigotimes_{\sigma_i=1}B_\sigma$ and
$\prod_iP_{B[U_i]}^{c_i}=\prod_\sigma P_{B_\sigma}^{w_\sigma}$ with
$w_\sigma=\sum_{i:\sigma_i=1}c_i$.  If $C_\sigma\ne0$ and $v\in C_\sigma$ is a
unit vector, then $1=\sum_ic_i\ip{\Pi_{U_i}v}v=w_\sigma$; if $C_\sigma=0$ then
$P_{B_\sigma}=1$.  So $P_B(z)=\prod_iP_{B[U_i]}(z)^{c_i}$ for every $z>0$.

\emph{Step 10.}  If $L=0$ and two of the $\Pi_{U_i}$ do not commute, (b) fails,
so equality holds for no $z>0$, and \Cref{prop:balanced} gives the strict
inequality.
\end{proof}

\subsection{Near equality}
At $z=1$ the proof of \Cref{prop:balanced} also measures how far the partial
traces are from being uniform.

\begin{proposition}\label{prop:near}
In the situation of \Cref{prop:balanced}, let
$\mathfrak g=\sum_ic_i\log\dim B[U_i]-\log\dim B$, let $\tau=\Pi_\Ac/\dim\Ac$
be the maximally mixed state of the inverse system, $\tau_i$ its partial
trace to $U_i$, and $\omega_i=\Pi_{\Ac_{U_i}}/\dim\Ac_{U_i}$ the maximally
mixed state of the inverse system of $B[U_i]$, which is also the maximally
mixed state of the range of $\tau_i$ (\Cref{lem:support}).
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sum_ic_i\,\|\tau_i-\omega_i\|_1^2\le2\mathfrak g$.
\item Let $d\ge1$ with $B_j=0$ for $j>d$.  For each $i$ and each unit vector
$u\in U_i$, with $\mathfrak b$ as in Step~2 of the proof of
\Cref{thm:equality} for $U=U_i$ and $\Pi=\Pi_\Ac$,
\[
  \frac{\|(\one-\Pi)\mathfrak b^*\Pi\|_\HS^2}{\dim\Ac}\;\le\;
  d\,\|\tau_i-\omega_i\|_1 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) At $z=1$, \eqref{eq:chain1}--\eqref{eq:chain3} and $\dim\Ac_{U_i}=\dim
B[U_i]$ give
\[
  \mathfrak g=\Bigl(\sum_ic_iS(\tau_i)-S(\tau)\Bigr)
  +\sum_ic_i\bigl(\log\dim\Ac_{U_i}-S(\tau_i)\bigr).
\]
The first bracket is nonnegative by
\Cref{lem:entropy}.  Since $\tau_i$ is a state of $\Ac_{U_i}$
(\Cref{lem:support}), $\log\dim\Ac_{U_i}-S(\tau_i)$ is the relative entropy
of $\tau_i$ with respect to $\omega_i$, which is at least
$\frac12\|\tau_i-\omega_i\|_1^2$ by the quantum Pinsker
inequality~\cite[Theorem~3.1, p.~104]{HOT}.  Here the two states commute, and
the bound is also the classical one: $\omega_i$ is a multiple of the identity
on $\Ac_{U_i}$, which contains the range of $\tau_i$, and in an orthonormal
eigenbasis of $\tau_i$ on $\Ac_{U_i}$, with eigenvalues
$\lambda_1,\dots,\lambda_n$ ($n=\dim\Ac_{U_i}$), one has
$\log n-S(\tau_i)=\sum_k\lambda_k\log(n\lambda_k)$ and
$\|\tau_i-\omega_i\|_1=\sum_k|\lambda_k-1/n|$, so the bound is Pinsker's
inequality~\cite[eq.~(1)]{SasonVerdu} for the probability vector $\lambda$ and
the uniform vector.

(b) The computation~\eqref{eq:shift1} used only the form of $\rho_z$, so at
$z=1$ it gives $\Tr(\tau\mathfrak b^*\mathfrak b)=\Tr(\tau\mathfrak
b\Pi\mathfrak b^*)$.  With $C=bb^*-b^*b\in\End(\Ac_{U_i})$ we get
\[
  \frac{\|(\one-\Pi)\mathfrak b^*\Pi\|_\HS^2}{\dim\Ac}
  =\Tr\bigl(\tau\mathfrak b(\one-\Pi)\mathfrak b^*\bigr)
  =\Tr(\tau_ibb^*)-\Tr(\tau_ib^*b)=\Tr(\tau_iC)=\Tr\bigl((\tau_i-\omega_i)C\bigr),
\]
because $\Tr(\omega_iC)=(\Tr bb^*-\Tr b^*b)/\dim\Ac_{U_i}=0$.  Let
$\Pi'=\Pi_{\Ac_{U_i}}$.  Then $b^*b=\Pi'm_ua_u\Pi'$ and $bb^*=\Pi'a_u\Pi'm_u\Pi'$,
and $a_um_u-m_ua_u=\ip uu=1$, so $C=\Pi'-\Pi'a_u(\one-\Pi')m_u\Pi'$.  Hence
$C\le\Pi'$, and since $a_u(\one-\Pi')m_u\le a_um_u=m_ua_u+1$ and $m_ua_u\le
N\le d$ on $\Ac_{U_i}$, $C\ge-d\,\Pi'$.  So $\|C\|\le d$, and
$|\Tr((\tau_i-\omega_i)C)|\le d\|\tau_i-\omega_i\|_1$.
\end{proof}

\subsection{Positive characteristic}

\begin{example}\label{ex:charp}
Let $p$ be a prime, $k$ a field of characteristic $p$, $E=kx\oplus ky$,
$B=k[x,y]/(x^p,y^p)$, and $U_1=kx$, $U_2=ky$, $U_3=k(x+y)$ with
$c_1=c_2=c_3=\tfrac23$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The subspace condition holds, over $k$ and over $\kb$: for $K=0$ it
reads $2\le\tfrac23\cdot3$; for a line $K$, at least two of the $U_i$ differ
from $K$, so the right side is at least $\tfrac43\ge1$; for $K=E$ it is
trivial.
\item $B$ has no linear relations, and the monomials $x^ay^b$, $0\le a,b<p$,
form a basis, so $P_B(z)=[p]_z^2$ with $[p]_z=1+z+\dots+z^{p-1}$.
\item Each $B[U_i]$ is isomorphic to $k[t]/(t^p)$.  For $U_1$ and $U_2$ this is
clear.  For $U_3$, $(x+y)^p=x^p+y^p=0$ in $B$, while
$(x+y)^{p-1}=\sum_{a=0}^{p-1}\binom{p-1}{a}x^ay^{p-1-a}\ne0$ because
$\binom{p-1}{a}\equiv(-1)^a\pmod p$; the kernel of $k[t]\to B$, $t\mapsto
x+y$, is a homogeneous ideal, hence equal to $(t^p)$.
\item Therefore $\prod_iP_{B[U_i]}(z)^{2/3}=([p]_z^3)^{2/3}=P_B(z)$ for every
$z>0$.
\item No direct sum decomposition $E=\bigoplus_sC_s$ has each $U_i$ equal to a
sum of the $C_s$: the sums of the summands of a decomposition of $E$ into
nonzero subspaces include at most two lines.  On the other hand $B$ is a
tensor product along every decomposition $E=k\ell\oplus k\ell'$ into two
lines, since $(\ell^p,\ell'^p)=(x^p,y^p)$ for every basis $\ell,\ell'$ of $E$
(if $\ell=ax+by$ and $\ell'=a'x+b'y$, then $\ell^p=a^px^p+b^py^p$,
$\ell'^p=a'^px^p+b'^py^p$ and $a^pb'^p-b^pa'^p=(ab'-ba')^p\ne0$).  So it is
the analogue of the cell conclusion~(c) of \Cref{thm:equality} that fails.
\end{enumerate}
Over $\C$, for the Hermitian inner product on $\C x\oplus\C y$ with
$\|x\|=\|y\|=1$ and $\ip xy=-\tfrac12$, the vectors $x$, $y$ and $-(x+y)$ are
unit vectors with pairwise inner products $-\tfrac12$, spanning a real form
isometric to $\R^2$, so $\tfrac23(\Pi_{\C x}+\Pi_{\C y}+\Pi_{\C(x+y)})=\one$ and
the three projections do not commute; by \Cref{thm:equality} the inequality
is strict for every algebra without linear relations.  Directly: for the same
algebra over a field of characteristic zero, $(x+y)^{2p-2}$ has the nonzero
coefficient $\binom{2p-2}{p-1}$ at $x^{p-1}y^{p-1}$ and $(x+y)^{2p-1}=0$, so
$B[U_3]\cong k[t]/(t^{2p-1})$, and
$\prod_iP_{B[U_i]}(z)^{2/3}=\bigl([p]_z^4[2p-1]_z^2\bigr)^{1/3}>[p]_z^2=P_B(z)$
for every $z>0$, since $[2p-1]_z>[p]_z$.
\end{example}

The cases of equality over an algebraically closed field of characteristic
$p$ are described in \Cref{sec:charp-equality}; Example~D is the simplest
instance of \Cref{cor:simple}.

\section{Several generators}
\label{sec:modules}

\subsection{The Harder--Narasimhan filtration of the generators}
Let $k$ be a field, $E$ a finite-dimensional $k$-vector space and $M$ a
finite-dimensional graded $\Sym E$-module generated by its degree-zero part
$T=M_0$, with $b=\dim T\ge1$.  Fix $z>0$, and for subspaces $A\subseteq T$ and
$U\subseteq E$ let $(\Sym U)A$ be the $\Sym U$-submodule of $M$ generated by
$A$, and
\[
  r(A)=\sum_{j\ge0}z^j\dim\bigl((\Sym E)A\bigr)_j,\qquad
  r_U(A)=\sum_{j\ge0}z^j\dim\bigl((\Sym U)A\bigr)_j,\qquad r_i=r_{U_i}.
\]
Since $M$ is generated in degree zero, $((\Sym U)A)_0=A$, so
$r_U(A)\ge\dim A$.  We say that the generators of $M$ are \emph{balanced at
$z$} if $r(A)\ge(\dim A/b)\,r(T)$ for every subspace $A\subseteq T$.

\begin{lemma}\label{lem:HN}
In this situation:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $r$ is increasing and submodular on the subspaces of $T$, with $r(0)=0$.
\item There is a unique filtration $0=T_0\subsetneq T_1\subsetneq\dots
\subsetneq T_\kappa=T$ such that for each $l$ the space $T_l$ is the largest
subspace $A$ with $T_{l-1}\subsetneq A\subseteq T$ minimizing
$(r(A)-r(T_{l-1}))/\dim(A/T_{l-1})$.  With $b_l$, $q_l$ and $q_{il}$ as in the
introduction, $q_1<q_2<\dots<q_\kappa$.
\item For each $l$ the module $M_l=(\Sym E)T_l/(\Sym E)T_{l-1}$ is generated
in degree zero by $T_l/T_{l-1}$, its function $r$ is
$A/T_{l-1}\mapsto r(A)-r(T_{l-1})$, its generators are balanced at $z$, its
value of $r$ on all generators is $b_lq_l$, and its value of $r_{U_i}$ on all
generators is at most $b_lq_{il}$.
\end{enumerate}
\end{lemma}

We call the filtration of~(b) the \emph{Harder--Narasimhan filtration} of
$T$; the generators are balanced at $z$ exactly when $\kappa=1$.

\begin{proof}
(a) For subspaces $A,A'$ of $T$, $(\Sym E)(A+A')=(\Sym E)A+(\Sym E)A'$ and
$(\Sym E)(A\cap A')\subseteq(\Sym E)A\cap(\Sym E)A'$, degree by degree; since
$z^j>0$ this gives $r(A+A')+r(A\cap A')\le r(A)+r(A')$.  Monotonicity is clear.

(b) Let $q$ be the minimum of $r(A)/\dim A$ over nonzero $A$; it exists because
$r$ takes finitely many values.  If $A,A'$ attain it, then
$r(A+A')\le r(A)+r(A')-r(A\cap A')\le q\dim A+q\dim A'-q\dim(A\cap A')=q\dim(A+A')$,
using $r(A\cap A')\ge q\dim(A\cap A')$ (also when $A\cap A'=0$); so $A+A'$
attains it, and the minimizers have a largest element $T_1$.  Since $M$ is
generated in degree zero, $((\Sym E)T_1)_0=T_1$, so $M/(\Sym E)T_1$ is
generated in degree zero by $T/T_1$, and its function $r$ is
$A/T_1\mapsto r(A)-r(T_1)$, again increasing and submodular.  Repeating gives
the filtration.  If $q_{l+1}\le q_l$, then $T_{l+1}$ would have ratio at most
$q_l$ over $T_{l-1}$, contradicting the maximality of $T_l$.

(c) The first two assertions are as in~(b).  For $T_{l-1}\subseteq A\subseteq
T_l$, the choice of $T_l$ gives $r(A)-r(T_{l-1})\ge q_l\dim(A/T_{l-1})$, which
is the balance condition for $M_l$, whose value on all generators is
$r(T_l)-r(T_{l-1})=b_lq_l$.  The $\Sym U_i$-submodule of $M_l$ generated by
$T_l/T_{l-1}$ is $\bigl((\Sym U_i)T_l+(\Sym E)T_{l-1}\bigr)/(\Sym E)T_{l-1}
\cong(\Sym U_i)T_l/\bigl((\Sym U_i)T_l\cap(\Sym E)T_{l-1}\bigr)$; the
denominator contains $(\Sym U_i)T_{l-1}$, so in each degree its dimension is at
most that of $(\Sym U_i)T_l/(\Sym U_i)T_{l-1}$, and its value is at most
$r_i(T_l)-r_i(T_{l-1})=b_lq_{il}$.
\end{proof}

\begin{theorem}\label{thm:modules}
Let $k$ be a field of characteristic zero, $E\ne0$ a finite-dimensional
$k$-vector space, and $U_1,\dots,U_m\subseteq E$ and $c_1,\dots,c_m\ge0$
satisfying~\eqref{eq:BL}; put $s=\sum_ic_i$.  Let $M$ be a finite-dimensional
graded $\Sym E$-module generated by $T=M_0$, $b=\dim T\ge1$, and $z>0$, with
$r$, $r_i$ and the Harder--Narasimhan filtration as above.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the generators are balanced at $z$, then
$r(T)/b\le\prod_i\bigl(r_i(T)/b\bigr)^{c_i}$.
\item In general $q_l\le\prod_iq_{il}^{c_i}$ for every $l$, and
$\bigl(\sum_lb_l\,q_l^{1/s}\bigr)^s\le\prod_ir_i(T)^{c_i}$; equivalently
$\log r(T)+(s-1)H_{1/s}(\lambda)\le\sum_ic_i\log r_i(T)$, with $\lambda$ and
$H_\alpha$ as in Theorem~F.
\item In particular $r(T)\le\prod_ir_i(T)^{c_i}$.
\end{enumerate}
\end{theorem}

Testing~\eqref{eq:BL} on a hyperplane $K$ gives $1\le\sum_ic_i\dim((U_i+K)/K)\le s$,
so $s\ge1$.  For $b=1$ the module is $\Sym E\otimes T/\mathcal N\cong\Sym E/I$
for a homogeneous ideal $I$, $r(T)=P_B(z)$ and $r_i(T)=P_{B[U_i]}(z)$, and~(a)
is \Cref{thm:main}(a) at the given $z$.

\subsection{The conditional chain}
Let $k=\C$, let $E$ carry a Hermitian inner product and $T$ an inner product,
and write $M=(\Sym E\otimes T)/\mathcal N$ with $\mathcal N$ a graded
submodule; since $M$ is generated by $M_0=T$, $\mathcal N_0=0$.  Let
$\Ac=\mathcal N^\perp$ be the inverse system of \Cref{lem:inverse}, $D$ the
top degree of $M$, and
\[
  \rho=\frac{z^N\Pi_\Ac}{r(T)},\qquad \sigma=\rho_R=\Tr_{\Sym E}\rho ,
\]
a state of $\Sym_{\le D}E\otimes T$ and its marginal on the memory $R=T$; by
\Cref{lem:inverse}(a), $\Tr(z^N\Pi_\Ac)=\sum_jz^j\dim M_j=r(T)$.

\begin{lemma}\label{lem:condchain}
If $U_1,\dots,U_m\subseteq E$ and $c_1,\dots,c_m\ge0$ satisfy
$\sum_ic_i\Pi_{U_i}=\one_E$ and $s=\sum_ic_i$, then
\[
  \log r(T)\;\le\;\sum_{i=1}^mc_i\log r_i(T)-(s-1)\,S(\sigma).
\]
\end{lemma}

\begin{proof}
As in \Cref{prop:balanced}, $\log r(T)=S(\rho)+(\log z)\Tr(\rho N)$, and
\[
  \Tr(\rho N)=\sum_ic_i\Tr(\rho N_{U_i})=\sum_ic_i\Tr(\rho_{U_iR}N).
\]
\Cref{lem:entropy} with $V=E$ and the memory $R=T$ gives
$S(\rho)-S(\sigma)\le\sum_ic_i\bigl(S(\rho_{U_iR})-S(\sigma)\bigr)$, that is,
$S(\rho)\le\sum_ic_iS(\rho_{U_iR})-(s-1)S(\sigma)$.  By \Cref{lem:support},
$\rho_{U_iR}$ is a state of $\Ac_{U_i}\subseteq\Sym U_i\otimes T$, which is
graded with $\Tr_{\Ac_{U_i}}(z^N)=r_i(T)$ by \Cref{lem:inverse}(c); so
\Cref{lem:gibbs} gives
$S(\rho_{U_iR})+(\log z)\Tr(\rho_{U_iR}N)\le\log r_i(T)$.  Multiply by
$c_i\ge0$ and add.
\end{proof}

\begin{lemma}[duality]\label{lem:duality}
For every subspace $A\subseteq T$ and every $j$,
$\rk\bigl((\one\otimes\Pi_A)|_{\Ac_j}\bigr)=\dim\bigl((\Sym E)A\bigr)_j$; hence
$\sum_jz^j\rk\bigl((\one\otimes\Pi_A)|_{\Ac_j}\bigr)=r(A)$.
\end{lemma}

\begin{proof}
The kernel of $\one\otimes\Pi_A$ on $\Ac_j$ is $\Ac_j\cap(\Sym^jE\otimes
A^\perp)=\mathcal N_j^\perp\cap(\Sym^jE\otimes A)^\perp=(\mathcal N_j+\Sym^jE\otimes
A)^\perp$.  So the rank is $\dim\Ac_j-\dim(\Sym^jE\otimes T)+\dim(\mathcal
N_j+\Sym^jE\otimes A)=\dim(\mathcal N_j+\Sym^jE\otimes A)-\dim\mathcal N_j$,
the dimension of the image of $\Sym^jE\otimes A$ in $M_j$.
\end{proof}

\subsection{Balancing the memory}
For $h\in GL(T)$ the automorphism $\one\otimes(h^*)^{-1}$ of $\Sym E\otimes T$
carries $\mathcal N$ to a graded submodule $\mathcal N^h$, and induces a graded
isomorphism of $M$ onto $M^h=(\Sym E\otimes T)/\mathcal N^h$ that maps a
subspace $A\subseteq T$ of generators to $(h^*)^{-1}A$.  So $M^h$ has the same
values of $r$, of every $r_U$ and of the balance condition, and its inverse
system is $(\one\otimes h)\Ac$, since
$\ip{(\one\otimes(h^*)^{-1})g}{(\one\otimes h)f}=\ip gf$.  Write $\sigma_h$ for
the memory marginal of $z^N\Pi_{(\one\otimes h)\Ac}/r(T)$.

\begin{lemma}\label{lem:memory}
If the generators of $M$ are balanced at $z$, then for every $\eps>0$ there is
$h\in GL(T)$ with $\|\sigma_h-\one/b\|_\HS<\eps$.
\end{lemma}

This is an instance of operator scaling~\cite{Gurvits,GGOW}, the balance
condition being the rank condition there; we give a proof parallel to that of
\Cref{lem:balance}.

\begin{proof}
Let $m_j=\dim\Ac_j$, choose isometries $Y_j\colon\C^{m_j}\to\Sym^jE\otimes T$
with range $\Ac_j$, and for positive definite $H$ on $T$ put
\[
  \Phi(H)=\sum_{j=0}^Dz^j\log\det\bigl(Y_j^*(\one\otimes H)Y_j\bigr)
  -\frac{r(T)}b\log\det H .
\]

\emph{$\Phi$ is bounded below.}  Suppose $\Phi(H_l)\to-\infty$.  Write
$H_l=Q_l\,\mathrm{diag}(e^{x_{l,1}},\dots,e^{x_{l,b}})\,Q_l^*$ with $Q_l$
unitary and $x_{l,1}\ge\dots\ge x_{l,b}$, pass to a subsequence with $Q_l\to Q$,
and let $L_t$ be the span of the first $t$ columns of $Q$.  Fix an orthonormal
basis of $\Sym^jE$; the rows of $(\one\otimes Q^*)Y_j$ are indexed by pairs
(basis vector, memory index $t$).  Choose rows greedily, in increasing order of
$t$: a row is chosen if it is not in the span of the rows chosen before it.
The chosen set $S_j$ has a nonzero minor, and the number of chosen rows with
memory index at most $t$ is the rank of the rows with memory index at most
$t$, which is $\rk\bigl((\one\otimes\Pi_{L_t})|_{\Ac_j}\bigr)$.  By the
Cauchy--Binet formula $\det(Y_j^*(\one\otimes H_l)Y_j)$ is the sum over
$m_j$-sets $S$ of rows of $|\det((\one\otimes Q_l^*)Y_j)_S|^2$ times
$e^{x_{l,t}}$ for each chosen row of memory index $t$; so for large $l$ it is
at least $\kappa_j\exp\bigl(\sum_tx_{l,t}n_{j,t}\bigr)$, where
$\kappa_j=\tfrac12|\det((\one\otimes Q^*)Y_j)_{S_j}|^2>0$ and $n_{j,t}$ is the
number of rows of $S_j$ with memory index $t$.  By \Cref{lem:duality},
$\sum_jz^jn_{j,t}=r(L_t)-r(L_{t-1})$.  Summation by parts gives, with
$x_t=x_{l,t}$,
\[
  \Phi(H_l)\ge\sum_jz^j\log\kappa_j+\sum_{t=1}^{b-1}(x_t-x_{t+1})
  \Bigl(r(L_t)-\frac tb\,r(T)\Bigr)+x_b\bigl(r(T)-r(T)\bigr),
\]
and each bracket is nonnegative by the balance condition.  This contradicts
$\Phi(H_l)\to-\infty$.

\emph{The gradient.}  For $h\in GL(T)$ and Hermitian $X$ put
$\varphi(t)=\Phi(h^*e^{tX}h)$.  With $M_j=(\one\otimes h)Y_j$,
$\frac{d}{dt}\log\det(M_j^*(\one\otimes e^{tX})M_j)|_{t=0}=
\Tr\bigl(\Pi_{(\one\otimes h)\Ac_j}(\one\otimes X)\bigr)$, and
$\sum_jz^j\Pi_{(\one\otimes h)\Ac_j}=z^N\Pi_{(\one\otimes h)\Ac}$, so
$\varphi'(0)=r(T)\Tr\bigl((\sigma_h-\one/b)X\bigr)$.  As in \Cref{lem:balance},
each $\log\det(M_j^*(\one\otimes e^{tX})M_j)$ is the logarithm of a positive
combination of exponentials $e^{t\lambda}$ with $|\lambda|\le m_j\|X\|$, and the
last term of $\Phi$ is affine in $t$; so $0\le\varphi''\le C\|X\|^2$ with
$C=\sum_jz^jm_j^2>0$.

\emph{Descent.}  Suppose $\|\sigma_h-\one/b\|_\HS\ge\eps$ for every $h$.  Given
$h$, take $X=-(\sigma_h-\one/b)/\|\sigma_h-\one/b\|_\HS$, so $\|X\|\le1$ and
$\varphi'(0)\le-r(T)\eps$.  For $s'=r(T)\eps/C$,
$\Phi\bigl((e^{s'X/2}h)^*(e^{s'X/2}h)\bigr)=\varphi(s')\le\Phi(h^*h)-
(r(T)\eps)^2/(2C)$.  Iterating from $h=\one$ makes $\Phi$ unbounded below, a
contradiction.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:modules}}{the theorem for modules}}
(a) \emph{Reductions.}  Present $M$ as $(\Sym E\otimes T)/\mathcal N$.  Choose
bases of $E$ and $T$, finitely many homogeneous generators of $\mathcal N$
and a basis of each $U_i$, and let $k_0\subseteq k$ be the subfield generated
by their coordinates; it embeds in $\C$.  The dimensions of the graded pieces
of $(\Sym U)A$, for subspaces $U$ and $A$ defined over $k_0$, do not change
under extension of scalars from $k_0$ to $k$ or to $\C$.  As in
\Cref{lem:field}(c), \eqref{eq:BL} transfers from $k$ to $\C$.  The balance
condition transfers in the same way.  It passes from $k$ to $k_0$, since
$r(A_0\otimes k)$ equals $r(A_0)$ computed over $k_0$.  It passes from $k_0$ to
its algebraic closure $\bar k_0$ in $\C$: the function
$f(A)=r(A)-(\dim A/b)\,r(T)$ on subspaces of $T\otimes\bar k_0$ is submodular
by \Cref{lem:HN}(a) and takes finitely many values, so if its minimum is
negative its minimizers are closed under sum and intersection and have a
largest element; this is fixed by $\Gal(\bar k_0/k_0)$, hence, as in the proof
of \Cref{lem:field}(a), of the form $A_0\otimes\bar k_0$ with $A_0$ defined over
$k_0$, and $f(A_0)<0$ contradicts balance over $k_0$.  It passes from
$\bar k_0$ to $\C$: $M_j=0$ for $j>D$, say, and whether $A\subseteq T\otimes\C$
violates balance depends only on $\dim A$ and the ranks of the multiplication
maps $\Sym^jE\otimes A\to M_j$, $j\le D$; the subspaces with prescribed values
of these numbers are cut out, chart by chart, as in the proof of
\Cref{lem:field}(c), which then gives a violating subspace over $\bar k_0$.
So we may assume $k=\C$.

Next, the weights.  The inequality in~(a) reads
$\log(r(T)/b)\le\sum_ic_i\ell_i$ with $\ell_i=\log(r_i(T)/b)\ge0$, the balance
condition does not involve the weights, and the argument of \Cref{lem:real}
reduces~(a) to rational weights $c_i=m_i/M$.  Let $W_1,\dots,W_\nu$ be the list
in which each $U_i$ appears $m_i$ times, each with weight $1/M$, so that
$\sum_j1/M=s$.  \Cref{lem:excess} gives $W_j'\subseteq W_j$ with
$\sum_j\frac1M\dim W_j'=n=\dim E$ satisfying~\eqref{eq:BL} with weights
$\frac1M$; since $(\Sym W_j')T\subseteq(\Sym W_j)T$,
$r_{W_j'}(T)\le r_{W_j}(T)$.

\emph{Balancing and the limit.}  Identify $E$ with $\C^n$.  By
\Cref{lem:balance} there are $g_l\in GL_n(\C)$ with
$\sum_j\frac1M\Pi_{g_lW_j'}\to\one$.  Let $M^{(l)}$ be $M$ with the action
twisted by $\Sym(g_l)$, that is, $(\Sym E\otimes T)/(\Sym(g_l)\otimes\one)\mathcal
N$; it has the same function $r$, and its function $r_{g_lW_j'}$ equals
$r_{W_j'}$, so its generators are balanced at $z$.  By \Cref{lem:memory}
there is $h_l\in GL(T)$ such that the module $M'^{(l)}=(M^{(l)})^{h_l}$, which
has the same functions $r$ and $r_{g_lW_j'}$ on all generators, has memory
marginal within $1/l$ of $\one/b$.  Let $\Ac^{(l)}$ be its inverse system.  The
pieces $\Ac^{(l)}_j$, $j\le D$, and the subspaces $g_lW_j'$ lie in compact
Grassmannians; pass to a subsequence along which they converge, to
$\Ac^\infty_j$ and $W_j^\infty$.  Invariance under every $a_v$ is a closed
condition, and $\Ac^{(l)}_0=T$; so
$\mathcal N^\infty=\bigoplus_{j\le D}(\Ac^\infty_j)^\perp\oplus
\bigoplus_{j>D}\Sym^jE\otimes T$ is a graded submodule with $\mathcal
N^\infty_0=0$, and $M^\infty=(\Sym E\otimes T)/\mathcal N^\infty$ is generated
by $T$ in degree zero, with inverse system $\Ac^\infty$ and the same graded
dimensions as $M$; in particular its value of $r$ on $T$ is $r(T)$.  Moreover
$\sum_j\frac1M\Pi_{W_j^\infty}=\one$, and the memory marginal of
$z^N\Pi_{\Ac^\infty}/r(T)$ is the limit of those of the $M'^{(l)}$, namely
$\one/b$.  By \Cref{lem:inverse}(c),
$\dim((\Sym U)T)_d=\rk\bigl((\Pi_{\Sym^dU}\otimes\one)|_{\Ac_d}\bigr)$, and
rank is lower semicontinuous, so the value $r^\infty_j(T)$ of
$r_{W_j^\infty}$ for $M^\infty$ satisfies $r^\infty_j(T)\le r_{W_j'}(T)$.

\emph{Conclusion.}  \Cref{lem:condchain} for $M^\infty$, the subspaces
$W_j^\infty$ and the weights $\frac1M$, whose sum is $s$, gives
$\log r(T)\le\sum_j\frac1M\log r^\infty_j(T)-(s-1)\log b$, that is,
\[
  \log\frac{r(T)}b\le\sum_j\frac1M\log\frac{r^\infty_j(T)}b
  \le\sum_j\frac1M\log\frac{r_{W_j'}(T)}b\le\sum_j\frac1M\log\frac{r_{W_j}(T)}b
  =\sum_ic_i\log\frac{r_i(T)}b .
\]

(b) By \Cref{lem:HN}(c) and~(a) applied to $M_l$,
$q_l\le\prod_i\bigl(r_{U_i}(M_l)/b_l\bigr)^{c_i}\le\prod_iq_{il}^{c_i}$, where
$r_{U_i}(M_l)$ is the value of $r_{U_i}$ for $M_l$ on all its generators, at
least $b_l$.  Since $s\ge1>0$, the exponents $c_i/s$ are nonnegative with sum
one, and H\"older's inequality for the measure with masses $b_l$ gives
\[
  \sum_lb_lq_l^{1/s}\le\sum_lb_l\prod_iq_{il}^{c_i/s}
  \le\prod_i\Bigl(\sum_lb_lq_{il}\Bigr)^{c_i/s}=\prod_ir_i(T)^{c_i/s},
\]
because $\sum_lb_lq_{il}=r_i(T)-r_i(T_0)=r_i(T)$.  Raising to the power $s$
gives the first form.  The vector $\lambda$ is a probability vector because
$\sum_lb_lq_l=r(T)$.  For $s>1$, with $\alpha=1/s$,
$(s-1)H_{1/s}(\lambda)=\frac{s-1}{1-1/s}\log\sum_lb_l\bigl(q_l/r(T)\bigr)^{1/s}
=s\log\sum_lb_lq_l^{1/s}-\log r(T)$, so the two forms are the same; for $s=1$
both read $r(T)\le\prod_ir_i(T)^{c_i}$.

(c) Since $s\ge1$, $y\mapsto y^s$ is superadditive on $[0,\infty)$, so
$\bigl(\sum_lb_lq_l^{1/s}\bigr)^s\ge\sum_lb_lq_l=r(T)$.
\qed

\subsection{Examples}

\begin{example}\label{ex:modules}
Let $k$ have characteristic zero, $a\ge2$, $E=kx\oplus ky$, and
$M=k[x,y]/(x^a,y^a)\,t_1\oplus k\,t_2$, with $x$ and $y$ acting by zero on
$t_2$; let $U_1=kx$, $U_2=ky$, $c_1=c_2=1$ and $z=1$.  Then $r(T)=a^2+1$ and
$r_1(T)=r_2(T)=a+1$, so $r(T)/b>\prod_i(r_i(T)/b)$ because
$2(a^2+1)-(a+1)^2=(a-1)^2>0$; the generators are not balanced, since
$r(kt_2)=1<(a^2+1)/2$.  For $u\in k$ the line $k(t_1+ut_2)$ generates a
submodule of dimension $a^2$, because $x^iy^j(t_1+ut_2)=x^iy^jt_1$ for
$(i,j)\ne(0,0)$.  So the Harder--Narasimhan filtration is $0\subsetneq
kt_2\subsetneq T$, with $q_1=1$, $q_2=a^2$, $q_{11}=q_{21}=1$ and
$q_{12}=q_{22}=a$, and both inequalities of \Cref{thm:modules}(b) are
equalities: $1\le1$, $a^2\le a\cdot a$, and $(1+a)^2=(a+1)^2$.
\end{example}

\begin{remark}\label{rem:zdep}
The balance condition depends on $z$.  Let $E=kx\oplus ky\oplus kw$ and
$M=k[x]/(x^3)\,t_1\oplus k[y,w]/(y,w)^2\,t_2$, with $y,w$ acting by zero on the
first summand and $x$ on the second.  At $z=1$, $r(kt_1)=r(kt_2)=3$, every
other line $k(t_1+ut_2)$ generates a submodule spanned by $t_1+ut_2$, $xt_1$,
$x^2t_1$, $yt_2$, $wt_2$, of dimension $5$, and $r(T)=6$; so the generators are
balanced.  At $z=2$, $r(kt_2)=5<\tfrac12r(T)=6$, and at $z=\tfrac12$,
$r(kt_1)=\tfrac74<\tfrac12r(T)=\tfrac{15}8$; there they are not balanced.
\end{remark}

\section{The inequality in characteristic \texorpdfstring{$p$}{p}}
\label{sec:frobenius}

\subsection{Truncated symmetric algebras}
Let $k$ be a field of characteristic $p>0$, $q=p^h$ with $h\ge1$, and for a
finite-dimensional $k$-vector space $V$ put
\[
  R(V)=\Sym V/(v^q:v\in V),\qquad R_a(V)=R(V^{\oplus a})\quad(a\ge1).
\]

\begin{lemma}\label{lem:frob}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every basis $x_1,\dots,x_n$ of $V$ the ideal $(v^q:v\in V)$ is
$(x_1^q,\dots,x_n^q)$, the Frobenius power $\mathfrak m^{[q]}$ of the
irrelevant ideal; so $R(V)=\bigotimes_jk[x_j]/(x_j^q)$ and
$P_{R(V)}(z)=[q]_z^{\dim V}$, where $[q]_z=1+z+\dots+z^{q-1}$.
\item $R(V\oplus V')=R(V)\otimes R(V')$; in particular
$R_a(V)=R(V)^{\otimes a}$ and $R_a(V)^{\otimes N}=R_{aN}(V)$.
\item For a subspace $U\subseteq V$, $R(U)\to R(V)$ is injective, and for every
complement $U'$ of $U$, $R(V)=R(U)\otimes R(U')$ is a free $R(U)$-module.
\item Every linear automorphism of $V$ induces a graded automorphism of
$R(V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $q$ is a power of the characteristic, $(\sum_ja_jx_j)^q=\sum_ja_j^qx_j^q$,
which gives~(a); (b) and~(c) follow by choosing bases adapted to the
decompositions, and~(d) because the ideal is preserved by $GL(V)$.
\end{proof}

The additivity of $v\mapsto v^q$ in~(a) is the only point at which the
characteristic enters this section and \Cref{sec:flags,sec:langton}.  For a subspace
$U\subseteq E$ we regard $R_a(U)$ as a subalgebra of $R_a(E)$.  For a graded
space $W$, a cost flag on $W\otimes R_a(U)$ is \emph{admissible} if each of its
subspaces is an $R_a(U)$-submodule, $R_a(U)$ acting on the second factor.  Its
\emph{extension} $\hat f$ to $W\otimes R_a(E)$ has the subspaces $R_a(E)F_j$ and
the same values; for a complement $U'$ of $U$ in $E$, $R_a(E)F_j=F_j\otimes
R_a(U')$ by \Cref{lem:frob}(c).  A configuration $(E;U_1,\dots,U_m;c_1,\dots,
c_m)$, with $c_i\ge0$, is \emph{exact} if
\begin{equation}
  \sum_ic_i\dim U_i=\dim E\quad\text{and}\quad
  \sum_ic_i\dim(U_i\cap K)\le\dim K\ \text{ for every subspace }K\subseteq E;
  \label{eq:exact}
\end{equation}
equivalently,~\eqref{eq:BL} holds and $\sum_ic_i\dim U_i=\dim E$.  A subspace
$K$ is \emph{tight} if equality holds for it in~\eqref{eq:exact}.

\begin{theorem}\label{thm:P2}
Let $k$ be algebraically closed of characteristic $p$ and
$(E;U_1,\dots,U_m;c_1,\dots,c_m)$ an exact configuration.  Let $a\ge1$, let
$W\ne0$ be a finite-dimensional graded space in nonnegative degrees, let
$\sigma$ be a state on $W\otimes R_a(E)$ balanced over $W$, and for each $i$
let $f_i$ be an admissible cost flag with finite values on $W\otimes R_a(U_i)$.
Then
\begin{equation}
  \Sf(\sigma)-\log|W|\;\le\;\sum_{i=1}^mc_i\Bigl\{\pair\sigma{\hat f_i}
  +\Phi_W(f_i)\Bigr\},
  \label{eq:P2}
\end{equation}
where $\Phi_W(f_i)$ eliminates the factor $R_a(U_i)$.
\end{theorem}

The flag of $\sigma$ need not consist of submodules.  Each braced term
in~\eqref{eq:P2} is unchanged when $f_i$ is shifted by a constant.  The proof
occupies \Cref{sec:compat,sec:trimming,sec:langton,sec:induction}; it is an
induction on $\dim E$ over tight subspaces.

\subsection{Compatibility of costs}
\label{sec:compat}

\begin{lemma}\label{lem:compat}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $C,D\subseteq E$ with $C\cap D=0$, let $f$ be an admissible cost
flag on $W\otimes R_a(C\oplus D)=X\otimes R_a(D)$, $X=W\otimes R_a(C)$, and let
$r(S)=Z(f|_{S\otimes R_a(D)})$ for $S\subseteq X$.  Then every member of the
principal flag of $r$ is an $R_a(C)$-submodule; so $G_X(f)$ is admissible.
\item Let $f$ be a cost flag on $X\otimes D'$, let $Y$ be a graded space, and
let $f\otimes Y$ be the cost flag on $X\otimes Y\otimes D'$ with subspaces
$F_j\otimes Y$.  Then the principal flag of $S\mapsto Z((f\otimes Y)|_{S\otimes
D'})$ on $X\otimes Y$ consists of the spaces $J_j\otimes Y$, with the same
densities, where $J_j$ is the principal flag for $f$; so
$G_{X\otimes Y}(f\otimes Y)=G_X(f)\otimes Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x$ be one of the degree-one generators of $R_a(C)$, acting on $X$.  For
$S\subseteq X$, multiplication by $x$ maps $S\otimes R_a(D)$ onto $xS\otimes
R_a(D)$, with kernel $(S\cap\ker x)\otimes R_a(D)$, raising degrees by one; it
carries the flag induced by $f$ on the quotient into the flag $f$ restricted to
$xS\otimes R_a(D)$, because each $F_j$ is a submodule.  Larger high-cost
spaces give a smaller partition function, since by~\eqref{eq:mass}
$Z(f|_T)=e^{-f_c}|T|-\sum_{j<c}(e^{-f_{j+1}}-e^{-f_j})|F_j\cap T|$.  Hence
$r(xS)\le z\bigl(r(S)-r(S\cap\ker x)\bigr)$.  If $S$ is the largest minimizer of
$r(S)/|S|$, with value $\gamma$, the right side is at most $\gamma|xS|$, since
$|xS|=z\,|S/(S\cap\ker x)|$; so $xS$ is zero or a minimizer, and $xS\subseteq
S$.  The contracted function on $X/J_1$ is the partition function of the cost
flag induced on the quotient by the submodule $J_1\otimes R_a(D)$, which is
again admissible, and the argument repeats.

(b) Let $S\subseteq X\otimes Y$, and slice it along a homogeneous basis
$(y_b)$ of $Y$: let $S_b\subseteq X$ be the space of coefficients at $y_b$ of
the elements of $S$ with no coordinates at $y_{b'}$, $b'<b$.  Then
$|S|=\sum_bz^{\deg y_b}|S_b|$, and by \Cref{lem:flags}(b) for the weighted
flag $e^{-f}\otimes1$, the value $r'(S)$ is at least
$\sum_bz^{\deg y_b}r(S_b)\ge\gamma_1|S|$, with equality for $S=J_1\otimes Y$.
If $S$ attains the minimal ratio $\gamma_1$, so does $S+J_1\otimes Y$; its
slices all contain $J_1$ and attain ratio $\gamma_1$, so they equal $J_1$, and
$|S+J_1\otimes Y|=|J_1\otimes Y|$.  Hence $J_1\otimes Y$ is the largest
minimizer.  The contracted problem on $(X/J_1)\otimes Y$ is of the same form,
for the cost flag induced on $(X/J_1)\otimes D'$, and the argument repeats.
\end{proof}

\begin{lemma}[approximate form]\label{lem:approx}
Suppose \eqref{eq:P2} holds for a given exact configuration, for all $a$, $W$,
balanced states and admissible costs.  Then for every state $\sigma$ on
$W\otimes R_a(E)$, every family of admissible costs with finite values and
every $0<\theta<1$,
\[
  \Sf(\sigma)-\log|W|\le\sum_ic_i\Bigl\{\pair\sigma{\hat f_i}
  +\Phi_{W,\theta}(f_i)+\theta^{-1}\Delta_W(\sigma)\Bigr\}.
\]
\end{lemma}

\begin{proof}
Let $\tau=\sigma_W$, with flag $J_j$, densities $\lambda_j$ and layers
$A_j$.  By \Cref{lem:split}(c) the layer states $\sigma_j$ on $A_j\otimes
R_a(E)$ are balanced over $A_j$.  The costs $f_{i,j}$ induced by $f_i$ on
$A_j\otimes R_a(U_i)$ are admissible, and the extension of $f_{i,j}$ is the cost
induced by $\hat f_i$ on $A_j\otimes R_a(E)$, because tensoring with the free
factor $R_a(U_i')$ commutes with intersections and quotients.  Apply the
hypothesis on each layer, multiply by $p_j$ and add; by
\Cref{lem:split}(c),(b) and \Cref{lem:costchain} (with $A=W$, $D=R_a(U_i)$),
\[
  \Sf(\sigma)-\Sf(\tau)\le\sum_ic_i\bigl\{\pair\sigma{\hat f_i}
  -\pair\tau{G_W(f_i)}\bigr\}.
\]
\Cref{lem:split}(d) bounds $-\pair\tau{G_W(f_i)}$ by
$\Phi_{W,\theta}(f_i)+\theta^{-1}\Delta_W(\sigma)$, and
$\Sf(\sigma)-\Sf(\tau)=\Sf(\sigma)-\log|W|+\Delta_W(\sigma)\ge\Sf(\sigma)-\log|W|$.
\end{proof}

\begin{lemma}[split configurations, with a defect]\label{lem:splitdefect}
Let $E=K\oplus L$, $U_i=C_i\oplus D_i$ with $C_i\subseteq K$ and $D_i\subseteq L$,
and suppose the configurations $(K;C_i;c_i)$ and $(L;D_i;c_i)$ are exact and
satisfy~\eqref{eq:P2} for all $a$, $W$, balanced states and admissible costs.
Let $X=R_a(K)$ and $Y=R_a(L)$, so that $R_a(E)=X\otimes Y$, let $\sigma$ be a
state on $W\otimes X\otimes Y$ and $\tau$ its marginal on $A=W\otimes X$.
Then for admissible costs $f_i$ with finite values and $0<\theta<1$,
\[
  \Sf(\sigma)-\log|W|\le\sum_ic_i\Bigl\{\pair\sigma{\hat f_i}
  +\Phi_{W,\theta}(f_i)+\theta^{-1}\Delta_W(\tau)\Bigr\}.
\]
\end{lemma}

\begin{proof}
Choose complements $K=C_i\oplus C_i'$.  Let $f_i'=f_i\otimes R_a(C_i')$ be the
extension of $f_i$ to $A\otimes R_a(D_i)$, and $g_i=G_{W\otimes R_a(C_i)}(f_i)$,
obtained by eliminating $R_a(D_i)$; by \Cref{lem:compat}(a) $g_i$ is admissible
for $R_a(C_i)$, and by \Cref{lem:compat}(b) $G_A(f_i')=\hat g_i$, the
extension of $g_i$ to $A$.  Let $J_j$, $A_j$, $p_j$ be the flag, layers and
masses of $\tau$; the layer states $\sigma_j$ on $A_j\otimes Y$ are balanced
over $A_j$ (\Cref{lem:split}(c)).  The costs induced by $f_i'$ on $A_j\otimes
R_a(D_i)$ are admissible for $R_a(D_i)$ (the $J_j$ need not be submodules, but
the flag of $f_i'$ consists of $R_a(D_i)$-submodules, and so do its
intersections with $J_j\otimes R_a(D_i)$ and their images in the quotient), and
their extensions to $A_j\otimes Y$ are the costs induced by $\hat f_i$.  Apply
\eqref{eq:P2} for $(L;D_i;c_i)$ on each layer, multiply by $p_j$ and add; by
\Cref{lem:split}(c),(b) and \Cref{lem:costchain} with $D=R_a(D_i)$,
\[
  \Sf(\sigma)-\Sf(\tau)\le\sum_ic_i\bigl\{\pair\sigma{\hat f_i}
  -\pair\tau{\hat g_i}\bigr\}.
\]
\Cref{lem:approx} for $(K;C_i;c_i)$, applied to $\tau$ and the costs $g_i$,
gives $\Sf(\tau)-\log|W|\le\sum_ic_i\{\pair\tau{\hat g_i}+\Phi_{W,\theta}(g_i)+
\theta^{-1}\Delta_W(\tau)\}$.  Adding, the terms $\pair\tau{\hat g_i}$ cancel,
and \Cref{lem:threeconseq}(c) gives $\Phi_{W,\theta}(g_i)\le\Phi_{W,\theta}(f_i)$.
\end{proof}

The defect $\Delta_W(\tau)$ of the intermediate marginal need not vanish when
$\sigma$ is balanced over $W$; it is removed by passing to tensor powers.

\subsection{Trimming tensor powers}
\label{sec:trimming}

Let $\sigma$ be a state on $W\otimes X\otimes Y$, balanced over $W$, with all
three spaces graded in nonnegative degrees.  For $N\ge1$ and a nonzero subspace
$S\subseteq W^{\otimes N}$ put $V_S=S\otimes X^{\otimes N}\otimes Y^{\otimes
N}$ and $a_S=m_{\sigma^{\otimes N}}(V_S)$.  By \Cref{lem:tensorbalance},
$\sigma^{\otimes N}$ is balanced over $W^{\otimes N}$, so $a_S\ge|S|/|W|^N>0$.
Let $\sigma_S$ be the restriction of $\sigma^{\otimes N}$ to $V_S$ with
densities divided by $a_S$, a state; restricting twice is the same as
restricting once, up to the normalization.  Let $\tau_S$ be the marginal of
$\sigma_S$ on $S\otimes X^{\otimes N}$.

\begin{lemma}[trimming]\label{lem:trimming}
There are $N_1<N_2<\cdots$ and nonzero subspaces $S_l\subseteq W^{\otimes N_l}$
with $|S_l|/|W|^{N_l}\to1$ and $\Delta_{S_l}(\tau_{S_l})/N_l\to0$.
\end{lemma}

\begin{proof}
\emph{Constants.}  The sizes of homogeneous lines in the tensor powers lie in
$[e^{-cN},e^{cN}]$ for a constant $c$ depending only on $z$ and the degrees
occurring in $W$, $X$, $Y$.  A density of a state times the size of a line in
its layer is at most one.  Hence there is $C$, independent of $N$ and $S$, with
$|\Sf(\tau_S)|\le CN$, every density of $\tau_S$ at most $e^{CN}$,
$\log(|S|\beta)\le CN$ for every density $\beta$ of the marginal of $\tau_S$
on $S$, and every finite value of the cost $G=-\log\gamma$ on the flag of
$\tau_S$ at least $-CN$.

\emph{One trimming step.}  Fix $N$ and $\delta>0$, let $w_0=|W|^N$, and let $S$
be nonzero with $\Delta_S(\tau_S)\ge\delta N$.  Let the marginal of $\tau_S$ on
$S$ have flag layers of sizes $d_j$ and densities $\beta_1<\beta_2<\cdots$,
put $w=|S|$, $u_j=d_j/w$ and $v_j=\beta_jd_j$; these are probability vectors,
and $\Delta_S(\tau_S)=\log w+\sum_jv_j\log\beta_j=\sum_jv_j\log(v_j/u_j)$.  Let
$J$ be the member of that flag which is the sum of the layers with
$\log(w\beta_j)<\delta N/2$; it is a member because the $\beta_j$ increase.
Since $\sum_ju_jw\beta_j=1$, Markov's inequality gives $u(J^c)\le e^{-\delta
N/2}$; in particular $J\ne0$.  On the other hand
$\delta N\le\sum_jv_j\log(w\beta_j)\le\tfrac12\delta N+CN\,v(J^c)$, so
$v(J^c)\ge\eta=\delta/(2C)$; in particular $J\ne S$.  For the cost
$G=-\log\gamma$ on the flag of $\tau_S$ we have $Z(G)=1$ and
$\pair{\sigma_S}{G\otimes Y^{\otimes N}}=\Sf(\tau_S)$, and
\[
  |J|/|S|=u(J),\qquad Z\bigl(G|_{J\otimes X^{\otimes N}}\bigr)
  =m_{\tau_S}(J\otimes X^{\otimes N})=v(J),
\]
the second because $e^{-G}$ is the weighted flag of $\tau_S$ and $J$ is a member
of the principal flag of $T\mapsto m_{\tau_S}(T\otimes X^{\otimes N})$, where
\Cref{lem:principal}(a) is an equality.  Let $a=m_{\sigma_S}(V_J)$; then
$a=m_{\sigma^{\otimes N}}(V_J)/a_S\ge|J|/w_0$.  With $G'=G+CN\ge0$ and the
second form of~\eqref{eq:pairing},
\[
  \pair{\sigma_J}{G'|_{J\otimes X^{\otimes N}}\otimes Y^{\otimes N}}
  \le\frac1a\pair{\sigma_S}{G'\otimes Y^{\otimes N}}=\frac{\Sf(\tau_S)+CN}a,
\]
because each mass decreases on restriction to $V_J$, the last value of $G'$ is
nonnegative and $a\le1$; layers of infinite cost carry no mass before or after
restriction.  As $\Sf(\tau_S)\le CN$, this gives
$\pair{\sigma_J}{G|_{J\otimes X^{\otimes N}}\otimes Y^{\otimes N}}\le
\Sf(\tau_S)+2CN(1-a)/a$.  By \Cref{lem:principal}(b) for the marginal $\tau_J$,
with the trial cost $G|_{J\otimes X^{\otimes N}}$ whose partition function is
$v(J)\le1-\eta$ (on a layer of infinite cost use a large finite value $K$ and
let $K\to\infty$, as in the proof of \Cref{lem:principal}(b)),
\[
  \Sf(\tau_J)\le\Sf(\tau_S)-\kappa+2CN(1-a)/a,\qquad\kappa=-\log(1-\eta)>0 .
\]

\emph{Iteration.}  Let $L_N$ be an integer with $L_N>4CN/\kappa+2$.  Start
with $S=W^{\otimes N}$ and trim as long as $\Delta_S(\tau_S)\ge\delta N$.  After
at most $L_N$ steps, $|S|/w_0\ge(1-e^{-\delta N/2})^{L_N}\ge1-L_Ne^{-\delta
N/2}$, so throughout $1-a\le L_Ne^{-\delta N/2}$ and $2CN(1-a)/a\le\kappa/2$ for
all $N\ge N_0(\delta)$.  Then each step lowers $\Sf(\tau_S)$ by at least
$\kappa/2$, and since $\Sf(\tau_S)\in[-CN,CN]$ there are fewer than
$4CN/\kappa<L_N$ steps.  So for $N\ge N_0(\delta)$ we reach $S$ with
$\Delta_S(\tau_S)<\delta N$ and $|S|/|W|^N\ge1-L_Ne^{-\delta N/2}$.  Choose
$\delta_l\downarrow0$ and $N_l\ge N_0(\delta_l)$ increasing so large that
$L_{N_l}e^{-\delta_lN_l/2}<\delta_l$, where $L_N$ is taken for $\delta=\delta_l$
(it grows like $N/\delta_l$).
\end{proof}

\begin{remark}
The trimming is repeated: each step removes a subspace of exponentially small
relative size that carries a fixed positive marginal mass, and pays for it
with a fixed drop of entropy.  One cannot instead remove in a single step a set
of almost full $u$-mass and exponentially small $v$-mass: a large relative
entropy $D(v\|u)$ does not control $D(u\|v)$.  For $u=(1-e^{-N},e^{-N})$ and
$v=(\tfrac12,\tfrac12)$, $D(v\|u)=N/2-\log2+o(1)$ while $D(u\|v)\le\log2$.
\end{remark}

\begin{proposition}[split configurations]\label{prop:splitcase}
Under the hypotheses of \Cref{lem:splitdefect}, \eqref{eq:P2} holds for the
configuration $(E;U_i;c_i)$, for all $a$, $W$, states balanced over $W$ and
admissible costs.
\end{proposition}

\begin{proof}
Shifting the $f_i$, we may assume their values nonnegative.  Apply
\Cref{lem:trimming} to $\sigma$ on $W\otimes X\otimes Y$, and
\Cref{lem:splitdefect} to the state $\sigma_S$ on
$S\otimes R_{aN}(K)\otimes R_{aN}(L)$, with $S=S_l$ and $N=N_l$, the
amplification $aN$ (\Cref{lem:frob}(b)), and the costs
$f_{i,S}=f_i^{\boxplus N}|_{S\otimes R_{aN}(U_i)}$.  These are admissible,
since sums of tensor products of submodules are submodules, and their
extensions are the restrictions to $V_S$ of $\hat f_i^{\boxplus N}$, because
$(F\cap(S\otimes R(U_i)))\otimes R(U_i')=(F\otimes R(U_i'))\cap(S\otimes R(E))$.
We bound the terms.  First, $1\ge a_S\ge|S|/|W|^N\to1$.  Second, in a common
adapted basis of the flag of $\sigma^{\otimes N}$ and of $V_S$, the
unnormalized entropy sum over $V_S$ differs from $N\Sf(\sigma)$ by at most
$C'N(1-a_S)$, every nonzero density being at most $e^{C'N}$ and at least
$e^{-C'N}$; normalizing divides it by $a_S$ and adds $\log a_S$, so
$\Sf(\sigma_S)=N\Sf(\sigma)+o(N)$.  Third, as in the proof of
\Cref{lem:trimming}, for nonnegative costs
$\pair{\sigma_S}{\hat f_{i,S}}\le a_S^{-1}\pair{\sigma^{\otimes N}}{\hat
f_i^{\boxplus N}}=a_S^{-1}N\pair\sigma{\hat f_i}$.  Fourth, by
\Cref{lem:threeconseq}(a),(b),
$\Phi_{S,\theta}(f_{i,S})\le N\Phi_{W,\theta}(f_i)+\theta^{-1}\log(|W|^N/|S|)$,
and the last term tends to zero.  Finally $\log|S|=N\log|W|+o(1)$ and
$\Delta_S(\tau_S)=o(N)$.  Dividing the inequality of \Cref{lem:splitdefect} by
$N$ and letting $l\to\infty$ gives $\Sf(\sigma)-\log|W|\le\sum_ic_i\{\pair\sigma
{\hat f_i}+\Phi_{W,\theta}(f_i)\}$; let $\theta\to0$.
\end{proof}

\subsection{Splitting along a tight subspace, and the induction}
\label{sec:induction}

\begin{lemma}\label{lem:tightsplit}
Let $k$ be algebraically closed and $(E;U_i;c_i)$ an exact configuration with
a tight subspace $0\ne K\ne E$.  Suppose that~\eqref{eq:P2} holds for all exact
configurations on spaces of dimension less than $\dim E$.  Then it holds for
$(E;U_i;c_i)$.
\end{lemma}

This splitting has the shape of the induction over critical subspaces
in~\cite{BCCT08}.

\begin{proof}
Choose a complement $L$ of $K$ with projection $\pi_L\colon E\to L$, and put
$C_i=U_i\cap K$ and $D_i=\pi_L(U_i)$.  The configuration $(K;C_i;c_i)$ is
exact because $K$ is tight.  For $L'\subseteq L$, $\pi_L$ maps $U_i\cap(K+L')$
onto $D_i\cap L'$ with kernel $C_i$, so $\sum_ic_i\dim(D_i\cap L')=
\sum_ic_i\dim(U_i\cap(K+L'))-\dim K\le\dim L'$, and $\sum_ic_i\dim D_i=\dim
L$; so $(L;D_i;c_i)$ is exact.  Both have smaller dimension, so
\Cref{prop:splitcase} applies to $(E;C_i\oplus D_i;c_i)$.

For $t\in\mathcal K^\times$ let $g_t$ be $t$ on $K$ and $1$ on $L$.  The limit of
$g_tU_i$ is $C_i\oplus D_i$: it contains $C_i$ and each $\pi_L(u)$, and has
dimension $\dim U_i$.  By \Cref{lem:frob}(d), $g_t$ acts on $R_a(E)$ as a graded
automorphism; transport the flag of $\sigma$ by $\one\otimes g_t$ and the cost
flags $f_i$ to $(\one\otimes g_t)f_i$ on $W\otimes R_a(g_tU_i)$.  The terms
$\Sf(\sigma)$ and the pairings with the extended costs, and balance, are
unchanged by this transport and by the extension of scalars to $\mathcal K$: balance over $\mathcal K$ holds because a
subspace violating it is a point of a constructible set defined over $k$, by
finitely many conditions on dimensions of intersections, and such a set with a
$\mathcal K$-point has a $k$-point.  Merge adjacent layers of equal density
first; the entropy and all masses are unchanged.  \Cref{lem:balancedspec} gives $h$; apply
$h^{-1}\otimes\one$ to all flags, which does not affect the configuration and
leaves these terms unchanged; $\Phi_W$ is handled at the end with a flag
chosen over $k$.  Now take limits at $t=0$ of all flags.  The limit
of $R_a(g_tU_i)$ is $R_a(C_i\oplus D_i)$: for an $\mathcal O$-basis of the
saturated lattice of $g_tU_i$, reducing to a basis of $C_i\oplus D_i$, the
monomials of $R_a$ in it span a lattice of $R_a(g_tU_i)$ whose reduction is
injective, hence a saturated lattice reducing to $R_a(C_i\oplus D_i)$.  The state flag tends to a flag
balanced over $W$ with the same layer sizes, so the entropy is unchanged.  The
limits of the cost flags are $R_a(C_i\oplus D_i)$-submodules, since for $x\in
C_i\oplus D_i$ a lift $x_t\in g_tU_i$ over $\mathcal O$ multiplies the moving
flag into itself.  The extension of a limit is the limit of the extensions:
$R_a(E)\lim F_t\subseteq\lim(R_a(E)F_t)$, by lifting the elements of $\lim F_t$
to the saturated lattice of $F_t$, and both have the size
$|F_t|\,|R_a(E)|/|R_a(U_i)|$ by \Cref{lem:frob}(c).  For limits of two moving
subspaces $F,V$, the saturated lattice of $F\cap V$ lies in both saturated
lattices, so $\dim(\lim F\cap\lim V)\ge\dim(F\cap V)$.  Hence the masses
$m_\sigma(F)=\alpha_s|F|-\sum_{j<s}(\alpha_{j+1}-\alpha_j)|F\cap V_j|$ of the
high-cost spaces can only decrease, and so can $\pair\sigma{\hat f_i}$, by the
second form of~\eqref{eq:pairing}.  For $\Phi_W(f_i)$, take the optimal flag
$b$ of \Cref{lem:variational} for $f_i$ over $k$, transport it by
$h^{-1}$ and take its limit $b_0$; each $r_{f_i}(B_j)=Z(f_i|_{B_j\otimes R_a(U_i)})$
can only decrease in the limit, for the same reason and because
$Z(f|_T)=e^{-f_c}|T|-\sum_{j<c}(e^{-f_{j+1}}-e^{-f_j})|F_j\cap T|$, while the
trace term is unchanged; so $\Phi_W$ of the limiting cost is at most
$\Phi_W(f_i)$.  By \Cref{prop:splitcase} for the limiting data,
$\Sf(\sigma)-\log|W|$ is at most $\sum_ic_i\{\cdot\}$ for the limiting costs,
which is at most $\sum_ic_i\{\pair\sigma{\hat f_i}+\Phi_W(f_i)\}$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:P2}]
We use induction on $\dim E$, for all $a$, $W$, $\sigma$ and costs at once.

If $E=0$, then $R_a(E)=k$, balance forces $\sigma$ to be the uniform state of
$W$, and $\Sf(\sigma)=\log|W|$.  For a cost flag $f$ on $W$ the principal flag of
$m_{e^{-f}}$ is the flag of $f$ itself, so $\Phi_W(f)$ is minus the uniform mean
of $f$, which is $\pair\sigma f$; both sides of~\eqref{eq:P2} vanish.

Let $\dim E\ge1$.  Indices with $c_i=0$ contribute nothing and are deleted.  A
subspace $U_i=0$ has a cost $f_i$ on $W$, $\Phi_W(f_i)$ is minus its uniform mean,
and by balance and~\eqref{eq:pairing}, $\pair\sigma{\hat f_i}\ge$ that mean; so
its braced term is nonnegative, and it is deleted too.  Now all the $U_i$ are
nonzero, and the weights $c$ satisfying~\eqref{eq:exact} form a polytope with
finitely many constraints; since~\eqref{eq:P2} is linear in $c$ for fixed
data, it suffices to treat its vertices, since it is the convex hull of
them~\cite[Theorems~2.2 and~2.3]{SchrijverCourse}.  At a vertex $c$, after deleting the
zero weights, either some $0\ne K\ne E$ is tight, and \Cref{lem:tightsplit}
applies, or the only active constraints are the equality and the vanishing
weights, so at most one weight is positive.  If $c_1>0$ is the only one, then
$c_1\dim U_1=\dim E$ and the constraint at $K=U_1$ gives $c_1\le1$, so $U_1=E$
and $c_1=1$.

In this last case let $f=f_1$, let $J_j$, $d_j$, $\gamma_j$ be the principal
flag of $r_f$ on $W$, and $p_j=m_\sigma(J_j\otimes R)-m_\sigma(J_{j-1}\otimes R)$
with $R=R_a(E)$.  By \Cref{lem:split}(a),(b), which hold for every flag, and
\Cref{lem:flags}(c) on each layer, where the induced cost has partition
function $r_f(J_j)-r_f(J_{j-1})=d_j\gamma_j$,
\[
  \Sf(\sigma)-\pair\sigma f\le-\sum_jp_j\log p_j+\sum_jp_j\log(d_j\gamma_j)
  =\log|W|-D\bigl(p\,\big\|\,(d_j/|W|)\bigr)+\sum_jp_j\log\gamma_j .
\]
By balance, $\sum_{j\le l}p_j\ge\sum_{j\le l}d_j/|W|$ for every $l$, and
$\log\gamma_j$ increases; so
\[
  \sum_jp_j\log\gamma_j\le\sum_j(d_j/|W|)\log\gamma_j=\Phi_W(f).
\]
Since $D\ge0$, the three displays give~\eqref{eq:P2}; layers with $p_j=0$
contribute zero to every sum.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}(a) in characteristic \texorpdfstring{$p$}{p}}
\label{sec:proof-charp}
Let $k$ have characteristic $p$ and assume~\eqref{eq:BL} over $\kb$.  By
\Cref{lem:field}(b) we may replace $k$ by $\kb$, and by \Cref{lem:real} assume
$c_i=m_i/M$ rational.  As in \Cref{sec:proof-main}, \Cref{lem:excess} replaces
the list $W_1,\dots,W_\nu$ of the $U_i$, each repeated $m_i$ times, by
subspaces $W_j'\subseteq W_j$ forming an exact configuration with weights
$\frac1M$, and $P_{B[W_j']}\le P_{B[W_j]}$ for $z>0$.  So it suffices to
prove $\log P_B(z)\le\sum_jc_j\log P_{B[U_j]}(z)$ for an exact configuration
over an algebraically closed field.  Choose $q=p^h$ larger than the top degree
of $B$; then $v^q\in I$ for every $v\in E$, so $B$ is a quotient of $R(E)$,
and $B[U_i]$ is the image of $R(U_i)$, with kernel $I_i$, an ideal of
$R(U_i)$.  Take $a=1$, $W=k$ in degree zero, and the uniform state $\sigma$ of
$B$ on $R(E)$, with density $0$ on $\ker(R(E)\to B)$; it is balanced over $W$
and $\Sf(\sigma)=\log P_B(z)$.  For $\Omega>0$ let $f_i$ have the value
$\Omega$ on $I_i$ and $0$ on $R(U_i)$; it is admissible, its extension has the
high-cost space $R(E)I_i\subseteq\ker(R(E)\to B)$, so $\pair\sigma{\hat f_i}=0$,
and $\Phi_k(f_i)=\log Z(f_i)=\log\bigl(P_{B[U_i]}(z)+e^{-\Omega}|I_i|\bigr)$.
\Cref{thm:P2} and $\Omega\to\infty$ give $\log P_B(z)\le\sum_ic_i\log
P_{B[U_i]}(z)$.  \qed

\begin{remark}
For an exact configuration, $B=R(E)$ attains equality for every $z>0$, since
$P_{R(U)}=[q]_z^{\dim U}$ and $\sum_ic_i\dim U_i=\dim E$.
\end{remark}

\section{Equality in characteristic \texorpdfstring{$p$}{p}}
\label{sec:charp-equality}

Throughout this section $k$ is algebraically closed of characteristic $p$, $B$
is a nonzero finite-dimensional graded quotient of $\Sym E$, and
$U_1,\dots,U_m\subseteq E$ and $c_1,\dots,c_m\ge0$ satisfy~\eqref{eq:BL}.  We
pass to the \emph{active data}: delete the indices with $c_i=0$, and put
$V=B_1$ and $V_i=\mathrm{im}(U_i\to B_1)$.  Then $B$ is a quotient of $\Sym V$
by an ideal with no linear part, $B[U_i]=B[V_i]$, and~\eqref{eq:BL} holds for
$(V;V_i;c_i)$, since a subspace $K'\subseteq V$ has a preimage $K\subseteq E$
with $E/K\cong V/K'$ and $(U_i+K)/K\cong(V_i+K')/K'$.  If $V=0$ then $B=k$ and
equality holds; we assume $V\ne0$.

\subsection{Freeness and propagation of equality}

\begin{lemma}\label{lem:activeexact}
If $P_B(z_0)=\prod_iP_{B[V_i]}(z_0)^{c_i}$ for some $z_0>0$, then the active
configuration $(V;V_i;c_i)$ is exact.
\end{lemma}

\begin{proof}
Suppose $\sum_ic_i\dim V_i>\dim V$.  For rational weights $c_i=m_i/M$, list the
$V_i$ with multiplicities $m_i$ as $W_1,\dots,W_\nu$; \Cref{lem:excess} gives
$W_j'\subseteq W_j$ with $\sum_j\dim W_j'=M\dim V<\sum_j\dim W_j$, so some
$W_j'\ne W_j$.  As $W_j\subseteq V=B_1$, $B[W_j']\subseteq B[W_j]$ with strict
inclusion in degree one, so $P_{B[W_j']}(z)<P_{B[W_j]}(z)$ for $z>0$, and
\Cref{thm:main}(a) for the weights $\frac1M$ gives strict inequality at every
$z>0$.  For real weights write $c=\sum_v\lambda_vv$ as a convex combination of the
vertices $v$ of the polyhedron of weights in $[0,N]^m$, for an integer
$N\ge\max(1,\max_ic_i)$, satisfying~\eqref{eq:BL} for $(V;V_i)$ (the paragraph after the proof of \Cref{lem:real}).  Each $v$ is rational and satisfies~\eqref{eq:BL}, and since
$\sum_v\lambda_v\sum_iv_i\dim V_i=\sum_ic_i\dim V_i>\dim V$, some $v$ with
$\lambda_v>0$ has $\sum_iv_i\dim V_i>\dim V$; the inequality is strict at that
$v$ by the rational case and holds at every $v$, so it is strict at $c$.
\end{proof}

\begin{lemma}\label{lem:freeness}
Let $(V;V_i;c_i)$ be exact, $Z=P_B(z)$, $Z_i=P_{B[V_i]}(z)$, $Q_i=B/(V_i)B$,
$t_i=P_{Q_i}(z)/Z$ and $s_i=1/Z_i$.  Then $t_i\ge s_i$, and
\[
  \sum_ic_i\log Z_i-\log Z\;\ge\;\sum_ic_i\,D_{\mathrm{bin}}(t_i\|s_i),
\]
where $D_{\mathrm{bin}}(t\|s)=t\log(t/s)+(1-t)\log((1-t)/(1-s))$.  If equality
holds in \Cref{thm:main}(a) at some $z>0$, then for every $i$ the
multiplication map $B[V_i]\otimes_kQ_i\to B$, defined by lifting a homogeneous
basis of $Q_i$, is an isomorphism; that is, $B$ is a graded free
$B[V_i]$-module.
\end{lemma}

\begin{proof}
Lifting a homogeneous basis of $Q_i$ to $B$ gives generators of $B$ as a
$B[V_i]$-module, by the graded Nakayama lemma, since $B[V_i]_+B=V_iB$; so
$B[V_i]\otimes Q_i\to B$ is surjective and $Z\le Z_iP_{Q_i}(z)$, that is,
$t_i\ge s_i$.  As in \Cref{sec:proof-charp}, with $q$ larger than the top
degree, $a=1$, $W=k$ and the uniform state $\sigma$ of $B$ on $R(V)$, take for
$f_i$ the cost flag $I_i\subseteq R(V_i)_+\subseteq R(V_i)$, where
$I_i=\ker(R(V_i)\to B[V_i])$, with values $\Omega\ge b_i\ge0$.  It is admissible,
$\pair\sigma{\hat f_i}=b_i\,|V_iB|/|B|=b_i(1-t_i)$, and $Z(f_i)\to1+e^{-b_i}(Z_i-1)$
as $\Omega\to\infty$.  So \Cref{thm:P2} gives $\log Z\le\sum_ic_i\inf_{b_i\ge0}
\bigl\{b_i(1-t_i)+\log(1+e^{-b_i}(Z_i-1))\bigr\}$.  For $0<t_i<1$ the infimum
over all real $b_i$ is attained where $e^{-b_i}(Z_i-1)/(1+e^{-b_i}(Z_i-1))=1-t_i$,
that is at $b_i=\log(t_i(Z_i-1)/(1-t_i))$, which is nonnegative because
$t_iZ_i\ge1$, and its value is $\log Z_i-D_{\mathrm{bin}}(t_i\|s_i)$; the case
$t_i=0$ cannot occur since $P_{Q_i}(z)\ge1$, and $t_i=1$ means $V_iB=0$, so
$V_i=0$, $Z_i=1$ and $D_{\mathrm{bin}}(1\|1)=0$.  If equality holds at $z$, then
$D_{\mathrm{bin}}(t_i\|s_i)=0$ since $c_i>0$, so $Z=Z_iP_{Q_i}(z)$, and the kernel
of the surjection, a graded space, has Hilbert series vanishing at $z>0$; so it
is zero.
\end{proof}

A \emph{filtration} of a finite-dimensional vector space $X$ is a real
decreasing filtration, equivalently a basis with real weights, two bases
defining the same filtration when they span the same spaces
$X^{\ge w}$.  For a subspace $S$ let $\tr_SF=\sum_ww\dim\bigl((S\cap
X^{\ge w})/(S\cap X^{>w})\bigr)$ be the sum of the induced weights, and for two
filtrations let $(F,F')=\sum_{w,w'}ww'\dim\mathrm{gr}^w_F\mathrm{gr}^{w'}_{F'}X$,
which is $\sum_eF(e)F'(e)$ in any common splitting basis; $\|F\|^2=(F,F)$.  On
$X\otimes Y$, $F\boxplus G$ is the filtration split by products of splitting
bases with the sums of the weights.

\begin{lemma}\label{lem:tensorfilt}
Let $c_i\ge0$, let $F_i$ be filtrations of $X$ and $G_i$ of $Y$, and let
$\mu,\mu'\in\R$ satisfy $\sum_ic_i\tr_SF_i\le\mu\dim S$ for all $S\subseteq X$
and $\sum_ic_i\tr_TG_i\le\mu'\dim T$ for all $T\subseteq Y$, with equality for
$S=X$ and $T=Y$.  Then $\sum_ic_i\tr_D(F_i\boxplus G_i)\le(\mu+\mu')\dim D$ for
every subspace $D\subseteq X\otimes Y$.
\end{lemma}

\begin{proof}
We may assume $D\ne0$, of dimension $\delta$.  For bases of $X$ and $Y$
splitting $F$ and $G$, $L(F,G)=\tr_D(F\boxplus G)$ is the minimum, over the
$\delta$-sets $P$ of product basis vectors on which $D$ has a nonzero Pl\"ucker
coordinate, of $\sum_{(a,b)\in P}(F(a)+G(b))$; this is the analogue of
\Cref{lem:flags}(b) for decreasing weights.  So, in fixed bases, $L$ is a
minimum of linear forms in the weights, hence superadditive and positively
homogeneous.  The function $\Psi(F,G)=L(F,G)-\frac12(\|F\|^2+\|G\|^2)$ attains
its maximum: over all pairs of bases only finitely many sets of nonzero
Pl\"ucker coordinates occur, and for each the corresponding function of the
weights is concave and tends to $-\infty$ at infinity.  Let $(F_*,G_*)$ be a
maximizer.  Given $F,G$, choose bases splitting $F$ and $F_*$, and $G$ and
$G_*$; for $\eps>0$, superadditivity and maximality give
$L(F_*,G_*)+\eps L(F,G)-\frac12\|F_*+\eps F\|^2-\frac12\|G_*+\eps G\|^2\le
\Psi(F_*,G_*)$, and letting $\eps\to0$,
\[
  L(F,G)\le(F,F_*)+(G,G_*).
\]
Write $F_*=w_r\one+\sum_{l<r}(w_l-w_{l+1})\one_{X^{(l)}}$, where
$w_1>\dots>w_r$ are its weights, $X^{(l)}=X^{\ge w_l}$, and $\one_S$ is the
filtration with weight one on $S$ and zero elsewhere; in a common splitting
basis $(F_i,\one_S)=\tr_SF_i$, so the hypothesis, with equality on $X$, gives
$\sum_ic_i(F_i,F_*)\le\mu\tr F_*$, where $\tr F_*=(F_*,\one)$; similarly
$\sum_ic_i(G_i,G_*)\le\mu'\tr G_*$.  Finally $L(F_*+s\one,G_*)=L(F_*,G_*)+s\delta$,
so maximality in $s$ gives $\tr F_*=\delta$, and likewise $\tr G_*=\delta$.
Adding the inequalities $L(F_i,G_i)\le(F_i,F_*)+(G_i,G_*)$ with the weights
$c_i$ gives the claim.
\end{proof}

\begin{proposition}\label{prop:propagation}
Let $(V;V_i;c_i)$ be exact, and for $d\ge1$ let $F_{i,d}$ be the filtration of
$B_d$ with $F_{i,d}^{\ge j}=\bigl((V_i)^jB\bigr)_d$, $0\le j\le d$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sum_ic_i\tr F_{i,d}=\sum_ic_i\sum_{j=1}^d\dim((V_i)^jB)_d\ge d\dim B_d$.
\item If equality holds in \Cref{thm:main}(a) at some $z_0>0$, it holds for
every $z>0$, and then $\sum_ic_i\tr_SF_{i,d}\le d\dim S$ for every $d\ge1$ and
every subspace $S\subseteq B_d$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $F_i$ be the filtration of $V$ with weight one on $V_i$ and zero
elsewhere; exactness is the hypothesis of \Cref{lem:tensorfilt} with $\mu=1$.
By induction, $\sum_ic_i\tr_D(F_i^{\boxplus d})\le d\dim D$ for every
$D\subseteq V^{\otimes d}$, with equality for $D=V^{\otimes d}$.  Since traces of
induced filtrations add in exact sequences, every quotient $Q$ of $V^{\otimes
d}$ has $\sum_ic_i\tr_QF_i^{\boxplus d}\ge d\dim Q$.  Multiplication maps
$V^{\otimes d}$ onto $B_d$, and the image of the part of weight at least $j$,
spanned by tensors with at least $j$ factors in $V_i$, is $((V_i)^jB)_d$; so
the induced filtration is $F_{i,d}$, and its trace is
$\sum_{j\ge1}\dim F_{i,d}^{\ge j}$.  (b) By \Cref{lem:freeness}, $B\cong
B_i\otimes Q_i$ as graded $B_i$-modules for every $i$, with $B_i=B[V_i]$, and
$(V_i)^jB=(B_i)_{\ge j}\otimes Q_i$ because $B_i$ is generated by $V_i$.  Hence
$\sum_dz^d\sum_{j\ge1}\dim((V_i)^jB)_d=zP_{B_i}'(z)P_{Q_i}(z)$ and $P_B=P_{B_i}P_{Q_i}$.
For $g(z)=\sum_ic_i\log P_{B_i}(z)-\log P_B(z)$ this gives
\[
  zP_B(z)g'(z)=\sum_dz^d\Bigl(\sum_ic_i\sum_{j\ge1}\dim((V_i)^jB)_d-d\dim B_d\Bigr),
\]
a polynomial with nonnegative coefficients by~(a).  So $g$ is nondecreasing on
$[0,\infty)$, $g(0)=0$, and $g\ge0$ by \Cref{thm:main}(a); $g(z_0)=0$ forces
$g=0$ on $[0,z_0]$, so the polynomial $zP_Bg'$ vanishes on an interval and
hence identically, and $g=0$.  Then every coefficient vanishes, that is,
$\sum_ic_i\tr F_{i,d}=d\dim B_d$; and for $S\subseteq B_d$, $B_d/S$ is a quotient of
$V^{\otimes d}$, so $\sum_ic_i\tr_{B_d/S}\ge d\dim(B_d/S)$, and subtracting
gives the last claim.
\end{proof}

\subsection{Frobenius levels}
For $e\ge0$ let $q_e=p^e$ and
\[
  F_e=\{v\in V:v^{q_e}=0\text{ in }B\},\qquad
  T_e=\{v^{q_e}:v\in V\}\subseteq B_{q_e},\qquad
  T_{i,e}=\{v^{q_e}:v\in V_i\}.
\]
Since $v\mapsto v^{q_e}$ is additive and $(av)^{q_e}=a^{q_e}v^{q_e}$, and $k$ is
perfect, these are subspaces, and $v\mapsto v^{q_e}$ induces semilinear
bijections $V/F_e\to T_e$ and $(V_i+F_e)/F_e\to T_{i,e}$.  We have $F_0=0$,
$F_e\subseteq F_{e+1}$, $F_e=V$ for large $e$, and $x\mapsto x^p$ maps $T_e$
onto $T_{e+1}$ and $T_{i,e}$ onto $T_{i,e+1}$.

\begin{lemma}\label{lem:levels}
If equality holds in \Cref{thm:main}(a) at some $z>0$, then every $F_e$ is
tight for the active configuration, and every configuration
$(T_e;T_{i,e};c_i)$ is exact.
\end{lemma}

\begin{proof}
By \Cref{lem:activeexact} the active configuration is exact.  The space
$T_{i,e}$ lies in $((V_i)^{q_e}B)_{q_e}$, the part of weight $q_e$ of
$F_{i,q_e}$, so for $S\subseteq T_e$, $\tr_SF_{i,q_e}\ge q_e\dim(S\cap T_{i,e})$,
and \Cref{prop:propagation}(b) gives $\sum_ic_i\dim(S\cap T_{i,e})\le\dim S$.
For $S=T_e$ this is $\sum_ic_i\dim((V_i+F_e)/F_e)\le\dim(V/F_e)$, while
\eqref{eq:BL} at $K=F_e$ is the reverse inequality; with exactness this says
that $F_e$ is tight and that $(T_e;T_{i,e};c_i)$ is exact.
\end{proof}

Let $\mathcal J$ be the set of $J\subseteq\{1,\dots,m\}$ with
$\sum_{i\in J}c_i=1$, and put $L_{J,e}=\bigcap_{i\in J}T_{i,e}$.  Let
\[
  R^0=\Sym V/\bigl(v^{q_e}:e\ge0,\ v\in F_e\bigr),
\]
which maps onto $B$.  The space $\{v^{q_e}:v\in V\}$ of $R^0$ maps bijectively
onto $T_e$: its kernel is the image of $F_e$, which is zero in $R^0$.  We
identify $T_e$, the $T_{i,e}$ and the $L_{J,e}$ with their copies in $R^0$.  Let
$D_J$ be the subalgebra of $R^0$ generated by the $L_{J,e}$, $e\ge0$, and
$I_J=\ker(D_J\to B)$.

\begin{theorem}\label{thm:P4}
Let $k$ be algebraically closed of characteristic $p$, and let $B$, the $U_i$
and the $c_i$ be as above, with active data $(V;V_i;c_i)$.  The following are
equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $P_B(z)=\prod_iP_{B[U_i]}(z)^{c_i}$ for some $z>0$.
\item $P_B(z)=\prod_iP_{B[U_i]}(z)^{c_i}$ for every $z>0$.
\item The active configuration is exact, every $F_e$ is tight, and the natural
surjection
\begin{equation}
  R^0\Big/\sum_{J\in\mathcal J}R^0I_J\;\longrightarrow\;B
  \label{eq:presentation}
\end{equation}
is an isomorphism.
\end{enumerate}
\end{theorem}

The conditions in~(3) involve no inner product and no simultaneous splitting
of the $V_i$.  The implication (1)$\Rightarrow$(2) is
\Cref{lem:activeexact} with \Cref{prop:propagation}(b); the rest is proved in
\Cref{sec:reference,sec:firstrelation}.

\subsection{The reference algebra}
\label{sec:reference}

\begin{lemma}\label{lem:weightone}
Let $(T;T_i;c_i)$ be an exact configuration with all $c_i>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Tight subspaces are closed under sum and intersection, and for tight
$M,M'$, $T_i\cap(M+M')=(T_i\cap M)+(T_i\cap M')$ for every $i$.
\item For $J\in\mathcal J$, every subspace of $\bigcap_{i\in J}T_i$ is tight and
meets $T_i$ in zero for every $i\notin J$.
\item The sum $L=\sum_{J\in\mathcal J}L_J$ of the spaces
$L_J=\bigcap_{i\in J}T_i$ is direct, tight, and $T_i\cap L=\bigoplus_{J\ni
i}L_J$.  The quotient configuration $(T/L;(T_i+L)/L;c_i)$ is exact.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $t(S)=\dim S-\sum_ic_i\dim(S\cap T_i)\ge0$ is submodular, as
$S\mapsto\dim(S\cap T_i)$ is supermodular; so $t(M+M')+t(M\cap M')\le0$ for
tight $M,M'$, and both vanish.  Then the supermodularity inequalities
$\dim(T_i\cap(M+M'))+\dim(T_i\cap M\cap M')\ge\dim(T_i\cap M)+\dim(T_i\cap M')$
are equalities, because their weighted sum is, and the $c_i$ are positive; so
$T_i\cap(M+M')=(T_i\cap M)+(T_i\cap M')$.  (b) For $S\subseteq L_J$,
$\dim S\ge\sum_ic_i\dim(S\cap T_i)\ge\sum_{i\in J}c_i\dim S=\dim S$, so both are
equalities.  (c) Add the $L_J$ one at a time.  If $\Sigma$, the sum of those
already added, is direct, then by~(a) and~(b), $T_i\cap\Sigma=\bigoplus_{J\ni
i}L_J$ over the added $J$, and an element $\sum_Jx_J$ of $\Sigma$ lies in
$\bigcap_{i\in J'}T_i$ only if $x_J=0$ unless $J\supseteq J'$; for $J\ne J'$
both of weight one this is impossible, so $\Sigma\cap L_{J'}=0$.  The quotient
by a tight subspace $L$ is exact: for $L\subseteq S$,
$\dim((S\cap(T_i+L))/L)=\dim(S\cap T_i)-\dim(T_i\cap L)$.
\end{proof}

Assume now that the active configuration is exact and every $F_e$ is tight, so
that each $(T_e;T_{i,e};c_i)$ is exact, being the image under a semilinear
bijection of the quotient of $(V;V_i;c_i)$ by the tight subspace $F_e$
(by the last sentence of the proof of \Cref{lem:weightone}, which applies to
every tight subspace).  Let $L_e=\bigoplus_JL_{J,e}$, $N_e=T_e/L_e$ and
$N_{i,e}=(T_{i,e}+L_e)/L_e$; the configurations $(N_e;N_{i,e};c_i)$ are exact,
and $x\mapsto x^p$ maps $L_{J,e}$ into $L_{J,e+1}$.  Let $\bar D_J=D_J/I_J$,
$D=\bigotimes_J\bar D_J$, $C=R^0/\sum_JR^0I_J$, and $C_i$ the subalgebra of $C$
generated by the image of $V_i$.  For $i$ put
$D_{(i)}=\bigotimes_{J\ni i}\bar D_J\subseteq D$.

\begin{lemma}\label{lem:digits}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For any bases of the spaces $T_e$, the products of their elements with
exponents between $0$ and $p-1$, over all levels, form a basis of $R^0$.
\item Choose the bases of the $T_e$ to consist of bases of the $L_{J,e}$ and of
further \emph{residual} vectors, and call a basis product \emph{residual} if it
involves only residual vectors.  Then the multiplication map
$\bigotimes_JD_J\to R^0$ is injective, and $R^0$ is a free module over its image
with basis the residual products; $C$ is a free $D$-module with basis the
residual products, and the maps $T_e\to C$ are injective.
\item For each $i$, if the residual vectors are chosen to contain a basis of a
complement of $T_{i,e}\cap L_e$ in $T_{i,e}$ for every $e$, then $C_i$ is
spanned by $D_{(i)}$ times the residual products in these vectors (the
\emph{$i$-residual products}), and $C_i\cap D=D_{(i)}$.
\item $P_C(z)=\prod_JP_{\bar D_J}(z)\prod_e[p]_{z^{q_e}}^{\dim N_e}$ and
$P_{C_i}(z)=\prod_{J\ni i}P_{\bar D_J}(z)\prod_e[p]_{z^{q_e}}^{\dim N_{i,e}}$; hence
$P_C(z)=\prod_iP_{C_i}(z)^{c_i}$ for every $z>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose a basis $x_1,\dots,x_n$ of $V$ adapted to the flag $(F_e)$, with
$x_j\in F_{h_j}\setminus F_{h_j-1}$.  Since $(\sum a_jx_j)^{q_e}=\sum
a_j^{q_e}x_j^{q_e}$, the ideal defining $R^0$ is $(x_j^{p^{h_j}})$, so
$R^0=\bigotimes_jk[x_j]/(x_j^{p^{h_j}})$, and the base-$p$ expansion of
exponents shows the claim for the bases $\{x_j^{q_e}:h_j>e\}$ of the $T_e$.  For
arbitrary bases, the stated products span: expanding a product of the adapted
basis vectors in the new bases, a $p$-th power of a basis vector of $T_e$ lies
in $T_{e+1}$ and can be re-expanded there, and this carrying terminates, in a fixed degree, because
it lowers lexicographically the vector of numbers of factors at the levels
$0,1,2,\dots$.  In each degree the number of products is the coefficient of
$\prod_e[p]_{z^{q_e}}^{\dim T_e}$, which does not depend on the bases; so they
are a basis.  (b) A $p$-th power of an element of $L_{J,e}$ lies in
$L_{J,e+1}$, so carrying keeps products of basis vectors of the $L_{J,\bullet}$
inside the span of the products of such vectors; hence $D_J$ has as basis the
products in its own basis vectors, the products for different $J$ involve
disjoint sets of basis vectors, and every basis product of~(a) is uniquely a
product of one basis element of each $D_J$ and one residual product.  So
$R^0=\bigl(\bigotimes_JD_J\bigr)\otimes\mathrm{Res}$, with $\mathrm{Res}$ the span
of the residual products, $\sum_JR^0I_J=\bigl(\sum_JI_J\otimes\bigotimes_{J'\ne
J}D_{J'}\bigr)\otimes\mathrm{Res}$, and $C=D\otimes\mathrm{Res}$.  The map
$L_{J,e}\to\bar D_J$ is injective because $T_e\to B$ is, and the residual
vectors are basis elements of $\mathrm{Res}$; so $T_e\to C$ is injective.
(c) $C_i$ is spanned by the products of elements of the $T_{i,e}$, since it is
generated by $V_i=T_{i,0}$ and contains every $q_e$-th power of $V_i$.  By the
choice of bases and \Cref{lem:weightone}(c), $T_{i,e}$ is spanned by the bases
of the $L_{J,e}$ with $J\ni i$ and the chosen residual vectors, and carrying
stays inside the $T_{i,\bullet}$; so $C_i=D_{(i)}\otimes\mathrm{Res}_i$, with
$\mathrm{Res}_i$ the span of the $i$-residual products.  Choosing bases of the
$\bar D_J$ that contain $1$, the products of their elements with the residual
products form a basis of $C$, and $C_i$, $D$ are spanned by subsets of it; so
$C_i\cap D=D_{(i)}$.  (d) The formulas follow from~(b) and~(c), since the
residual products at level $e$ contribute $[p]_{z^{q_e}}$ for each residual
vector; and
$\sum_ic_i\log P_{C_i}=\sum_J\bigl(\sum_{i\in J}c_i\bigr)\log P_{\bar D_J}
+\sum_e\bigl(\sum_ic_i\dim N_{i,e}\bigr)\log[p]_{z^{q_e}}=\log P_C$, because every
$J\in\mathcal J$ has weight one and the $(N_e;N_{i,e};c_i)$ are exact.
\end{proof}

\begin{proof}[Proof of \textup{(3)$\Rightarrow$(2)} in \Cref{thm:P4}]
If~\eqref{eq:presentation} is an isomorphism, then $B=C$, $B[U_i]=B[V_i]=C_i$,
and \Cref{lem:digits}(d) gives equality for every $z>0$.
\end{proof}

For $e\ge0$ let $C^{(e)}$ be the subalgebra of $C$ generated by $D$ and the
images of the $T_{e'}$, $e'\ge e$; so $C^{(0)}=C$, and in each degree $d$,
$C^{(e)}_d=D_d$ once $q_e>d$.  By the proof of \Cref{lem:digits}, $C^{(e)}$ is
spanned by $D$ times the residual products involving only levels $\ge e$, and
$C_i\cap C^{(e)}=D_{(i)}$ times the $i$-residual products of levels $\ge e$.

\begin{lemma}\label{lem:derivation}
There is a unique $C^{(e+1)}$-linear derivation
$\partial_e\colon C^{(e)}\to N_e\otimes C^{(e)}$ with $\partial_e(y)=[y]\otimes1$
for $y\in T_e$, where $[y]$ is the class in $N_e$.  Its kernel is $C^{(e+1)}$,
it maps $C^{(e)}_d$ into $N_e\otimes C^{(e)}_{d-q_e}$, and it maps
$C_i\cap C^{(e)}$ into $N_{i,e}\otimes(C_i\cap C^{(e)})$ for every $i$.
\end{lemma}

\begin{proof}
Let $y_1,\dots,y_\ell$ be the residual vectors of level $e$.  The products
$y^a$, $0\le a_t<p$, form a basis of $C^{(e)}$ over $C^{(e+1)}$, and
$y_t^p\in T_{e+1}\subseteq C^{(e+1)}$; so $C^{(e)}\cong
C^{(e+1)}[Y_1,\dots,Y_\ell]/(Y_t^p-y_t^p)$.  The $C^{(e+1)}$-linear derivation of
the polynomial ring with $Y_t\mapsto[y_t]\otimes1$ kills $Y_t^p-y_t^p$, since
$pY_t^{p-1}=0$, and hence descends; it sends $y\in T_e$ to $[y]\otimes1$ because
$T_e=L_e\oplus\langle y_t\rangle$ and $L_e\subseteq D$.  It is unique, being
determined on generators.  For $f=\sum_ab_ay^a$ with $b_a\in C^{(e+1)}$,
$\partial_ef=\sum_t[y_t]\otimes\sum_aa_tb_ay^{a-\eps_t}$; since the $[y_t]$ are
independent and $1\le a_t\le p-1$ is a unit, $\partial_ef=0$ forces $b_a=0$ for
$a\ne0$.  The degree statement is clear.  For the last, compute with residual
vectors chosen as in \Cref{lem:digits}(c) for $i$, which does not change
$\partial_e$: the $i$-residual vectors of level $e$ have classes in $N_{i,e}$.
\end{proof}

\begin{lemma}\label{lem:Csemistable}
For every $d\ge1$ and every subspace $X\subseteq C_d$,
$\sum_ic_i\dim\bigl(X\cap(C_i)_d\bigr)\le\dim X$.
\end{lemma}

\begin{proof}
We prove the bound for $X\subseteq C^{(e)}_d$ with $C_i\cap C^{(e)}$ in place of
$C_i$, by descending induction on $e$.  For $q_e>d$, $C^{(e)}_d=D_d$.  Choose
bases of the $\bar D_J$ containing $1$; a product basis element of $D$ has a
support, the set of $J$ where its factor is not $1$, nonempty in positive
degree.  So $D_d=\bigoplus_{\mathcal S}D_{\mathcal S}$ by support, and
$(D_{(i)})_d=\bigoplus_{\mathcal S:\,i\in\bigcap\mathcal S}D_{\mathcal S}$, where
$\bigcap\mathcal S$ is the intersection of the labels in $\mathcal S$, of weight at
most one.  Ordering the blocks and taking leading components, $\dim X$ is the
sum of the dimensions of the leading-component spaces $X_{\mathcal S}$, and
$\dim(X\cap D_{(i)})\le\sum_{\mathcal S:\,i\in\bigcap\mathcal S}\dim X_{\mathcal S}$;
so $\sum_ic_i\dim(X\cap D_{(i)})\le\sum_{\mathcal S}\dim X_{\mathcal S}\sum_{i\in
\bigcap\mathcal S}c_i\le\dim X$.  For the step, let $X\subseteq C^{(e)}_d$ and
$H=C^{(e)}_{d-q_e}$.  By \Cref{lem:derivation},
$\dim(X\cap C_i)=\dim(X\cap C_i\cap C^{(e+1)})+\dim\partial_e(X\cap C_i)$ and
$\partial_e(X\cap C_i)\subseteq\partial_e(X)\cap(N_{i,e}\otimes H)$.  Every
subspace $Y\subseteq N_e\otimes H$ satisfies $\sum_ic_i\dim(Y\cap(N_{i,e}\otimes
H))\le\dim Y$: slicing $Y$ along a basis of $H$, the slices of $Y\cap(N_{i,e}\otimes
H)$ lie in those of $Y$ intersected with $N_{i,e}$, and $(N_e;N_{i,e};c_i)$ is
exact.  Adding with the weights $c_i$ and using the induction hypothesis for
$X\cap C^{(e+1)}$ gives $\sum_ic_i\dim(X\cap C_i)\le\dim(X\cap
C^{(e+1)})+\dim\partial_e(X)=\dim X$.
\end{proof}

\begin{lemma}\label{lem:intersection}
For every $J\in\mathcal J$, $\bigcap_{i\in J}C_i=\bar D_J$.
\end{lemma}

\begin{proof}
The inclusion $\supseteq$ holds as $\bar D_J\subseteq D_{(i)}\subseteq C_i$ for
$i\in J$.  We prove $\subseteq$ in degree $d$ by induction on $d$, degree zero
being clear.  Let $f$ be homogeneous of degree $d>0$ in $\bigcap_{i\in J}C_i$.
Put $b_0=f$.  Suppose $b_e\in C^{(e)}_d$ and, for every $i\in J$, $b_e\in(C_i\cap
C^{(e)})+D_d$.  By \Cref{lem:derivation}, since $D\subseteq C^{(e+1)}$,
$\partial_eb_e\in\bigcap_{i\in J}\bigl(N_{i,e}\otimes(C_i)_{d-q_e}\bigr)
=\bigl(\bigcap_{i\in J}N_{i,e}\bigr)\otimes\bigl(\bigcap_{i\in J}C_i\bigr)_{d-q_e}$,
using $(A\otimes B')\cap(A'\otimes B'')=(A\cap A')\otimes(B'\cap B'')$; by
induction the second factor is $(\bar D_J)_{d-q_e}$.  Write
$\partial_eb_e=\sum_tn_{e,t}\otimes a_{e,t}$ with $n_{e,t}\in\bigcap_{i\in
J}N_{i,e}$ and linearly independent $a_{e,t}\in(\bar D_J)_{d-q_e}$.  Lift
$n_{e,t}$ to $x_{e,t}\in T_e$, and for each $i\in J$ to $x_{e,t,i}\in T_{i,e}$;
then $\ell_{e,t,i}=x_{e,t,i}-x_{e,t}\in L_e$.  Put
$b_{e+1}=b_e-\sum_ta_{e,t}x_{e,t}$.  Then $\partial_eb_{e+1}=0$, so $b_{e+1}\in
C^{(e+1)}$; and for $i\in J$, $b_{e+1}=b_e-\sum_ta_{e,t}x_{e,t,i}+\sum_ta_{e,t}
\ell_{e,t,i}$, where $a_{e,t}x_{e,t,i}\in C_i\cap C^{(e)}$ and
$a_{e,t}\ell_{e,t,i}\in D$, so $b_{e+1}\in(C_i\cap C^{(e)})+D_d$, and hence in
$(C_i\cap C^{(e+1)})+D_d$.  When $q_e>d$ we reach $b\in D_d$ with
$f=b+\sum_{e,t}a_{e,t}x_{e,t}$, and for each $i\in J$, $f-\sum_{e,t}a_{e,t}x_{e,t,i}
=b-\sum_{e,t}a_{e,t}\ell_{e,t,i}$ lies in $C_i\cap D=D_{(i)}$.

Let $J'\in\mathcal J$, $J'\ne J$; as both have weight one and all $c_i>0$,
$J\setminus J'\ne\emptyset$.  Let $\pi_{J'}$ be the projection of $D$ onto the
span of the product basis elements whose factor in $\bar D_{J'}$ has positive
degree and whose factors outside $\bar D_J$ and $\bar D_{J'}$ are $1$.  For
$i\notin J'$, $\pi_{J'}(D_{(i)})=0$.  Writing $\ell^{J'}$ for the component in
$L_{J',e}$ of an element of $L_e$, we get, for every $i\in J\setminus J'$,
$\pi_{J'}(b)=\sum_{e,t}a_{e,t}\otimes\ell^{J'}_{e,t,i}$.  The terms with
different $e$ have different degrees $q_e$ in the factor $\bar D_{J'}$, the
$a_{e,t}$ are independent for each $e$, and $L_{J',e}\to\bar D_{J'}$ is
injective; so $\ell^{J'}_{e,t,i}=\lambda^{J'}_{e,t}$ does not depend on $i\in
J\setminus J'$.  Put $x'_{e,t}=x_{e,t}+\sum_{J'\ne J}\lambda^{J'}_{e,t}$.  For
$i\in J$, $x'_{e,t}=x_{e,t,i}-\ell^J_{e,t,i}-\sum_{J'\ne J}(\ell^{J'}_{e,t,i}-
\lambda^{J'}_{e,t})$; the terms with $i\notin J'$ vanish, and the others lie in
$L_{J',e}\subseteq T_{i,e}$, as does $\ell^J_{e,t,i}$.  So $x'_{e,t}\in
\bigcap_{i\in J}T_{i,e}=L_{J,e}$, and its class $n_{e,t}$ in $N_e$ is zero.
Hence every $x_{e,t}$ lies in $L_e\subseteq D$, so $f\in D\cap\bigcap_{i\in
J}C_i=\bigcap_{i\in J}D_{(i)}=\bar D_J$; the last equality holds because a
product basis element lies in every $D_{(i)}$, $i\in J$, only if each label in
its support contains $J$, hence equals $J$.
\end{proof}

\subsection{The first additional relation}
\label{sec:firstrelation}

\begin{proof}[Proof of \textup{(1)$\Rightarrow$(3)} in \Cref{thm:P4}]
By \Cref{lem:activeexact} and \Cref{lem:levels} the active configuration is
exact and every $F_e$ is tight.  Form $C$ as above from $B$; the natural map
$C\to B$ is surjective, and injective on each $\bar D_J$ and on each $T_e$.
Suppose it is not an isomorphism, let $d$ be the least degree in which its
kernel is nonzero, and $R'\subseteq C_d$ the kernel there.  By
\Cref{prop:propagation}(b) and \Cref{lem:digits}(d), $\log P_B=\sum_ic_i\log
P_{B[V_i]}$ and $\log P_C=\sum_ic_i\log P_{C_i}$ for all $z>0$, hence as power
series.  The two algebras, and the $B[V_i]$ and $C_i$, agree below degree $d$,
all series have constant term one, and the kernel of $(C_i)_d\to B[V_i]_d$ is
$R'\cap(C_i)_d$; so the coefficients of $z^d$ give
\[
  \dim R'=\sum_ic_i\dim\bigl(R'\cap(C_i)_d\bigr).
\]
By \Cref{lem:Csemistable}, among the nonzero subspaces of $R'$ attaining
equality in that bound choose one, $S$, of least dimension; every proper
nonzero subspace of $S$ satisfies the bound strictly.  Put
$S_i=S\cap(C_i)_d$, $J(S)=\{i:S_i\ne0\}$ and $b(S)=\sum_{i\in J(S)}c_i$; then
$\dim S=\sum_ic_i\dim S_i\le b(S)\dim S$, so $b(S)\ge1$.

\emph{Maps out of $S$.}  Let $\phi\colon S\to H$ be linear with
$\phi(S_i)\subseteq H_i$, where $\sum_ic_i\dim(H_i\cap M)\le\dim M$ for all
$M\subseteq H$.  Applying the bounds to $\ker\phi$ and to $\phi(S)$ and adding,
$\dim S=\sum_ic_i\dim S_i\le\dim\ker\phi+\dim\phi(S)$ with equality, so
$\ker\phi$ attains equality and is $0$ or $S$.  In particular, if $\phi$
vanishes on some nonzero $S_i$, then $\phi=0$.

If $b(S)=1$, equality forces $S_i=S$ for $i\in J(S)\in\mathcal J$, so
$S\subseteq\bar D_{J(S)}$ by \Cref{lem:intersection}, on which $C\to B$ is
injective; this is impossible.  So $b(S)>1$.  Then $S\not\subseteq D$: suppose $S\subseteq D$.  With the
support decomposition $D_d=\bigoplus D_{\mathcal S}$ of
\Cref{lem:Csemistable}, the projection to $D_{\mathcal S}$ is a map of the above
kind with $H_i=D_{\mathcal S}$ for $i\in\bigcap\mathcal S$ and $H_i=0$ otherwise,
and since $\bigcap\mathcal S$ has weight at most one $<b(S)$, some $i\in J(S)$
has $H_i=0$ and $S_i\ne0$, so the projection vanishes on some
nonzero $S_i$; so it is zero, for every $\mathcal S$, and $S=0$, which is impossible.  By
\Cref{lem:derivation} there is a least $e$ with $S\subseteq C^{(e)}$ and
$\partial_eS\ne0$.  For every linear form $\lambda$ on $C^{(e)}_{d-q_e}$, the
map $(\one\otimes\lambda)\circ\partial_e\colon S\to N_e$ carries $S_i$ into
$N_{i,e}$, and $(N_e;N_{i,e};c_i)$ is exact; if $\lambda$ vanishes on
$(C_i\cap C^{(e)})_{d-q_e}$ for some $i\in J(S)$, the map vanishes on $S_i$ and
hence is zero.  Therefore $\partial_eS\subseteq N_e\otimes\bigcap_{i\in
J(S)}(C_i)_{d-q_e}$.  If $d>q_e$, this intersection $Y$ is zero, because
\Cref{lem:Csemistable} gives $b(S)\dim Y\le\sum_ic_i\dim(Y\cap C_i)\le\dim Y$;
this contradicts $\partial_eS\ne0$.  So $d=q_e$.  In degree $q_e$,
$C^{(e)}_{q_e}=T_e+D_{q_e}$ and $T_e\cap D_{q_e}=L_e$.  Project $S$ to
$(T_e+D_{q_e})/T_e\cong D_{q_e}/L_e$, which decomposes by supports as above,
$L_e$ lying in the blocks with a single label.  The image of $S_i$ lies in the
image of $T_{i,e}+(D_{(i)})_{q_e}$, that is, in the blocks with
$i\in\bigcap\mathcal S$; the same argument shows that every block projection
vanishes, so $S\subseteq T_e$.  But $C\to B$ is injective on $T_e$.  This
contradiction shows that $C\to B$ is an isomorphism, which
is~\eqref{eq:presentation}.
\end{proof}

\subsection{Consequences}

\begin{corollary}\label{cor:simple}
Let $k$ be algebraically closed of characteristic $p$, $\dim E\ge2$,
$c_1,\dots,c_m>0$ with $\sum_ic_i\dim U_i=\dim E$ and
$\sum_ic_i\dim(U_i\cap K)<\dim K$ for every subspace $0\ne K\ne E$, and let $B$
be a nonzero finite-dimensional graded quotient of $\Sym E$ without linear
relations.  Then $P_B(z)=\prod_iP_{B[U_i]}(z)^{c_i}$ for some $z>0$ if and only
if $B=\Sym E/(v^{p^h}:v\in E)$ for some $h\ge1$.
\end{corollary}

\begin{proof}
The algebras $\Sym E/(v^{p^h}:v\in E)=R(E)$ attain equality (\Cref{sec:proof-charp}).
Conversely, the active configuration is $(E;U_i;c_i)$, which is exact and has
no tight subspaces other than $0$ and $E$.  By \Cref{thm:P4}, every $F_e$ is
$0$ or $E$, so there is $h\ge1$ with $F_e=0$ for $e<h$ and $F_e=E$ for $e\ge h$.
For $e<h$, $(T_e;T_{i,e};c_i)$ is the image of $(E;U_i;c_i)$ under a semilinear
bijection, so it too has no tight subspaces other than $0$ and $T_e$.  If some
$L_{J,e}\ne0$, it is tight (\Cref{lem:weightone}(b)), hence equal to $T_e$;
then $T_{i,e}=T_e$ for $i\in J$ and $T_{i,e}=0$ for $i\notin J$, so each $U_i$ is
$E$ or $0$, and every subspace of $E$ would be tight, which is impossible as
$\dim E\ge2$.  So every $L_{J,e}$ is zero, every $D_J=k$, and
\eqref{eq:presentation} says $B=R^0=\Sym E/(v^{p^h}:v\in E)$.
\end{proof}

Example~D (\Cref{ex:charp}) is the case $h=1$: the three lines of a plane with
weights $\frac23$ satisfy the hypotheses of \Cref{cor:simple}.  Cells can
first appear at a positive Frobenius level.

\begin{example}\label{ex:latecell}
Let $k$ have characteristic $p$, $a\ge2$, $E=kx\oplus ky$, and
$B=k[x,y]/(y^p,x^{pa})$, with the lines $ky$, $kx$, $k(x+y)$ and weights $1$,
$\frac12$, $\frac12$.  The configuration is exact, with $ky$ tight.  The
monomials $x^iy^j$, $i<pa$, $j<p$, form a basis, so $P_B=[p]_z[pa]_z$, and
$B[ky]\cong k[t]/(t^p)$, $B[kx]\cong k[t]/(t^{pa})$.  For $n=pm+r$ with
$0\le r<p$, $(x+y)^n=(x^p+y^p)^m(x+y)^r=x^{pm}\sum_s\binom rsx^sy^{r-s}$, which
contains $x^n$ with coefficient one if $n<pa$ and vanishes if $m\ge a$; so
$B[k(x+y)]\cong k[t]/(t^{pa})$, and $P_B(z)=[p]_z\,[pa]_z^{1/2}[pa]_z^{1/2}$ for
every $z>0$.  The lines $kx$ and $k(x+y)$ have total weight one; in degree one
they meet in zero, but $(x+y)^p=x^p$ in $B$, so their spaces of $p$-th powers
coincide and the corresponding cell, spanned by $x^p$, appears at the first
Frobenius level.
\end{example}

\section{A statistical reading}
\label{sec:stat}

This section translates \Cref{thm:main}(b) and \Cref{prop:balanced} into the
language of experimental design; its corollaries restate them.

\subsection{Polynomial designs}
Let $V=\R^n$ and $E=V^\vee$, the space of linear measurements, so that $\Sym
E$ is the algebra of polynomial functions on $V$.  A \emph{design} is a
nonempty finite set $\mathcal X=\{x_1,\dots,x_M\}\subseteq V$; replicating a
point changes none of the ranks below.  For $d\ge0$ let $\Phi_d(\mathcal X)$ be
the $M\times\binom{n+d}{d}$ matrix of the values of the monomials of degree at
most $d$ at the points of $\mathcal X$, and $r_d(\mathcal X)$ its rank.  For a
subspace $U\subseteq E$ with basis $u_1,\dots,u_s$ let $\Phi_d(\mathcal X;U)$ be
the matrix of the values of the monomials of degree at most $d$ in
$u_1(x_k),\dots,u_s(x_k)$, and $r_d(\mathcal X;U)$ its rank.  This is the
design that records only the measurements in $U$; its rank does not depend on
the basis, and it is the rank of the design $\pi_U(\mathcal X)\subseteq U^\vee$
in the notation of \Cref{rem:finite}.  The column space of $\Phi_d(\mathcal X)$
is the space of functions on $\mathcal X$ that are restrictions of polynomials
of degree at most $d$, and that of $\Phi_d(\mathcal X;U)$ is the space of
restrictions of polynomials of degree at most $d$ in $\Sym U$.

\begin{corollary}\label{cor:design}
Let $U_1,\dots,U_m\subseteq E$ and $c_1,\dots,c_m\ge0$ satisfy the subspace
condition~\eqref{eq:BL}.  Then for every design $\mathcal X\subseteq V$ and
every $d\ge0$,
\[
  r_d(\mathcal X)\;\le\;\prod_{i=1}^mr_d(\mathcal X;U_i)^{c_i}.
\]
\end{corollary}

\begin{proof}
Let $I$ be the vanishing ideal of $\mathcal X$ and $B=\Sym E/I$, which
evaluation identifies with the algebra of functions on $\mathcal X$.  By the
description of the column spaces, $H_B(d)=r_d(\mathcal X)$ and
$H_{B[U]}(d)=r_d(\mathcal X;U)$.  Apply \Cref{thm:main}(b) with $k=\R$; the
subspace condition over $\C$ follows from that over $\R$ by \Cref{lem:field}(a).
\end{proof}

Let $p_1,\dots,p_R$ be polynomials of degree at most $d$ on $V$, and consider
the Gaussian linear model
\begin{equation}
  y_k=\sum_{l=1}^R\theta_l\,p_l(x_k)+\eps_k,\qquad k=1,\dots,M,\qquad
  \theta\in\R^R,
  \label{eq:model}
\end{equation}
with independent errors $\eps_k\sim\mathcal N(0,\sigma^2)$ and known
$\sigma>0$.  Let $\Phi$ be the $M\times R$ matrix with entries $p_l(x_k)$.  The
Fisher information matrix of $\theta$ is $\sigma^{-2}\Phi^{\mathsf T}\Phi$, and
$\theta$ is identifiable, that is, $\theta\mapsto\mathcal
N(\Phi\theta,\sigma^2\one)$ is injective, if and only if $\Phi$ has rank $R$.
Indeed, in vector form $y=\Phi\theta+\eps$ with $\eps\sim\mathcal N(0,\sigma^2\one)$;
the log-likelihood is $-\|y-\Phi\theta\|^2/(2\sigma^2)$ up to a constant, so
the score is $\sigma^{-2}\Phi^{\mathsf T}(y-\Phi\theta)=\sigma^{-2}\Phi^{\mathsf T}\eps$,
whose covariance matrix, the Fisher information, is
$\sigma^{-2}\Phi^{\mathsf T}\Phi$.  A normal law determines its mean, so
$\theta\mapsto\mathcal N(\Phi\theta,\sigma^2\one)$ is injective exactly when
$\theta\mapsto\Phi\theta$ is, that is, when $\Phi$ has rank $R$;
see~\cite{LehmannCasella} for these notions.  Since the columns of $\Phi$ lie in
the column space of $\Phi_d(\mathcal X)$, identifiability forces
$R\le r_d(\mathcal X)$, and taking for $p_1,\dots,p_R$ monomials whose columns
form a basis of that column space attains $R=r_d(\mathcal X)$.  So
$r_d(\mathcal X)$ is the largest $R$ for which the coefficients of some $R$
polynomials of degree at most $d$ are identifiable.

\begin{corollary}\label{cor:regression}
Under the hypotheses of \Cref{cor:design}, in the model~\eqref{eq:model} the
Fisher information matrix has rank at most
$\prod_ir_d(\mathcal X;U_i)^{c_i}$.  If $\theta$ is identifiable, then
\[
  R\;\le\;\prod_{i=1}^mr_d(\mathcal X;U_i)^{c_i},
\]
and if moreover $r_d(\mathcal X;U_i)\le r$ for every $i$, then
$R\le r^{\,c_1+\dots+c_m}$.
\end{corollary}

\begin{proof}
The columns of $\Phi$ lie in the column space of $\Phi_d(\mathcal X)$, so
$\rk(\sigma^{-2}\Phi^{\mathsf T}\Phi)=\rk\Phi\le r_d(\mathcal X)$.  Apply
\Cref{cor:design}, and for the last assertion use $x^{c_i}\le r^{c_i}$ for
$0\le x\le r$.
\end{proof}

\Cref{cor:regression} is \Cref{cor:design} read for the linear model; the
Gaussian law enters only through the identification of the Fisher
information.  Read as a statement about experiments: if each of the
restricted designs can identify at most $r$ polynomial coefficients, the full
design can identify at most $r^{c_1+\dots+c_m}$; equivalently, when
$c_1+\dots+c_m>0$, to identify $R$ coefficients some restricted design must
have rank at least $R^{1/(c_1+\dots+c_m)}$.  The constant is one, so the bound
involves no loss factor depending on the dimension.  The description of the
identifiable polynomial models of a design by the quotient of the polynomial
ring by the ideal of the design is due to Pistone and Wynn~\cite{PistoneWynn};
see also~\cite{PRW}.

\subsection{Examples}
The first two examples use measurements spanned by subsets of one basis, the
classical coordinate case; the third does not.

\begin{example}[factorial designs]\label{ex:factorial}
Let $V=\R^3$, let $U_{12},U_{13},U_{23}\subseteq E$ be the spans of pairs of
coordinate functions, with weights $\tfrac12$.  Over $\C$ these three planes
are in geometric position, $\tfrac12(\Pi_{U_{12}}+\Pi_{U_{13}}+\Pi_{U_{23}})=\one$,
so the subspace condition holds by \Cref{lem:geom-BL} (dimensions do not
change under extension of scalars).  Let $\mathcal X_1=\{0,1\}^3$, the full
$2^3$ factorial design, and
$\mathcal X_2=\{x\in\{0,1\}^3:x_1+x_2+x_3\text{ even}\}$, which in the coding
$s_j=(-1)^{x_j}$ is the half fraction with defining relation $I=ABC$, that is
$s_1s_2s_3=1$, of resolution III.  Each of $\mathcal X_1$ and $\mathcal X_2$
projects onto all of $\{0,1\}^2$ on every pair of coordinates (the full $2^2$
factorial, replicated twice for $\mathcal X_1$), so their restricted designs
have the same ranks, $r_1=3$ and $r_d=4$ for $d\ge2$, and the right side of
\Cref{cor:design} is $8$ for every $d\ge2$.  On $\{0,1\}^3$ every polynomial
agrees with a multilinear one of no larger degree, and the eight multilinear
monomials are linearly independent functions, so $r_d(\mathcal X_1)=1,4,7,8$ for
$d=0,1,2,3$.  The four points of $\mathcal X_2$ are affinely independent, so
$r_d(\mathcal X_2)=4$ for every $d\ge1$.  In the model with an intercept, main
effects and two-factor interactions ($R=7$), $\theta$ is identifiable from
$\mathcal X_1$ but not from $\mathcal X_2$, although the two designs have the
same projection onto every pair of factors.  This is the familiar fact that a
half fraction of resolution III projects onto a full factorial on every pair of
factors while its two-factor interactions are aliased with main
effects~\cite{BHH}.
\end{example}

\begin{example}[the constant is attained]\label{ex:grid}
Let $V=\R^2$, $\mathcal X=\{0,1\}^2$, and let $U_1,U_2$ be the spans of the two
coordinate functions, with weights $1$; over $\C$ they are in geometric
position.  Each restricted design has two points and rank $2$ for $d\ge1$.  At
$d=1$, $r_1(\mathcal X)=3<2\cdot2$; at $d=2$, $r_2(\mathcal X)=4=2\cdot2$.  So
the inequality of \Cref{cor:design} can be strict at a given degree, and
equality is attained.
\end{example}

\begin{example}[two anti-diagonals]\label{ex:antidiag}
Let $V=\R^2$ with coordinate functions $x,y$, let $U_1=\R x$, $U_2=\R y$ and
$U_3=\R(x+y)$, with weights $\tfrac23$; the subspace condition holds as in
\Cref{ex:charp}(i).  For an integer $m\ge1$ let
$\mathcal X_m=\{(a,b)\in\Z^2:a,b\ge0,\ m\le a+b\le m+1\}$, a design of $2m+3$
points on two adjacent anti-diagonals, and let $1\le d\le m$.  The measurement
$x$ takes the $m+2$ values $0,\dots,m+1$ on $\mathcal X_m$, so
$r_d(\mathcal X_m;U_1)=d+1$, and likewise $r_d(\mathcal X_m;U_2)=d+1$, while
$x+y$ takes only the two values $m$ and $m+1$, so $r_d(\mathcal X_m;U_3)=2$.  A
polynomial of degree at most $d$ vanishing on $\mathcal X_m$ vanishes on the
line $x+y=m$, which contains $m+1>d$ points of $\mathcal X_m$, so it is
$(x+y-m)g$ with $\deg g\le d-1$, and $g$ vanishes on the line $x+y=m+1$, which
contains $m+2>d-1$ points; so the polynomials of degree at most $d$ vanishing on
$\mathcal X_m$ are the multiples of $(x+y-m)(x+y-m-1)$, and
$r_d(\mathcal X_m)=\binom{d+2}2-\binom d2=2d+1$.  \Cref{cor:design} gives
\[
  2d+1=r_d(\mathcal X_m)\le2^{2/3}(d+1)^{4/3}.
\]
For $m=20$ and $d=6$ the right side is about $21.3$, while the design has $43$
points and there are $28$ monomials of degree at most $6$ in two variables.
\end{example}

\subsection{Entropy and the log-partition function}
The proof of \Cref{thm:main} in characteristic zero has a reading in the
language of exponential families.  For $z=e^{-\beta}$, the states
$\rho_z=z^N\Pi_\Ac/P_B(z)$ of~\eqref{eq:gibbs} form a one-parameter exponential
family on the inverse system $\Ac$, with the degree $N$ as statistic and
$-\beta=\log z$ as natural parameter, and $P_B(e^{-\beta})=\sum_j(\dim
B_j)e^{-\beta j}$ is its partition function.  Under $\rho_z$ the degree $N$ has
the power-series distribution $\Pr(N=j)=(\dim B_j)z^j/P_B(z)$.  By
\Cref{lem:gibbs},
\[
  \log P_B(e^{-\beta})=\max\bigl\{S(\sigma)-\beta\Tr(\sigma N)\bigr\},
\]
the maximum over states $\sigma$ of $\Ac$, attained at $\rho_z$.
\Cref{thm:main} says that this log-partition function of the joint system is
at most the weighted sum of the log-partition functions of the subalgebras
$B[U_i]$, at every $\beta\in\R$; at $\beta=0$ it compares the entropy
$\log\dim B$ of the maximally mixed state of $\Ac$ with the entropies
$\log\dim B[U_i]$ of the maximally mixed states of the $\Ac_{U_i}$, which are
the ranges of its partial traces (\Cref{lem:support}).  In geometric position,
the chain \eqref{eq:chain1}--\eqref{eq:chain3} identifies the two sources of
slack: the entropy inequality of \Cref{lem:entropy}, and the failure of the
partial traces of $\rho_z$ to be Gibbs states.  At $\beta=0$,
\Cref{prop:near}(a) turns a small gap $\mathfrak g$ into a bound on the trace
distance, from the maximally mixed state of $\Ac_{U_i}$, of each partial trace
with $c_i>0$, and \Cref{prop:near}(b) turns that into a bound on how far the
inverse system is from being invariant under the compressed creation
operators.  When $\mathfrak g=0$ and all $c_i>0$, the two parts give
$\tau_i=\omega_i$ and $(\one-\Pi)\mathfrak b^*\Pi=0$, which are Steps~1 and~2
of the proof of \Cref{thm:equality} at $z=1$.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\end{document}